\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{Moments and small values of random multiplicative sums with divisor weights}
\newcommand{\TitleLines}{Moments and small values of random\\[.12em]multiplicative sums with divisor weights}
\newcommand{\ShortTitle}{Small values of random multiplicative sums}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\dd}{\,d}
\newcommand{\wh}{\widehat}
\newcommand{\wt}{\widetilde}

\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}

\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}

\newcommand{\cN}{\mathcal N}
\newcommand{\cP}{\mathcal P}

\newcommand{\cZ}{\mathcal Z}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\iii}{\mathrm i}
\begin{document}
\frontmatterRMF
\begin{abstract}
Let $f$ be a Steinhaus random multiplicative function and
$T=\log\log X$. We show that
\[
 \PP\left(\left|\sum_{n\le X}\frac{f(n)}{\sqrt n}\right|\le1\right)
              \sim\frac{\log T}{2\sqrt{\pi T}}.
\]
After adding $\tfrac14\log(1+T)$ to the logarithm of the modulus,
we obtain a Brownian maximum up to an error with a bounded
exponential moment. With this centring the error in the
half-normal approximation is $O(T^{-1/2})$ in Kolmogorov distance.

For the coefficients $d_\alpha(n)$ of $\zeta^\alpha$ we estimate
small ball probabilities at all radii for sums with denominator
$n^{1/2+\sigma}$. The estimates hold on the left and up to
$\sigma=O(T/\log X)$ on the right. In this range the density
at zero is positive for all sufficiently large $X$. For
$\alpha=1$ and $0\le\sigma\log X\le 3T$, its largest order
is $(\log X)/T^{3/2}$, attained near $\sigma\log X=T$.
For inverse moments on the right we obtain two profiles for
the transition to the Euler product.

We estimate absolute moments for real orders in compact subsets
of $(-2,\infty)$, uniformly for $\alpha$ and $\sigma$
in compact subsets of $(0,\infty)$ and $\R$, respectively. The estimates include the logarithmic factors in
low pseudomoments and a transition above the second moment.
A comparison on the same prime phases transfers mixed moments
to integrals of Euler products. It uses the centre and variance
conditional on the primes up to $\sqrt X$. For orders tending to
zero we obtain a relative asymptotic in terms of maxima on a
single Gaussian walk.
\end{abstract}
\begingroup\small\linespread{.95}\selectfont
\tableofcontents
\endgroup
\section{How often does the sum come back to zero?}\label{sec:opening}

Choose $f(\ell)$ independently and uniformly on the unit circle at
each prime $\ell$, and extend $f$ by complete multiplicativity.
The sum
\[
             S_0(X)=\sum_{n\le X}\frac{f(n)}{\sqrt n}
\]
starts at one. Its mean square grows like $\log X$. How often does
it end inside the unit disk?

Write $L=\log X$ and $T=\log L$. A first indication comes from the
limit law of $\log|S_0(X)|/\sqrt{T/2}$. It is the law of the
absolute value of a standard normal variable
\cite[Theorem~1.1]{PoulyPseudo}. Hence the answer tends to zero.
The unit circle corresponds to the left endpoint of the limit law.
To find the probability there one needs the location of this endpoint
more accurately.

Throughout the paper a Brownian motion $W$ starts at zero and has
$\Var W_t=t/2$. Write $\Phi$ for the standard normal distribution
function, $x_+=\max(x,0)$, $x_-=\max(-x,0)$ and
\[
       N_t=\sup_{0\le s\le t}W_s,\qquad m_T=(1+T)^{-1/4}.
\]

\begin{thm}\label{thm:centre}
There is a coupling of $f$ with $W$ and a constant $c>0$ such
that, for $X$ sufficiently large,
\begin{equation}\label{eq:centralerror}
   \EE\exp\big(c\,|\log|S_0(X)|-\log m_T-N_T|\big)\ll1 .
\end{equation}
With the same centring,
\begin{equation}\label{eq:centralcdf}
  \sup_{z\in\R}\left|
  \PP\left(\frac{\log|S_0(X)|-\log m_T}{\sqrt{T/2}}\le z\right)
                       -(2\Phi(z)-1)_+\right|\ll T^{-1/2}.
\end{equation}
In particular,
\begin{align}
 \EE\log|S_0(X)|&=\sqrt{T/\pi}-\tfrac14\log(1+T)+O(1),
                                                     \label{eq:meanlog}\\
 \PP(|S_0(X)|\le y)&\sim\frac{\log T}{2\sqrt{\pi T}}
                           \qquad(y>0\text{ fixed}).\label{eq:fixedball}
\end{align}
\end{thm}

Indeed $\EE N_T=\sqrt{T/\pi}$ and at the origin the right derivative
of the half-normal distribution function is $\sqrt{2/\pi}$.
Without centring, the distance in \eqref{eq:centralcdf} is
$(\log T)/(2\sqrt{\pi T})+O(T^{-1/2})$, since the largest change
of that distribution function over a short interval occurs just
to the right of zero. The comparison \eqref{eq:centralerror}
alone would lose a logarithm if we discarded all paths on which
the error exceeded a deterministic bound. We keep track of the
error when the maximum is close to a specified level.

There is a second scale in this question. For a radius much smaller
than $m_T$, one can see the two real dimensions of the sum.

\begin{thm}\label{thm:centralball}
Uniformly in $y>0$,
\begin{equation}\label{eq:centralball}
  \PP(|S_0(X)|\le y)\asymp
    \begin{cases}
       y^2,&0<y\le m_T,\\
       \min\big(1,(1+\log(y/m_T))/\sqrt{1+T}\big),&y\ge m_T.
    \end{cases}
\end{equation}
The density with respect to planar Lebesgue measure is bounded
above everywhere and bounded below on $|z|\le m_T$ by positive
absolute constants. Uniformly for $0\le u<2$,
\begin{equation}\label{eq:centralinverse}
  \EE |S_0(X)|^{-u}\asymp
       \frac{2}{2-u}\frac{(1+T)^{u/4}}{1+u\sqrt{1+T}} .
\end{equation}
For $u\ge2$ the expectation is infinite. These statements hold for
all sufficiently large $X$.
\end{thm}

For example, the inverse first moment is of order $T^{-1/4}$.
If $u=2-\lambda/\log T$ with fixed $\lambda>0$, the inverse
moment has order $\log T$. The power $u=2$ is already excluded
for each sufficiently large finite sum. Below we integrate negative
powers on the probability space of the prime phases. Passing to
a time average of a singular integrand on a single orbit would
require a separate argument.

Two features of the proof will recur. The primes above $\sqrt X$
give a sum of independent circular variables once the smaller
primes are fixed. The conditional variance records weighted sums at
\emph{earlier} cutoffs. Its natural size depends on the entire history
of the short Euler products at zero. In a different part of the
calculation one must also measure the energy of the Euler product
on a half-line of frequencies. This part can grow even when a
typical unit interval contributes very little.

\section{Divisor weights and the two sides of the critical line}
\label{sec:laws}

For $\alpha>0$ let $d_\alpha$ be the multiplicative function with
Dirichlet series $\zeta^\alpha$. Thus
$d_\alpha(\ell^j)=\prod_{b=1}^j(1+(\alpha-1)/b)$ for a prime
$\ell$. Given $a\in\R$, put
\begin{equation}\label{eq:sum}
 h=|a|,\qquad \sigma=(-a)_+,\qquad \rho=e^{-\sigma L},\qquad
 S=\rho\sum_{n\le X}\frac{d_\alpha(n)f(n)}{\sqrt n}(n/X)^a .
\end{equation}
At $a=1/2$ this is $X^{-1/2}\sum_{n\le X}d_\alpha(n)f(n)$.
At $a<0$ the denominator in the sum is simply $n^{1/2+\sigma}$
after absorbing the two weights. We allow $\alpha$ in any fixed
compact subinterval of $(0,\infty)$ and $a$ in any fixed compact
interval in $\R$. Constants may depend on these intervals.
All estimates hold for $X$ sufficiently large, uniformly in the
indicated ranges. A subscript on $\ll$ or $\asymp$ indicates
additional dependence when needed.

\subsection{Small disks and inverse moments}

For $t\ge0$ write
\begin{equation}\label{eq:omega}
 \begin{gathered}
 s_t=(1+t)^{-1/2},\qquad \kappa_t=|\alpha-1|+s_t,\\
 \omega_t=
 \begin{cases}
  e^{(\alpha^2-1)t/2}\sqrt{\kappa_t},&\alpha\le1,\\
  e^{(\alpha-1)t}(1+t)^{-3\alpha/4}/\kappa_t,&\alpha>1 .
 \end{cases}
 \end{gathered}
\end{equation}
We shall see that $\omega_T$ gives the typical scale from a unit
interval of frequencies. For the contribution from the full
half-line we use
\begin{equation}\label{eq:mu}
 \mu=\mu_T=
 \begin{cases}
 \omega_T,&\alpha\le1,\\[2pt]
 \omega_T\dfrac{s_T+\alpha/2}{(s_T+1-\alpha/2)^2},
                                           &1<\alpha\le2,\\[5pt]
 e^{\alpha^2T/4}\dfrac{s_T+\alpha/2-1}{\kappa_T},&\alpha>2 .
 \end{cases}
\end{equation}
The values from adjacent formulas at a boundary agree up to
absolute factors. In particular $\mu\gg\omega_T$ and
$\mu\asymp\omega_T$ for $\alpha\le 3/2$. At $\alpha=2$ the two
scales differ by a factor of order $T$.

The frequency intervals of length $e^{-i}$ that meet a neighbourhood
of zero will enter up to time
\begin{equation}\label{eq:r}
 r=\lfloor\min(T,\log^+(1/h))\rfloor,\qquad
 \log^+ x=\max(0,\log x),
\end{equation}
where $r=\lfloor T\rfloor$ at $h=0$. Put
\begin{equation}\label{eq:v}
 v=\begin{cases}(1-\alpha^2)/(2\alpha),&\alpha\le1,\\
              (1-\alpha)/\alpha,&\alpha>1,\end{cases}
 \qquad H_v=\sup_{0\le t\le r}(W_t+vt),\qquad D=\mu e^{\alpha H_v}.
\end{equation}
When $r>0$ and $x\ge0$ the reflection principle gives
\begin{equation}\label{eq:driftcdf}
 \PP(H_v\le x)=\Phi\left(\frac{x-vr}{\sqrt{r/2}}\right)
                 - e^{4vx}\Phi\left(\frac{-x-vr}{\sqrt{r/2}}\right).
\end{equation}

\begin{thm}\label{thm:disk}
Let $B\ge0$ be fixed. For $\sigma L\le B$ the sum \eqref{eq:sum}
has a continuous planar density $g_X$. Constants may depend on $B$. One has
\begin{align}
 \PP(|S|\le y)&\asymp \EE\min(1,y^2/D^2) &&(y>0),\label{eq:disk}\\
 \EE|S|^{-u}&\asymp \frac{2}{2-u}\EE D^{-u} &&(0\le u<2).
                                                    \label{eq:inverse}
\end{align}
All moments of order at most $-2$ diverge. Moreover
\begin{align}
  \sup_z g_X(z)&\ll \EE D^{-2},&
  \inf_{|z|\le\mu}g_X(z)&\gg \EE D^{-2},\label{eq:density}\\
 \PP(|S|\le y)&=\pi g_X(0)y^2\big(1+O((y/\mu)^2)\big)
                       &&(0<y\le\mu). \label{eq:tiny}
\end{align}
\end{thm}

The expectation in \eqref{eq:inverse} can be read from three
elementary expressions. Write $s=s_r$. For $0\le\lambda\le2\alpha$,
\begin{equation}\label{eq:inversef}
 \EE e^{-\lambda H_v}\asymp
 \begin{cases}
 \dfrac{s+|v|}{s+|v|+\lambda},&v\le0,\\[5pt]
 e^{(\lambda^2/4-\lambda v)r}
     \dfrac{s+v-\lambda/2}{s+v},&0\le\lambda\le2v,\\[6pt]
 e^{-v^2r}\dfrac{(s+\lambda)s^3}{(s+\lambda-2v)^2(s+v)^2},
                                      &0\le 2v\le\lambda.
 \end{cases}
\end{equation}
For example take $a=0$ and fix $1/\sqrt3<\alpha<1$. Then
$u_*=(1-\alpha^2)/\alpha^2$ belongs to $(0,2)$. At a fixed
$u\in(0,2)$ the answer is
\begin{equation}\label{eq:inversecrit}
 \EE|S|^{-u}\asymp_{\alpha,u}
  \begin{cases}
  L^{\alpha^2 u^2/4},& u<u_*,\\
  L^{\alpha^2 u^2/4}T^{-1/2},&u=u_*,\\
  L^{u(1-\alpha^2)/2-v^2}T^{-3/2},&u>u_*.
  \end{cases}
\end{equation}
The change occurs when reversing the walk under the weight of the
endpoint changes the sign of its drift. When $\alpha\le1/\sqrt3$
this change is outside the open interval of finite inverse orders.
At $\alpha=1$ the drift vanishes and \eqref{eq:inversef} gives
\eqref{eq:centralinverse}. For fixed $a>0$ the time $r$ is bounded.
In that case the full scale for \eqref{eq:disk} is $\mu$.

\subsection{Several sums on the same phases}

For a path $z=(z_i)_{i\ge0}$, set
\begin{equation}\label{eq:weights}
 R_i(z)=\frac{\omega_{T-i} e^{\alpha z_i}}{\max(1,h e^i)}
        \quad (0\le i\le\lfloor T\rfloor),\qquad
 Q_*(z)=\one_{a<0}e^{\alpha z_r}.
\end{equation}
Our comparison variable is
\begin{equation}\label{eq:maximum}
             M(z)=\max\left(\rho\mu,\,\rho\max_i R_i(z),\,Q_*(z)\right).
\end{equation}
The last term is the size of a product at a single point to the
right of the critical line. It can survive after the other two
have been damped by $\rho$.

Take $k$ sums $S_l$ with parameters $X_l,\alpha_l,a_l$ and
the same $f$. They may coincide. With $M_l$ defined using their
respective parameters, put
\[
        U_l=\log |S_l|,\qquad Y_l=\log M_l(W),\qquad
        U=(U_l)_{l\le k},\qquad Y=(Y_l)_{l\le k}.
\]
Each sum is nonzero almost surely, by conditioning on all but one
prime in $(X_l/2,X_l]$. All maxima use the same Brownian motion.

\begin{thm}\label{thm:couple}
One can couple $f$ and $W$, independently of the choice of parameters,
so that the following holds. Given $k$ and $B>0$, there are constants
$c,C>0$ such that for every $g:\R^k\to\R$ of Lipschitz constant at most
$B$ in the maximum norm,
\begin{equation}\label{eq:path}
       \EE\big[e^{g(Y)} e^{c\|U-Y\|_\infty}\big]\le C\EE e^{g(Y)} .
\end{equation}
The constants are uniform in all the $X_l$ sufficiently large.
They require no bound on the ratios of these parameters.
\end{thm}

In particular for real $p_l$ with $\sum_l|p_l|$ sufficiently small,
\begin{equation}\label{eq:mixed}
   \EE\prod_{l\le k}|S_l|^{p_l}
       =\big(1+O_k(\textstyle\sum_l|p_l|)\big)
                         \EE\prod_{l\le k} M_l(W)^{p_l}.
\end{equation}
This includes moments of a quotient. To see it, apply
\eqref{eq:path} with $B=1$ and $g(y)=\sum p_l y_l$, then
interpolate with exponent zero under this weight. For the lower
bound use the same estimate on the reciprocal of the ratio and
apply Cauchy--Schwarz. The same proof gives
$\EE e^{g(U)}=(1+O_k(\Lip(g)))\EE e^{g(Y)}$ for small $\Lip(g)$.

More generally, for some $\eta_1>0$, if
$\sum_l(p_l)_+\le\eta_1$ and $\sum_l(p_l)_-\le2-\epsilon$,
$0<\epsilon<2$, we will show that
\begin{equation}\label{eq:mixedorder}
         \EE\prod_l|S_l|^{p_l}
                        \asymp_{k,\epsilon}\EE\prod_l M_l(W)^{p_l}.
\end{equation}
Here $\eta_1$ may depend on $k$ and on the parameter intervals
but is independent of $\epsilon$. Negative orders can thus
approach $-2$ in a marginal estimate, with constants depending
on the distance to $-2$. Theorem~\ref{thm:disk} gives the
dependence explicitly when $\sigma L$ is bounded.

Another consequence concerns crossings of a fixed set $A$.
If $A$ is Borel with nonempty boundary, then
\begin{equation}\label{eq:threshold}
 \big|\PP(U\in A)-\PP(Y\in A)\big|
              \ll_k \EE e^{-c\dist(Y,\partial A)} .
\end{equation}
Indeed a change of indicator requires
$\|U-Y\|_\infty\ge\dist(Y,\partial A)$. Take
$g(y)=-c\dist(y,\partial A)$ in \eqref{eq:path}, decreasing
$c$ to at most one. A typical application of \eqref{eq:threshold}
is the following quantitative version of the central law.

\begin{thm}\label{thm:window}
Suppose $3/4\le\alpha\le5/4$ and
$\sqrt{1+r}\,|\alpha-1|\le K$ for fixed $K$. Put
\begin{equation}\label{eq:window}
 Z^\circ=
   \begin{cases}
       \log(\rho\omega_T)+\alpha H_v,&a\ge0,\\
       \max(\log(\rho\omega_T)+\alpha H_v,\,\alpha W_r),&a<0 .
   \end{cases}
\end{equation}
On the coupling of Theorem~\ref{thm:couple},
$\EE\exp(c_K|\log|S|-Z^\circ|)\ll_K1$ for some $c_K>0$. With
$k$ choices in this range one has
\begin{equation}\label{eq:jointlaw}
 \sup_{x\in\R^k}
 \big|\PP(U_l\le x_l\ \forall l)-\PP(Z_l^\circ\le x_l\ \forall l)\big|
                       \ll_{k,K}\sum_{l\le k}(1+r_l)^{-1/2}.
\end{equation}
\end{thm}

For example, if $\sqrt T(\alpha-1)\to b$ and $a\ge0$ with
$r/T\to\theta$, then
\[
     \frac{\log|S|}{\sqrt T}
       \ \Longrightarrow\ \sup_{0\le t\le\theta}(W_t+b(1-t)).
\]
If instead $a<0$ and $\sigma L/\sqrt T\to\gamma<\infty$,
the limit is
\[
       \max\big(W_1,\,\sup_{0\le t\le1}(W_t+b(1-t))-\gamma\big).
\]
For $\sigma L/\sqrt T\to\infty$ and $r/T\to\theta$ it is
$W_\theta$. These assertions follow by Brownian scaling,
since $\log\omega_T/\sqrt T\to b$ and $v\sqrt T\to-b$.
The exponential error also handles $\theta=0$. All these limits
hold jointly for finitely many choices at a common $T$.

\section{Positive moments and pseudomoments}\label{sec:positive}

Consider the mean
\[
 \Psi_{2q,\alpha}(X)=
   \lim_{V\to\infty}\frac1V\int_V^{2V}
      \left|\sum_{n\le X}d_\alpha(n)n^{-1/2-\iii t}\right|^{2q}\dd t .
\]
For $q>0$ this is $\EE|S|^{2q}$ at $a=0$.
Indeed the prime logarithms up to $X$ are linearly independent over
$\Q$ by unique factorisation. Equidistribution on their finite torus
applies to the continuous integrand. The same correspondence holds
with the weights in \eqref{eq:sum}.

\subsection{Fixed parameters}

The following special cases display three different transitions.
Here and only in the fixed parameter statements the constants may
depend on $\alpha,q$.

\begin{cor}\label{cor:pseudo}
Let $q>0$ be fixed and put $\beta=\alpha q$. For $0<\alpha\le1$,
$\Psi_{2q,\alpha}(X)\asymp L^{\beta^2}$. For $1<\alpha<2$ put
\[
       q_c=\frac{2(\alpha-1)}{\alpha^2},\qquad
       b_c=\frac{3(\alpha-1)}{\alpha}.
\]
Then
\begin{equation}\label{eq:pseudo1}
 \Psi_{2q,\alpha}(X)\asymp
 \begin{cases}
  L^{2q(\alpha-1)}T^{-3\alpha q/2},&q<q_c,\\
  L^{\beta^2}T^{1-b_c},&q=q_c,\ \alpha<3/2,\\
  L^{\beta^2}\log T,&q=q_c,\ \alpha=3/2,\\
  L^{\beta^2},&q=q_c,\ \alpha>3/2\text{ or }q>q_c .
 \end{cases}
\end{equation}
For $\alpha\ge2$ one has
\begin{equation}\label{eq:pseudo2}
 \Psi_{2q,\alpha}(X)\asymp
 \begin{cases}
  L^{2q}T^{-q},&\alpha=2,\ q<1/2,\\
  L\sqrt T,&\alpha=2,\ q=1/2,\\
  L^{\alpha^2 q/2},&\alpha>2,\ q<1/2,\\
  L^{\alpha^2/4}T,&\alpha>2,\ q=1/2,\\
  L^{\beta^2},&q>1/2 .
 \end{cases}
\end{equation}
\end{cor}

For example the first absolute moment with coefficients
$d_2(n)/\sqrt n$ has order $L\sqrt T$. Replacing $\sqrt n$
by $\sqrt X$ changes the order to $L$. In the first case many
frequency intervals near zero contribute. In the second case
the factor that changes the first moment comes from frequencies
of absolute value greater than one.

\begin{cor}\label{cor:fixed}
Let $a>0$ and $p=2q>0$ be fixed. For $p<1$ the answer
is $\EE|S|^p\asymp\mu^p$. At $p=1$ it is
\begin{equation}\label{eq:first}
  \EE|S|\asymp\mu
       \begin{cases}
        1,&\alpha<2,\\
        \sqrt T,&\alpha=2,\\
        T,&\alpha>2.
       \end{cases}
\end{equation}
For $1<p\le2$ the answer is
\begin{equation}\label{eq:fixedlarge}
 \EE|S|^p\asymp
 \begin{cases}
 L^{(\alpha^2-1)q},&\alpha<1,\\
 T^{-q/2},&\alpha=1,\ q<1,\\
 1,&\alpha=1,\ q=1,\\
 L^{2q(\alpha-1)} T^{-3\alpha q/2},&\alpha>1,\ \beta<1,\\
 L^{2-2q}T^{-1/2},&\alpha>1,\ \beta=1,\\
 L^{1-2q+\beta^2},&\beta>1 .
 \end{cases}
\end{equation}
For $p>2$ the transition occurs at $\alpha^2 q=1$ and
\begin{equation}\label{eq:fixedhigh}
 \EE|S|^p\asymp
 \begin{cases}
 L^{(\alpha^2-1)q},&\alpha^2 q<1,\\
 L^{(\alpha^2-1)q}T,&\alpha^2 q=1,\\
 L^{1-2q+\beta^2},&\alpha^2 q>1 .
 \end{cases}
\end{equation}
\end{cor}

\subsection{A formula with all parameters free}

We give the decomposed answer so that the two sources of the
logarithmic factors remain visible. Write $p=2q$,
$\beta=\alpha q$, $\ell_0(t)=\tfrac34\log(1+t)$ and
$m(t)=t-\ell_0(t)$. For $0\le q\le1$ define
\begin{equation}\label{eq:localtable}
 \cZ_t(q)=
 \begin{cases}
 e^{(1+\alpha^2)qt}
       \dfrac{\kappa_t^q}{\kappa_t+1-q},
                                      &\alpha\le1,\\[6pt]
 e^{2\beta m(t)}\kappa_t^{-2\beta}
          \dfrac{\kappa_t+1-\beta}{(s_t+1-\beta)^2},
                                      &\alpha>1,\ \beta\le1,\\[6pt]
 e^{(1+\beta^2)t}\dfrac{s_t+\beta-1}{\kappa_t},
                                      &\alpha>1,\ \beta>1 .
 \end{cases}
\end{equation}
For $q>1$ define instead
\begin{equation}\label{eq:hightable}
 \begin{gathered}
   \delta=q-1,\qquad \lambda=\delta(1-\alpha^2 q),\\
   \cZ_t(q)=\tfrac12 e^{(1+\beta^2)t}
          \left(1+e^{\lambda t}+\delta^2\int_0^t e^{\lambda w}\dd w\right).
 \end{gathered}
\end{equation}
The two prescriptions agree at $q=1$. In fact the orders have
been written with factors chosen to agree on all the common
boundaries of the cases. They are estimates up to constants. On the
curve $\alpha^2 q=1$ above $q=1$, the factor in parentheses is
$2+(q-1)^2t$. Thus the extra factor $T$ in \eqref{eq:fixedhigh}
disappears for $q-1=O(T^{-1/2})$ along the curve. At $\alpha=1$
and $q>1$, $\lambda=-(q-1)^2$ and the parenthesis is exactly two.

The dependence on $\alpha$ is understood. The cost of one unit
interval, in the normalization of the sum, is
\begin{equation}\label{eq:C}
           \cC_t(p)=e^{-pt}\cZ_t(p/2).
\end{equation}
In particular $\cC_T(1)\asymp\mu$.
For the half-line put
\begin{align}
 \Theta_t(p)&=\frac{1}{s_t}
          \frac{s_t+(\alpha p/2-1)_+}{s_t+(\alpha p/2-1)_-},
                                                    \label{eq:theta}\\
 p_*&=\max(1,p),\qquad
 \cH_T(p)=\cC_T(p_*)^{p/p_*}
              \frac{\Theta_T(p_*)}{1+|p-1|\Theta_T(p_*)}.
                                                    \label{eq:farorder}
\end{align}
Finally divide $0,\ldots,\lfloor T\rfloor$ in order into
consecutive groups $G$ of size $\lceil p^{-2}\rceil$, allowing
a shorter last group. The cost of frequencies near zero is
\begin{equation}\label{eq:J}
 \cJ_T(p,h)=\sum_G\max_{i\in G}
          \frac{e^{\beta^2 i}\cC_{T-i}(p)}{(1+h e^i)^p}.
\end{equation}
The grouping matters when $p$ tends to zero. On a group of this
length the variation of $p W_i$ is of order one.

\begin{thm}\label{thm:positive}
For every fixed $p_{\max}>0$, uniformly for $0<p\le p_{\max}$
and for the parameters of \eqref{eq:sum},
\begin{equation}\label{eq:full}
   \EE |S|^p\asymp
    \rho^p\big(\cH_T(p)+\cJ_T(p,h)\big)
                      +\one_{a<0} e^{\beta^2 r}.
\end{equation}
For $a$ bounded away from zero on the positive side one may omit
$\cJ_T$. At $p\to0$, \eqref{eq:mixed} supplies a relative asymptotic
with the dependence between the three contributions retained.
\end{thm}

\begin{proof}[Derivation of the fixed parameter corollaries]
At fixed $a>0$, \eqref{eq:farorder} immediately gives
Corollary~\ref{cor:fixed}. At $a=0$ the groups have bounded
length for fixed $p$. The sum in \eqref{eq:J} is comparable to
\[
        e^{\beta^2T}\sum_{j=0}^{\lfloor T\rfloor}
                          e^{-\beta^2 j}\cC_j(p),
\]
since a change of time by at most one changes the factors by a
bounded ratio. For $q>1$ use \eqref{eq:hightable}. Since
$\lambda\le q-1$, the $j$th summand is
$O_{\alpha,q}((1+j)e^{-qj})$. The first summand is bounded
below and $\cH_T(p)\asymp\cC_T(p)\ll e^{\beta^2T}$. This
gives the answer throughout $q>1$.

Suppose now $q\le1$.
For $\alpha\le1$ the inner sum is bounded above
and below by constants, and $\cH_T(p)$ is bounded. For
$\alpha>1$, $\beta<1$ its summands have order
\[
       e^{(2q(\alpha-1)-\beta^2)j}(1+j)^{-3\beta/2}.
\]
At $q=q_c$ the exponential cancels. The power sum gives the three
answers on the line in \eqref{eq:pseudo1}. At $\beta\ge1$ the
summands have order
$e^{(1-p)j}(1+j)^{-\one_{\beta=1}/2}$.
For $1<\alpha<2$ the far contribution is always at most a
constant times the near contribution, by \eqref{eq:farorder}
and the last term of the sum in $j$.

For $\alpha\ge2$ and $p<1$ the near sum is of order $\cC_T(p)$,
since its exponential increases geometrically. This is at most
a constant times $\mu^p$ by the formulas, or by Jensen on the
one-interval moment proved below. At $p=1$ the power sum is of
order $\sqrt T$ if $\alpha=2$ and $T$ otherwise. At $p>1$ the
initial terms suffice. Comparing with \eqref{eq:farorder}
gives \eqref{eq:pseudo2}.
\end{proof}

\section{Inverse moments on the right}\label{sec:right}

Suppose $a<0$ and put $b=\sigma L$. The Euler product at a
point now competes with a sum of contributions multiplied
by $e^{-b}$. Write
\begin{equation}\label{eq:product}
 P_m(z)=\prod_{\log\ell\le m}
           (1-f(\ell)\ell^{-1/2-z})^{-1},\qquad
 Q=|P_L(\sigma)|^\alpha ,
\end{equation}
where $\ell$ runs over primes. We use powers given by the
logarithmic series of the factors in $\Re z>-1/2$.
For fixed $\sigma>1/2$ the infinite product converges
absolutely with modulus bounded away from zero uniformly
in the phases. So does the Dirichlet series for its power,
and then $|S|$ is bounded away from zero for large $X$.
The divergence at order $-2$ in Theorem~\ref{thm:disk}
cannot hold everywhere on the right.

\subsection{How far to the right does the density remain positive?}

Consider first the range $b=O(1+T)$. The size of the product
can vary over a much wider range than the error of truncation.
To give a positive density at zero, the product must sometimes
be small enough for this error to cancel it.

\begin{thm}\label{thm:rightdensity}
Suppose $a<0$ and $0<b\le K(1+T)$ for fixed $K>0$.
The density $g_X$ is twice continuously differentiable, and
\begin{equation}\label{eq:rightdensity}
 \begin{aligned}
   g_X(z)&\asymp_K g_X(0)>0 &&(|z|\le\rho\mu),\\
   \PP(|S|\le y)&=\pi g_X(0)y^2
      \big(1+O_K((y/(\rho\mu))^2)\big) &&(0<y\le\rho\mu).
 \end{aligned}
\end{equation}
All moments of order at most $-2$ diverge. For $\alpha=1$,
writing $R=\sqrt{1+T}$ and $r=\lfloor T-\log^+b\rfloor$,
\begin{equation}\label{eq:unitright}
 g_X(0)\asymp_K
 \frac1R
  \begin{cases}
    e^{2b-b^2/r}\big(1+(2-b/r)R\big)^{1-b/r},& b\le2r,\\[3pt]
    e^{4r-2b-(b-2r)^2/(r+T)},&b\ge2r .
  \end{cases}
\end{equation}
\end{thm}

For example, throughout $0<b\le3T$ the largest order in
\eqref{eq:unitright} is $e^T/T^{3/2}$. It occurs on the scale
$b=T+O(\sqrt T)$. The first exponent is $r-(b-r)^2/r$.
Here $r=T-\log T+O(1)$ for $b\asymp T$, so replacing $r$
by $T$ in it would lose a factor of order $T$ near the peak.
The second change, at $2r$, occurs when the cost of making
the product small is reduced by allowing a large contribution
from an interval of frequencies.

Theorems~\ref{thm:compensate} and \ref{thm:rules} give the
general formula for the density, the small disk probabilities
at all radii and the moments of $|S|^{-1}$ up to the pole at
two. We state it after developing the estimates for the Euler
products. First we describe what happens for orders in compact
subintervals of $(0,2)$ with no upper bound on $b$ other than
the standing assumption on $a$.

\subsection{A transition in the unweighted case}

For $0<u\le2-\epsilon$, \eqref{eq:mixedorder} reduces
the inverse moment to $\EE M(W)^{-u}$. We give elementary
expressions for this expectation at all parameter values in
Section~\ref{sec:distances}. For $\alpha=1$ the result has
a simple form. For fixed $0<u<2$ and $r\ge1$,
\begin{equation}\label{eq:rightone}
    \EE |S|^{-u}\asymp_u e^{u^2r/4}\,
         \Phi\left(\frac{b+\tfrac14\log(1+T)-ur/2}{\sqrt{r/2}}\right).
\end{equation}
The normal factor can be exponentially small. For $b$ bounded
and $r\to\infty$ its product with the exponential has order
$T^{u/4-1/2}$, recovering \eqref{eq:centralinverse}.
For $b$ well above $ur/2$ we see the order of the inverse
moment of $Q$. To understand the window of width $\sqrt r$
between the two, we compute the ratio to the exact product
moment
\[
          \EE Q^{-u}=\prod_{\ell\le X}
                \int_0^{2\pi}\left|1-
                    \frac{e^{\iii t}}{\ell^{1/2+\sigma}}\right|^{\alpha u}
                                                  \frac{\dd t}{2\pi}.
\]

\subsection{The two profiles}

Let $u$ belong to a compact subinterval of $(0,2)$,
let $r\ge1$ and put
\begin{equation}\label{eq:profilepar}
 d=\alpha u/2-v,\qquad m=\alpha^2 r/2,\qquad H=b-\log\mu,\qquad
                  x=\frac{H-um}{\sqrt m}.
\end{equation}
The quantity $d$ is the drift obtained from the linear part
of the barrier when the path is read backwards from the final
point after weighting by $Q^{-u}$.

\begin{thm}\label{thm:rightnormal}
If $d\ge\epsilon>0$, there are constants $c,c'>0$ such that
\begin{equation}\label{eq:rightnormal}
 \frac{\EE |S|^{-u}}{\EE Q^{-u}}=\Phi(x)+
 O_\epsilon\left(\frac1{\sqrt r}
  \begin{cases}
         e^{-x^2/2},& |x|\le c\sqrt r,\\
         e^{-c'\sqrt r |x|},& |x|>c\sqrt r .
  \end{cases}\right)
\end{equation}
\end{thm}

Thus the ratio is asymptotic to $\Phi(x)$ whenever
$r\to\infty$ and $x_-=o(\sqrt r)$, by the normal tail
estimate. For $\alpha=1$ we obtain half the product moment
asymptotically at $b=ur/2-\tfrac14\log(1+T)+o(\sqrt r)$.
When $b\to\infty$ the factors at primes above $X$ change
the product moment by a relative $O(e^{-2b}/b)$, by partial
summation of $\ell^{-1-2\sigma}$ over these primes.

For $\alpha<1$, $d$ changes sign at the order $u_*$ in
\eqref{eq:inversecrit}. Close to this order the final point
alone no longer describes the transition.

\begin{thm}\label{thm:rightwalk}
Suppose $\alpha$ belongs to a compact subinterval of $(0,1)$.
With $z=b/\alpha+v(T-r)$ and $H_d=\sup_{0\le t\le r}(W_t+dt)$
there is a constant $c>0$ such that
\begin{equation}\label{eq:rightwalk}
 \frac{\EE |S|^{-u}}{\EE Q^{-u}}=
          \PP(H_d\le z)+O\big((r^{-1/2}+d_-)e^{-c d_- z}\big).
\end{equation}
\end{thm}

In particular, suppose $r\to\infty$, $d\sqrt r\to\gamma$ and
$b/(\alpha\sqrt r)\to y\ge0$. Since $T-r\le1+\log^+ b$,
reflection gives the limiting ratio
\[
           \Phi(\sqrt2(y-\gamma))
             - e^{4\gamma y}\Phi(-\sqrt2(y+\gamma)).
\]
At $\gamma=0$ this is a half-normal profile. If instead
$d\le-\epsilon$ and $b\to\infty$, the ratio is
$1+O_\epsilon(e^{-c_\epsilon b})$, since
$\PP(H_d>z)\le e^{-4d_-z}$ in that case.
These two statements give relative information about the product
moment. The positive density in Theorem~\ref{thm:rightdensity}
concerns rarer events that matter for $u$ very close to two.

\section{Earlier work and the plan of the proof}\label{sec:route}

\subsection{Moments without a power of the integer}

At $a=1/2$ and $\alpha=1$, Harper \cite[Theorem~1]{Har}
obtained the order of the moments throughout $0\le q\le1$,
including the transition as $q$ approaches one. His proof
separates the large primes and follows the logarithms of
successive Euler products in a random integral. His
\cite[Theorem~1]{Har2} covers $q\ge1$ up to orders growing
with $X$. For asymptotic formulas at fixed $0<q<1$ and
$q>1$, respectively, see \cite[Corollary~1.4]{GW} and
\cite[Theorem~1.1]{PoulyHigh}.

Gorodetsky and Wong \cite{GWshort,GWM,GWL,GW} give a short
proof of Helson's conjecture and study limiting distributions.
In particular \cite[Theorem~1.3 and Corollary~1.4]{GWL}
give a limit law and asymptotic moments up to order two for
$a=1/2$ and fixed $0<\alpha<1$, after normalization by the
quadratic mean. Indeed their prime parameter is
$\theta=\alpha^2$, by the prime number theorem, and
$d_\alpha(\ell^j)$ grows at most polynomially in $j$.
For low moments with automorphic random coefficients, see
Leung \cite[Theorem~1.1]{LeungAuto}, who also uses a Gaussian
replacement prime by prime.

\subsection{The transition at \texorpdfstring{$\alpha q=1$}{alpha q = 1}}

Fix $1<\alpha<2$ and take $0\le q\le1/\alpha$. Write
$\varepsilon=1-\alpha q$. Hamdan's thesis
\cite[Theorems~2.0.1 and 2.0.3]{HamD} gives upper bounds
for $\EE|S|^{2q}$ at $a=1/2$ and for the integral moment in
\eqref{eq:direct}. With numerator $e^{(2\alpha-2)qT}$, the
denominator in those bounds and the one in our two-sided
estimates are, up to factors depending on $\alpha$,
\[
 \begin{array}{ll}
  \text{Hamdan \cite{HamD}}&
             1+T^{3\alpha q/2}\varepsilon^2,\\[2pt]
  \text{here}&T^{3\alpha q/2}(T^{-1/2}+\varepsilon)^2 .
 \end{array}
\]
The upper bounds in \cite{HamD} are therefore sharp if
$\varepsilon\sqrt T$ stays bounded away from zero.
For $\varepsilon\sqrt T\to0$ our denominator has order
$\sqrt T$ all the way to $\varepsilon=0$. We give a separate
proof of the lower bound in this window in Section~\ref{sec:direct}.

The distinction between two texts is relevant here. In version~1
of \cite[Theorems~1.1 and 1.3]{Ham} the first denominator above
has $\varepsilon$ in place of $\varepsilon^2$. With
$\varepsilon=T^{-1/2}$ this would give $T$ in place of
$\sqrt T$, contradicting \eqref{eq:direct} for the integral
and Theorem~\ref{thm:positive} for the sum. For the integral
take $\gamma=2\alpha$, $k=0$ and $x=y=X$ in that reference.
On p.~13 after (3.5) the two factors from H\"older use
successive levels $n_j=j/(2-\gamma q)$ and $n_{j+1}$.
Their exponential terms give
\[
 e^{-2(1-q)n_j+(\gamma-2)q n_{j+1}}
       = e^{-j}\exp\left(\frac{(\gamma-2)q}{2-\gamma q}\right).
\]
The last factor is unbounded in the stated uniform range.
The thesis \cite[pp.~59--60, (2.2.7)--(2.2.9)]{HamD}
uses $n_j=j$ and retains the Gaussian decay in $j$.

\subsection{Pseudomoments}

On the critical line Conrey and Gamburd \cite[Theorem~2]{CG}
computed the integer pseudomoments for $\alpha=1$. For fixed
$\alpha>0$, Bondarenko, Heap and Seip \cite[Theorem~1]{BHS}
give the lower bound $L^{\beta^2}$ at every fixed $q>0$
and the matching upper bound for $q>1/2$. Their norm index
is $2q$ and their prime sum is $\alpha^2 T+O_\alpha(1)$.
For $0<q\le1/2$ the same order was proved for $\alpha=1$
by Gerspach \cite[Corollary~1]{Ger} and for $0<\alpha<1$
by Gerspach and Lamzouri \cite[Corollary~1.1]{GL}.
See \cite{BBS,BH} on constants and high moments.

For $\alpha>1$ a different behaviour at small positive orders
was already detected in \cite[Theorem~2]{BBS} along a sequence.
Gerspach \cite[Theorems~1 and 2]{Ger} obtained the missing powers
of $L$ up to factors that are powers of $T$.
For $1<\alpha<2$, the three possibilities on the line $q=q_c$
in \eqref{eq:pseudo1}, and the power of $T$ below it, are
the predictions of \cite[Conjecture~5.4, pp.~46--47]{GerD}.
For fixed $0<q<q_c$ Hamdan \cite[Theorem~1.6]{Ham},
\cite[Theorem~2.0.6]{HamD} obtained the upper estimate.
The first line of \eqref{eq:pseudo1} supplies the matching
lower estimate.

For $\alpha\ge2$ the orders in \eqref{eq:pseudo2} differ
from the prediction in \cite[Conjecture~5.4]{GerD}.
For $0<q<1/2$ the conjectured answers are
$L^{2q}T^{-2q}$ at $\alpha=2$ and $L^{\alpha^2q/2}T^{-q}$
at $\alpha>2$. In both cases the factor gained is $T^q$.
At $q=1/2$ the factor gained over the predicted $L^{\alpha^2/4}$
is $\sqrt T$ at $\alpha=2$ and $T$ above two. The distinction
can already be seen in the lower bounds. We explain the two
mechanisms after stating the transfer theorem below.

\subsection{The central law and small values}

Relative asymptotics and a Brownian comparison at $\alpha=1$,
$a=0$ are given in \cite[Theorems~1.1 and 1.2]{PoulyPseudo}.
The error bound there for the logarithm of the terminal sum
and its running maximum has size $O_D(\log T)$ outside an
event of probability $O_D(T^{-D})$. Here we keep the terminal
sum, identify its logarithmic correction and control the error
near any prescribed level. Our results on probabilities close
to zero complement work on large values such as \cite{AHZ}.
Almost sure estimates such as those in \cite{Hardy} concern
a different dependence on the cutoff.

The small radii require control of the conditional density.
For linear combinations of independent uniform phases see
Rapaport, Tkocz and Wu \cite[Theorem~1]{RTW} for sharp
negative moment inequalities at orders in $(-1,0)$.
Two equal coefficients can already cause divergence at $-1$.
Here we need the full range $(-2,0)$ and a possibly nonzero
conditional mean. The arithmetic structure of the coefficients
will be important. For small values of the Riemann zeta
function itself to the right of the line, under the Riemann
hypothesis, see Bui, Florea and Heycock \cite{BFHzeta}.
We make no assertion about negative moments of that function.

\subsection{Why the two frequency ranges appear}

We use the products in \eqref{eq:product} for both signs of $a$.
A central quantity in the proof is
\begin{equation}\label{eq:energy}
            A_L^2=\frac1L\int_{\R}
           \frac{|P_L(\iii t)|^{2\alpha}}{(h+1/L)^2+t^2}\dd t .
\end{equation}
The denominator is the squared modulus of the Fourier transform
of a one-sided exponential. The sign of its parameter selects
a prefix of a Dirichlet series or its tail. The same integral,
with different displacements in the product, appears in upper
and lower estimates for the sum.

\subsection{What can be transferred before evaluating the integral?}

If $a<0$ we must include the value of the Euler product on the
real axis. Put
\begin{equation}\label{eq:Q}
       P^*=\one_{a<0}P_L(\sigma)^\alpha,\qquad Q=|P^*|,
         \qquad \cE=(Q^2+\rho^2 A_L^2)^{1/2}.
\end{equation}
In the next section we specify a class of weights $F$ in
\eqref{eq:test}. It includes arbitrary fixed powers of products
of the quantities $\cE$ for different choices of the parameters.
Write $\dd\nu=F\,\dd\PP/\EE F$. The case $F=1$ gives the
original law.

Condition on the phases at primes up to $\sqrt X$ under this
original law. Write $B_0$ for the conditional mean of $S$ and
$V^2$ for the mean squared distance to $B_0$ under the same
conditioning. Set $J_{\rm ar}=|B_0|+V$. We retain the centre
because an unusually small variance can mean that the whole
sum is close to the product.

\begin{thm}[Transfer on the same phases]\label{thm:transfer}
For each fixed $d>0$ and $0<u<2$ we have
\begin{equation}\label{eq:all}
 \EE_\nu\left[
    \left|\frac{S-P^*}{\rho A_L}\right|^d+
    \left(\frac{J_{\rm ar}}{\cE}\right)^d+
    \left(\frac{\cE}{J_{\rm ar}}\right)^d+
    \left(\frac{|S|}{\cE}\right)^d+
    \left(\frac{\cE}{|S|}\right)^u
                         \right]\ll_{d,u}1 .
\end{equation}
The constants can depend on the bounds defining the weight class.
For $k$ sums as in Theorem~\ref{thm:couple}, if
$\sum_l(p_l)_+\le B$ and $\sum_l(p_l)_-\le 2-\epsilon$ for
fixed $B>0$ and $0<\epsilon<2$, then
\begin{equation}\label{eq:mixednorm}
                  \EE\prod_l|S_l|^{p_l}
                  \asymp_{k,B,\epsilon}\EE\prod_l\cE_l^{p_l}.
\end{equation}
\end{thm}

For example, for a single positive moment \eqref{eq:mixednorm}
reduces the problem to adding the moments of $\rho A_L$ and
$Q$. For inverse moments we must know how the two are related.
The restriction on the negative orders enters in passing from
$J_{\rm ar}$ to the value of a planar random variable. It is
necessary already for coincident sums on the critical line by
Theorem~\ref{thm:centralball}.

We prove the transfer first. Grouping integers by their largest
prime produces the upper estimate with a small error on each
block. To go in the other direction, damp the sum at earlier
cutoffs so that its integral on the entire line can be estimated
from its values on the interval of available primes. This gives
a lower bound on $V$ unless the point term can pay for the loss.
The last primes also supply a conditional density estimate
uniform in the earlier phases.

\subsection{Two lower bounds for \texorpdfstring{$\alpha\ge2$}{alpha at least two}}

Take $a=0$. By \eqref{eq:mixednorm} it suffices to lower bound
the moment of $A_L$. As suggested already by the integral in
\cite[\S1.2]{Ger}, the whole real line is available. For
$p=2q<1$, use just $t\ge1$. In the Gaussian comparison of
Section~\ref{sec:far}, write $A_+$ for the norm on this
half-line with denominator $t^2$, $B$ for the norm on
$[1,2]$ without this denominator and $\bar\mu=\EE B\asymp\mu$.
At $y=\bar\mu$ the estimate \eqref{eq:support} gives
\[
 \EE\min(1,A_+^2/\bar\mu^2)
       \asymp\min(1,\EE[(B/\bar\mu)\min(1,B/\bar\mu)])\gg1 .
\]
Indeed the part with $B\ge\bar\mu/2$ contributes at least
$1/4$ to the last expectation. Since $\min(1,x^2)\le x^p$
for $x\ge0$, this gives a lower bound of order $\mu^p$.
The input here is control of pairs of distant intervals, so
a large first moment on one interval can contribute even at
small orders.

For $p=1$, the bands near zero alone suffice.
By \eqref{eq:J} and \eqref{eq:Forder} their contribution
has order
\[
 e^{\alpha^2T/4}\sum_{j=0}^{\lfloor T\rfloor}
                              (1+j)^{-\one_{\alpha=2}/2},
\]
since $\cC_j(1)\asymp e^{\alpha^2j/4}(1+j)^{-\one_{\alpha=2}/2}$
for fixed $\alpha\ge2$. In this case the decisive step is
adding the first moments across scales on a common path,
as justified in Section~\ref{sec:energy}.

\subsection{Reading the integral}

On $|t|\le1$, frequencies of size $e^{-i}$ see essentially the
same factors as the product at zero up to $\log\ell=e^i$.
Subsequent factors give a field with time left $T-i$.
One needs its typical size, its small values and sometimes
its atypically large moments. On $|t|\ge1$, stationarity gives
the same distribution on each unit interval. The price of
summing their contributions depends on how much of the mean
of the local norm lies at very large values. For $\alpha>2$
the mean is exponentially larger than its typical size on
the $T$ scale. The distant intervals then determine the
size even of small moments of the entire norm.

Our use of logarithmic covariance follows the comparison
method of Kahane \cite{Kah}. For related constructions and the
critical normalization see \cite{SWprime,DRSV,RV}.
Hu, Kim and Kriechbaum \cite[Theorem~1]{HKK} treat convergence
of the subcritical and critical measures as the prime cutoff
grows and the line is approached from the right at arbitrary
relative speeds. For the supercritical scaling in the Gaussian
model see \cite[Theorem~2.2]{MRV} and \cite[Theorem~A]{BHair}.
The change of normalization near the critical parameter also
appears in the branching random walk \cite[Theorem~1.1]{Pain}.

For $\alpha<1$ fixed, the logarithmic factor at $\alpha^2q=1$
in \eqref{eq:fixedhigh} has a precedent in the critical moment
asymptotic for mollified subcritical Gaussian chaos of Keating
and Wong \cite[Theorem~1.1]{KeWo}. Their parameters in dimension
one are $\gamma=\sqrt2\alpha$ and $p_c=1/\alpha^2$.
See also \cite{BKzeta,Czeta} on moments of moments of zeta.
Here we need finite-time estimates with the parameters allowed
to vary together.

The local moment calculation uses a
distinguished point in the interval. Factoring out the value at
that point leaves a sum over distance scales, with the power
of the integral reduced by one. Above the second moment this
leads to an induction. Below it the remaining power is negative
and the calculation involves a bridge.

After the unit interval we treat both frequency ranges in
\eqref{eq:energy}. This gives the positive moments. For small
and negative orders we compare the logarithms to maxima on the
same path. We control the number of terms close to a maximum
even when several maxima and endpoint values are prescribed.
This gives the first small disk estimates, the inverse moments,
the accuracy of the central law and the two profiles on the right.

Starting in Section~\ref{sec:balance} we return to the question
of cancellation at larger displacements. We first move the point
value relative to the integral by translating one block of a
Gaussian field. Then we keep one more factor in the comparison of
norms to measure when cancellation is possible. The explicit
orders in Section~\ref{sec:rules} involve a maximum with one
endpoint raised, or a power of the integral chosen according to
the size of the displacement. When the growth exponent of the
moments has a corner we must determine how much of this moment
comes from a prescribed interval of logarithmic sizes.

\section{Comparing fields of logarithms}\label{sec:compare}

We collect the comparison estimates, including the versions needed
for ratios. All constants in this section are independent of the
number of sites. A complex normal of variance one has independent
real and imaginary parts of variance $1/2$.

\subsection{The test functions}

Let $x$ be a vector of real field values. For finite positive
measures $\lambda_j$ of nonzero mass put
\begin{equation}\label{eq:test}
  D_j(x)=\int e^{b_j x(t)}\dd\lambda_j(t),\qquad
  F(x)=\exp G(\log D_1(x),\ldots,\log D_k(x)).
\end{equation}
Here the number $k$ is bounded, $|b_j|$ are bounded, and the
first three derivatives of $G$ are bounded. Different integrals
can use different parts of the vector. We allow deterministic
coordinates, repeated coordinates and atoms of any positive weight.
In particular a power of an integral, a ratio of such powers,
and $D/(1+D)$ are allowed. We start on finite sets.

For derivatives of order $j=1,2,3$ we have
\begin{equation}\label{eq:der}
     \|\nabla^j F(x)\|_1\le C F(x),\qquad
     e^{-C\|w\|_\infty}\le \frac{F(x+w)}{F(x)}
                             \le e^{C\|w\|_\infty}.
\end{equation}
The norm sums absolute values over all ordered tuples of
coordinates. Indeed the first derivative of a logarithm of
an integral is $b_j$ times the probability measure proportional
to the integrand. The next derivatives are the covariance
and third cumulant tensors, times the corresponding powers of
$b_j$. The sum of absolute values of each tensor is bounded by
expanding it as a finite combination of probability measures.
The chain rule gives \eqref{eq:der}. If all derivative bounds on
$G$ are $O(\delta)$, $0<\delta\le1$, the constants $C$ in
\eqref{eq:der} may be taken to be $O(\delta)$.

\begin{lem}\label{lem:gauss}
Suppose two Gaussian vectors have entrywise differences at most
$D$ in mean and covariance. The expectations of $F$ differ
by a factor $e^{O(D)}$. For $F=(\sum_i w_i e^{b x_i})^u$ with
$w_i>0$ and bounded $u$, the following one-sided statements
hold. Suppose the means and variances differ by at most $D$
and the second covariance is at most the first plus $D$ off the
diagonal. Then the first expectation is at most $e^{O(D)}$
times the second for $0\le u\le1$, and at least $e^{-O(D)}$
times the second for $u\le0$.
\end{lem}

\begin{proof}
Interpolate means and covariance matrices linearly. By Gaussian
integration by parts the derivative of the expectation is the
expectation of the contraction of the mean difference with
$\nabla F$ plus half the contraction of the covariance difference
with $\nabla^2 F$. Use \eqref{eq:der} on the logarithmic derivative.
In the one-sided case off-diagonal second derivatives have the
sign of $u(u-1)$, since after division by $F$ they are
$b^2u(u-1)$ times the product of two normalized weights.
\end{proof}

We will also vary just the covariances between blocks. Suppose
$F$ is a product of positive functions of disjoint blocks and the
total first derivative in each block, divided by its factor, is
bounded in absolute variation by $C$. Comparing to independent
blocks costs a factor between
\begin{equation}\label{eq:cross}
      \exp\left(\pm C^2\sum_{i<j}
             \sup_{s\in i,t\in j}|\Cov(x_s,x_t)|\right).
\end{equation}
Here and below this notation means the two bounds obtained from
the two signs. Only first derivatives of distinct factors occur
in the interpolation.

\subsection{Replacing the primes}

For all the points and all cutoffs on the same space, let
\begin{equation}\label{eq:Gfield}
      X_M(t)=\Re\sum_{\log\ell\le M}
                      g_\ell\ell^{-1/2-\iii t}
\end{equation}
with independent complex normals $g_\ell$ of variance one.
We also allow real displacements in each summand as in the
following lemma.

\begin{lem}\label{lem:replace}
In the expectation of \eqref{eq:test} one may replace coordinates
$\log|P_M(s+\iii t)|$ simultaneously by
$\Re\sum_{\log\ell\le M}g_\ell\ell^{-1/2-s-\iii t}$ at a cost
bounded in both directions. One may take $s\ge0$, or $s<0$
with $|s|M\le C$ and $M$ sufficiently large in terms of $C$.
One may omit any deterministic set of primes, possibly different
for each coordinate. All the fields use the same randomness at
a given prime. These logarithms, together with deterministic
coordinates, are the allowed fields in \eqref{eq:test} for
Theorem~\ref{thm:transfer}.
\end{lem}

\begin{proof}
At a prime $\ell$ the added vectors have mean zero and the
covariance matrices differ entrywise by $O(\ell^{-2})$.
Indeed the linear harmonics have the same covariance, the other
harmonics in the logarithmic series are orthogonal to the first,
and their sum is $O(1/\ell)$. Each perturbation $w$ has
$\EE(\|w\|_\infty^3 e^{C'\|w\|_\infty})\ll_{C'}\ell^{-3/2}$
by the series and the Gaussian tail, with a change of constant
for the first few primes. The bound uses one normal at the
prime for the entire vector. Condition on all other primes.
Taylor expansion through second order, using \eqref{eq:der}
for the remainder, gives a difference
$O(\ell^{-3/2}F(x))$ with $x$ the vector before this prime.
Both averages are at least $cF(x)$ by \eqref{eq:der}. The
relative errors are summable over primes.
\end{proof}

The lemmas apply to the stated integrals by approximation.
For fixed cutoffs, moments of all fixed orders of the integrals
against finite measures are bounded using moments at a point
and Jensen. For negative powers use the same argument on
a compact subinterval of positive mass, or the corresponding
atomic sum. This gives uniform integrability for products by
H\"older. For Gaussian fields on a compact interval below we
use continuous versions, or step functions on finitely many
subintervals with specified endpoint values. Riemann sums
and truncation of the frequency line therefore suffice.

\subsection{Errors in covariance}

Mertens' theorem and partial summation give, for $1\le m\le L$,
\begin{equation}\label{eq:mertens}
 \sum_{m<\log\ell\le L}\ell^{-1}\ll 1+\log(L/m),\qquad
 \sum_{\log\ell\le m}\frac{\log\ell}{\ell}\ll m .
\end{equation}
Hence replacing a cutoff $L$ by $m$ with a further displacement
$O(1/m)$ costs $O(1+\log(L/m))$ in every covariance, including
those against arbitrary unchanged coordinates of
Lemma~\ref{lem:replace}. The same bound holds if we keep cutoff
$L/2$ and displace to the right by $O(1/m)$ for $m\le L/2$.
Changing positive weights by a factor between $e^{\pm D}$
costs $e^{O(D)}$ in \eqref{eq:test} by the derivative bound on $G$.

For $M,N\ge1$ and $|t-u|\le C$ we have
\begin{equation}\label{eq:logcov}
   \Cov(X_M(t),X_N(u))=
     \tfrac12\min(\log M,\log N,\log^+(1/|t-u|))+O_C(1),
\end{equation}
with the usual infinite value for the last logarithm at equality.
Twice the covariance is the sum of
$\ell^{-1}\cos((t-u)\log\ell)$ to the smaller cutoff.
By the prime number theorem with error $O(xe^{-c\sqrt{\log x}})$
it differs by $O_C(1)$ from
$\int_1^{\min(M,N)}\cos((t-u)v)\dd v/v$. Split at $1/|t-u|$
and integrate by parts above it. For unbounded differences of
frequencies we shall need an estimate on average instead.

\section{Leaving out a set of primes}\label{sec:deletion}

We now work under the weights of Theorem~\ref{thm:transfer}.
For a set $I$ of primes write $H_I=\sum_{\ell\in I}1/\ell$.
Put a superscript $-$ on a weight or an integral to indicate
that the factors from $I$ are omitted in every field used in
that expression. Thus $\nu^-$ denotes the probability with
weight $F^-$, and under $\nu^-$ the phases in $I$ still have
their original joint law independently of the others.

\subsection{Changing the weight}

For every bounded real $d$,
\begin{equation}\label{eq:delete}
                 e^{-C H_I}\le
                 \EE_I (F/F^-)^d\le e^{C H_I},
\end{equation}
where $\EE_I$ integrates over $I$ under the original law.
At one prime the added vector of logarithms has mean zero and
maximum norm $O(\ell^{-1/2})$. Taylor expansion to first order
using \eqref{eq:der} bounds the relative change in the average
of $F^d$ by $C/\ell$ uniformly in all other coordinates.
For the finitely many small primes the lower estimate follows
from the second inequality of \eqref{eq:der}. Iterate these
bounds. In particular for $0<p<r$ fixed and $Y\ge0$,
\begin{equation}\label{eq:omit}
          \EE_\nu Y^p\le e^{C_{p,r}H_I}
                       \big(\EE_{\nu^-}Y^r\big)^{p/r}.
\end{equation}
Indeed the density ratio is $F/F^-$ times the ratio of the
normalizations, controlled by \eqref{eq:delete}. Apply
H\"older and that estimate again. The inequality also holds
with the two laws interchanged. On a block $m<\log\ell\le2m$
with $m\ge1$ the cost is bounded. On all primes up to $X$
it is at most polynomial in $L$.

We record some consequences, for either law when the superscript
$-$ is used. For $d>0$ fixed,
\begin{align}
 \EE_\nu(A_L^d+A_L^{-d})&\ll_d L^{C_d},\label{eq:polycost}\\
 \EE_\nu\left((\cE/\cE^-)^d+(\cE^-/\cE)^d\right)&\ll_d 1
                   &&\text{if }H_I\ll1 .\label{eq:normomit}
\end{align}
In fact the same argument as in \eqref{eq:delete} applies to
any of our tests in place of $F$. In a normalized expectation
of a ratio one can omit $I$ from the numerator, including
the weight, and from the normalizing expectation, at cost
$e^{O(H_I)}$. In \eqref{eq:polycost} omit all primes up to $X$,
leaving the deterministic squared norm $\pi/(1+hL)$.
For \eqref{eq:normomit}, $A_L^2$ is one of the integrals
in \eqref{eq:test} and, when present, $Q^2$ is obtained by
an atom. Thus $\cE^2$ is such an integral as well.

\subsection{Changing the cutoff or the argument}

Let $L^{1/3}\le m\le L$. Modify $A_L$ by replacing $P_L(\iii t)$
by $P_m(s+\iii t)$ with $|s|\le C/m$. Or, for $m\le L/2$,
use $P_{L/2}(s+\iii t)$ with $0\le s\le C/m$.
In either case one may also change the integration measure,
including its normalizing factor, by a factor between
$(2L/m)^{\pm C'}$. Denote the new norm by $A'$. Then
\begin{equation}\label{eq:normratio}
                 \EE_\nu(A'/A_L)^d\ll_d (2L/m)^{C_d}
                                     \qquad(d\in\R).
\end{equation}
To prove this, apply Lemma~\ref{lem:replace} in the numerator
and denominator. In the new field replace the coordinates
used in $A'$ by copies of those used in $A_L$. By
\eqref{eq:mertens} each covariance changes by at most
$C''(1+\log(L/m))$, also against any unchanged coordinate.
The integrals now cancel after undoing the change of measure.
Lemma~\ref{lem:gauss} gives \eqref{eq:normratio}.

Use the same argument for two products at zero. Put
\begin{equation}\label{eq:short}
             Z_i=\log|P_{\exp(i)}(0)|\qquad(i=0,1,\ldots).
\end{equation}
For $a<0$ let $Q_0=|P_{L/2}(\sigma)|^\alpha$. Then
\begin{equation}\label{eq:pointcomp}
   \EE_\nu\exp\left(d|\log Q-\alpha Z_r|+
                     d|\log Q-\log Q_0|\right)\ll_d 1
                                 \qquad(d>0).
\end{equation}
In fact
\begin{equation}\label{eq:multiplier}
  \sum_{\ell\le X}\ell^{-1}\left|
       e^{-\sigma\log\ell}-\one_{\log\ell\le e^r}\right|\ll1
\end{equation}
by \eqref{eq:mertens} and dyadic summation above $e^r$.
Changing $L$ to $L/2$ has bounded cost as well.
Expand the bound with both signs of each difference.
In each expectation the changes in all covariances are bounded.

Finally if $a\ge0$, $L^{1/3}\le M\le L$ and $aM<2$, then
\begin{equation}\label{eq:pointleft}
        \EE_\nu\left(\frac{|P_M(-a)|^\alpha}{A_L}\right)^d
                      \ll_d (1+aL)^d(2L/M)^{C_d}\qquad(d>0).
\end{equation}
Indeed $A_L^2$ dominates a constant times
$(1+aL)^{-2}L\int_0^{1/L}|P_L(\iii t)|^{2\alpha}\dd t$.
In this integral the field can be replaced by the constant
field at $-a$ with cutoff $M$, since the additional phase
changes for the primes up to $e^M$ cost
$O(L^{-1}\sum_{\log\ell\le M}(\log\ell)/\ell)=O(1)$
in the covariances. This proves \eqref{eq:pointleft}.

\section{From the Euler product to the sharp cutoff}\label{sec:arith}

We now return to the prime phases. Set
$c_n=d_\alpha(n)f(n)/\sqrt n$ and let $\cN_m$ consist of the
integers with all prime factors at most $e^m$, including one.
For $\lambda\ne0$ put
\begin{equation}\label{eq:kernel}
 K_\lambda(v)=
 \begin{cases}
 e^{-\lambda v}\one_{v\ge0},&\lambda>0,\\
 e^{-\lambda v}\one_{v<0},&\lambda<0.
 \end{cases}
\end{equation}
The first kernel gives a prefix and the second gives a tail.
For a real $s$ with $1/2+s>0$ define
\[
      U(v)=\sum_{n\in\cN_m} c_n n^{-s}K_\lambda(v-\log n).
\]
The series of absolute coefficient values converges at fixed
$m,s$, since the set of primes is finite. With the Fourier
transform $\wh U(t)=\int_\R U(v)e^{-\iii tv}\dd v$ we have
\begin{equation}\label{eq:planch}
      \int_\R|U(v)|^2\dd v=
       \frac1{2\pi}\int_\R
            \frac{|P_m(s+\iii t)|^{2\alpha}}{\lambda^2+t^2}\dd t .
\end{equation}
Indeed the kernel transforms to $1/(\lambda+\iii t)$ for
$\lambda>0$ and its negative for $\lambda<0$.

\subsection{Even moments and discretization at the primes}

For a positive integer $k$, deterministic coefficients $a_n$
and summation over integers generated by any set of primes,
\begin{equation}\label{eq:powercost}
  \left(\EE\left|\sum_n a_n f(n)\right|^{2k}\right)^{1/k}
                           \le \sum_n d_k(n)|a_n|^2 .
\end{equation}
To see this for finite sums, expand the $k$th power and
use orthogonality. Cauchy--Schwarz on each fibre of
$(n_1,\ldots,n_k)\mapsto n_1\cdots n_k$ costs at most
the number of ordered factorizations $d_k(n_1\cdots n_k)$.
This is at most $\prod_j d_k(n_j)$. Indeed for each prime one
can first list the prime factors of the product with repetitions
and allocate the list to $k$ boxes in order according to the
requested multiplicities. Recording the allocation from each
$n_j$ gives all the desired factorizations upon multiplication.
This proves \eqref{eq:powercost}. A limiting argument applies
when the right side is finite.

We will use $L^{1/3}\le m\le L$, $s\ge-C/m$, $s$ bounded,
and bounded nonzero $\lambda$. By \eqref{eq:powercost},
\begin{equation}\label{eq:l2}
    \sup_v\|U(v)\|_{2k}^2\le
    \sum_{n\in\cN_m}d_k(n)d_\alpha(n)^2 n^{-1-2s}
                                         \ll_k L^{C_k}.
\end{equation}
The local factor is
$1+k\alpha^2\ell^{-1-2s}+O_k(\ell^{-2-4s})$, uniformly by
the polynomial bounds on $d_k(\ell^j)$ and $d_\alpha(\ell^j)$
in $j$. Apply Mertens.

\begin{lem}\label{lem:mesh}
For any real $w$ and any interval $I\subset[L^{1/3},L]$,
\begin{equation}\label{eq:mesh}
  \EE\left|\sum_{\log\ell\in I}
       \frac{|U(w-\log\ell)|^2}{\ell}
       -\int_I|U(w-u)|^2\frac{\dd u}{u}\right|
                                  \ll_D L^{-D}
\end{equation}
for every fixed $D>0$, uniformly in the parameters above.
Either endpoint convention is allowed.
\end{lem}

\begin{proof}
Partition into cells of length $h_0=L^{-K}$ with a possible
shorter piece. The two measures differ in mass on each cell
by $O(e^{-c L^{1/6}})$ by the prime number theorem, and
each mass is $O(h_0)$ for large $L$. Replace $U(w-u)$ on
a cell by its value at the left endpoint. For each point of
the cell the mean square error in this replacement is
\[
     \ll h_0^2 L^C+
       \sum_{\substack{n\in\cN_m\\ w-\log n\text{ in the closed cell}}}
                   |c_n|^2 n^{-2s}.
\]
This uses orthogonality and the bounded derivative on the side
where the kernel is nonzero. The sums over jumps total
$O(L^C)$ over all cells, as each jump is counted at most twice.
Integrating and using Cauchy--Schwarz for the difference of
squares bounds the error by $O(L^C\sqrt{h_0})$. For the step
function the comparison costs $O(L^{C+1} h_0^{-1}e^{-cL^{1/6}})$.
Take $K$ sufficiently large in terms of $D$.
\end{proof}

In what follows $\Delta$ and its indexed variants denote
nonnegative errors depending on primes up to $X$ and satisfying
$\EE\Delta\ll_D L^{-D}$ for every $D>0$. The errors will be
absolute differences or sums of these with deterministic
weights of polynomially bounded total mass. In particular
\eqref{eq:mesh} needs no estimate of a random supremum over
translations. By \eqref{eq:l2} and the triangle inequality,
all fixed positive integral moments of the absolute difference
in \eqref{eq:mesh} are at most polynomial in $L$. Interpolating
with the first moment gives
\begin{equation}\label{eq:meshtilt}
             \EE_\nu\Delta^d\ll_{d,D}L^{-D}\qquad(d,D>0)
\end{equation}
for any such error or weighted sum. First use the interpolation
under the original law. Then use \eqref{eq:omit} on all primes
up to $X$, at a polynomial cost absorbed by increasing the
initial exponent $D$. Under the law omitting these primes from
the weight, the errors have their original distribution.

\subsection{A block of possible largest primes}

Let $L^{1/3}\le m\le L/2$. Consider terms whose largest prime
factor has logarithm in $(m,2m]$. Use the weight
$c_n e^{-a(L-\log n)}$, leaving the factor $\rho$ outside.
Write $Z_m^{\rm bl}$ for their sum over $\log n\le L$ in
the first case below and over $\log n>L$ in the second.
The value of $b$ depends on the block.
\[
 \begin{array}{c|c|c}
   &\text{condition}& b\\ \hline
   \text{prefix}& am\ge1&1/2\\
   \text{tail}& am<1&2 .
 \end{array}
\]
Thus $\lambda=a-b/m$ has the required sign and
$|\lambda|\asymp h+1/m$.
Factor the integer as $dn$, $n\in\cN_m$, where $d>1$ has
all its prime factors in the block. With $s=-b/m$ in $U$,
\begin{equation}\label{eq:block}
   Z_m^{\rm bl}=e^{-bL/m}\sum_{d>1}c_d d^{b/m}U(L-\log d),
\end{equation}
where $d$ is restricted as above. For fixed phases outside the
block, \eqref{eq:powercost} in the block gives
\begin{equation}\label{eq:blockvar}
 (\EE_{\rm bl}|Z_m^{\rm bl}|^{2k})^{1/k}
  \le e^{-2bL/m}\sum_{d>1}d_k(d)d_\alpha(d)^2
                                d^{-1+2b/m}|U(L-\log d)|^2 .
\end{equation}

\begin{lem}\label{lem:block}
For any fixed positive integer $k$,
\begin{equation}\label{eq:blockub}
  (\EE_{\rm bl}|Z_m^{\rm bl}|^{2k})^{1/k}\ll_k
         e^{-2bL/m}\left(\frac1m\int_\R|U(v)|^2\dd v+\Delta_m\right).
\end{equation}
The error satisfies \eqref{eq:meshtilt} and can be chosen
measurable with respect to the primes up to $e^m$.
\end{lem}

\begin{proof}
The weights of $d$ in \eqref{eq:blockvar} sum to $O(1)$ by
their Euler product and Mertens on the block. Those having a
squared prime factor have total weight $O(e^{-c m})$, by
summing the local factors of degree at least two. By
\eqref{eq:l2} their contribution inside the sum can go into
$\Delta_m$, with every required moment bound by the triangle
inequality and the argument for \eqref{eq:meshtilt}.

For each squarefree $d$ distinguish a prime $\ell\mid d$
and write $d=\ell d'$. Bound above by the sum over all such
choices. Drop all conditions on $d'$ except that its primes are
in the block, retaining separate weights of $\ell$ and $d'$.
The weight of $\ell$ is $O(1/\ell)$ since $\ell^{2b/m}\le e^{4b}$.
At fixed $d'$ apply \eqref{eq:mesh} with $w=L-\log d'$ on
$(m,2m]$. The integral is at most $m^{-1}\int |U(v)|^2\dd v$
and the sum of the weights of $d'$ is bounded. This gives
\eqref{eq:blockub}.
\end{proof}

\section{The upper estimate and the last primes}\label{sec:large}

We first prove the estimate for $S-P^*$ in
Theorem~\ref{thm:transfer}. Dividing by the norm in
\eqref{eq:energy} before summing the blocks keeps the same
argument valid for all fixed positive orders.

\subsection{One block relative to the norm}

Fix $d\ge1$ and let $I$ be the primes of the block in
\eqref{eq:block}. Set
\[
                 (A_m')^2=\frac1m\int_\R|U(v)|^2\dd v.
\]
This norm uses none of the primes of $I$. By \eqref{eq:planch}
and $|\lambda|\asymp h+1/m$ it is an allowed variant of $A_L$
in \eqref{eq:normratio}. Thus H\"older, \eqref{eq:omit} and
\eqref{eq:blockub}, with an integer $k>d$, give
\begin{align}
 \left\|Z_m^{\rm bl}/A_L\right\|_{L^d(\nu)}
 &\le \|A_m'/A_L\|_{L^{2d}(\nu)}
              \left\|Z_m^{\rm bl}/A_m'\right\|_{L^{2d}(\nu)}
                                                        \notag\\
 &\ll_d (2L/m)^{C_d}
              \left\|Z_m^{\rm bl}/A_m'\right\|_{L^{2k}(\nu^-)}
                                                        \notag\\
 &\ll_d (2L/m)^{C_d} e^{-bL/m}.                     \label{eq:blockp}
\end{align}
For the last step take the conditional moment in $I$ first.
After this integration the remaining factor is bounded in terms
of $\EE_{\nu^-}(1+\Delta_m/(A'_m)^2)^k$, which is bounded by
\eqref{eq:meshtilt}, \eqref{eq:polycost} and
\eqref{eq:normratio}. The law $\nu^-$ itself uses an allowed test.

\subsection{Where the prefix changes to a tail}

Take the dyadic partition from $L$ down to the remaining
cutoff $m_0\in[L^{1/3},2L^{1/3})$. The upper bounds in
\eqref{eq:blockp} are summable. Suppose first that $a\ge0$.
Use prefixes as long as $am\ge1$ for the lower endpoint $m$
of a block. If this lasts to the end, the remaining prefix on
$\cN_{m_0}$ has the form $e^{-bL/m_0}U(L)$ with $b=1/2$
and parameters as in \eqref{eq:block}. Its quotient by $A_L$
has negligible norm of every fixed order by \eqref{eq:l2},
\eqref{eq:omit} with all primes up to $X$ and
\eqref{eq:polycost}.

Otherwise the first block to use a tail has upper endpoint
$M$ with $aM<2$, possibly $M=L$. The remaining prefix on
$\cN_M$ equals
\begin{equation}\label{eq:switch}
     e^{-aL}P_M(-a)^\alpha
             -\sum_{m_0\le m\le M/2} Z_m^{\rm bl}
             -\text{the tail on }\cN_{m_0},
\end{equation}
summing over the remaining dyadic blocks with $b=2$.
Indeed $a<2/M$ makes the full product absolutely convergent.
The final tail is negligible by the same extraction with $b=2$.
For the product use \eqref{eq:pointleft}. When $M<L$ the
previous prefix implies $aM\ge1$, so $e^{-aL}$ absorbs the
loss. When $M=L$, $aL<2$ suffices.

For $a<0$ use tails from the start. Now the full product after
multiplication by $\rho$ is $P_L(\sigma)^\alpha=P^*$.
The same bounds apply to the tails before this multiplication.
We have proved, for every $d>0$ by monotonicity of norms,
\begin{equation}\label{eq:uppertail}
      \EE_\nu U_0^d\ll_d1,\qquad
                    U_0=\frac{|S-P^*|}{\rho A_L}.
\end{equation}
In particular $|S|/\cE\le 1+U_0$ has all fixed positive
moments uniformly bounded.

\subsection{The conditional variance}

Fix all phases with $\log\ell\le L/2$. The sum becomes
\begin{align}
      S&=B_0+\sum_{L/2<\log\ell\le L} b_\ell f(\ell),
                   & b_\ell&=\frac{\alpha\rho}{\sqrt\ell}
                                         G(L-\log\ell),\label{eq:lin}\\
  G(v)&=\sum_{\substack{n\in\cN_{L/2}\\ \log n\le v}}
                             c_n e^{-a(v-\log n)},&
  V^2&=\sum_{L/2<\log\ell\le L}|b_\ell|^2 .             \label{eq:V}
\end{align}
Here $B_0$ depends only on the fixed primes. No integer up to
$X$ has two prime factors greater than $\sqrt X$ counted with
multiplicity. The primes in $(X/2,X]$ give
\begin{equation}\label{eq:floor}
                      V\gg \rho/\sqrt L .
\end{equation}
With $\EE_>$ denoting expectation over the last primes under
the initial law, we have
\[
       \EE_>|S|^2=|B_0|^2+V^2\ge\tfrac12 J_{\rm ar}^2 .
\]
The other direction in the comparison between $J_{\rm ar}$
and $\cE$ requires a way to recover the energy when the final
variance is small.

\section{A lower bound by damping the variance}\label{sec:entire}

For $4\le A\le L^{2/3}$ and a positive constant $b$ define
\begin{equation}\label{eq:damp}
 W_{b,A}^2=\frac1{2\pi L}
       \int_{\R}\frac{|P_{L/2}(b A/L+\iii t)|^{2\alpha}}
                            {(a+b A/L)^2+t^2}\dd t
\end{equation}
when the denominator is nonzero. This notation for the square
root of an integral has two subscripts, to distinguish it from
the Brownian motion.

\begin{lem}\label{lem:damp}
With the errors of Section~\ref{sec:arith}, if $\sigma L\le2A$,
\begin{equation}\label{eq:dampplus}
         V^2/(\alpha^2\rho^2)
                  \ge W_{8,A}^2-e^{-4A}W_{4,A}^2-\Delta .
\end{equation}
If $\sigma L>2A$, write $Q_0=|P_{L/2}(\sigma)|^\alpha$. Then
\begin{equation}\label{eq:dampminus}
    V^2/\alpha^2\ge
     \tfrac12\rho^2\big(W_{1,A}^2-e^{-A/2}W_{1/2,A}^2-\Delta\big)
                         -C e^{-\sigma L}Q_0^2.
\end{equation}
In both cases $|a+b A/L|\asymp h+A/L$ for the two values
of $b$ that occur.
\end{lem}

\begin{proof}
For $\sigma L\le2A$ insert $e^{-8Av/L}$ into the amplitude
$G(v)$ in \eqref{eq:V}. The multiplier is at most one on
$0\le v\le L/2$. The damped function is $U$ of
Section~\ref{sec:arith} with $m=L/2$, $s=8A/L$ and
$\lambda=a+8A/L>0$. Apply \eqref{eq:mesh} and use
$1/(L-v)\ge1/L$. This gives the integral of the squared
damped function on $[0,L/2]$ divided by $L$, less $\Delta$.
The integral extends to the real line at a cost at most
$e^{-4A}$ times the full integral with $8$ replaced by $4$.
There is no contribution from $v<0$. Apply \eqref{eq:planch}
to get \eqref{eq:dampplus}.

If $\sigma L>2A$ write
\[
     G(v)=e^{\sigma v}P_{L/2}(\sigma)^\alpha - G_1(v),\qquad
     G_1(v)=\sum_{\substack{n\in\cN_{L/2}\\\log n>v}}
                                  c_n e^{\sigma(v-\log n)} .
\]
For $0\le v\le L/2$ the first term after multiplication by
$\rho$ has square at most $e^{-\sigma L}Q_0^2$ in modulus.
Use $|u-z|^2\ge |z|^2/2-|u|^2$ and the bounded sum of the
reciprocals of the primes in the last block. Dampen $G_1(v)$
by $e^{-Av/L}$, so the kernel now has
$\lambda=-\sigma+A/L<0$. Apply the mesh estimate to this
function. The extension beyond $L/2$ costs $e^{-A/2}$
times the integral with $A$ halved. For $v<0$ the tail is
the entire product times $e^{\sigma v}$, so this part after
normalization costs
\[
          \frac{\rho^2 Q_0^2}{2L(\sigma-A/L)}
                   \ll e^{-\sigma L} Q_0^2 .
\]
This proves \eqref{eq:dampminus}. In particular in both
inequalities the error from the prime mesh carries the full
factor $\rho^2$ in the estimate for $V^2$.
\end{proof}

\section{A planar density conditional on the small primes}
\label{sec:plane}

The estimates so far describe the size of a norm.
To say how close a complex sum can come to zero, we use the
individual coefficients in \eqref{eq:lin}.

\begin{lem}\label{lem:flat}
Uniformly in the phases at primes up to $\sqrt X$, one has
\begin{equation}\label{eq:flat}
               \max_{L/2<\log\ell\le L}
                         \frac{|b_\ell|}{V}\ll e^{-c\sqrt L}.
\end{equation}
Given these phases under the initial probability, the variable
$(S-B_0)/V$ has a twice continuously differentiable density $k_X$
for large $X$, with
\begin{equation}\label{eq:condgauss}
     \sup_{z\in\C}|k_X(z)-\pi^{-1}e^{-|z|^2}|=o(1),\qquad
     \sup_{z\in\C}\|\nabla^2 k_X(z)\|\ll1 .
\end{equation}
The estimates are uniform in the conditioning.
\end{lem}

\begin{proof}
Choose $b=e^{-c_0\sqrt L}$ with $c_0>0$ small.
If $\ell,\ell'$ are in the last block and their logarithms are
within $b$, the common terms of the coefficient at $\ell'$ are
those at $\ell$ times $(\ell'/\ell)^{a-1/2}$. The difference in
supports contains $O(b X/\ell+1)$ integers, all within $b$ in
logarithm of the relevant moving endpoint. On these terms
the exponential in $G$ is bounded even if $a<0$. By
Cauchy--Schwarz and \eqref{eq:l2},
\begin{equation}\label{eq:flatdif}
    \big|b_{\ell'}-(\ell'/\ell)^{a-1/2}b_\ell\big|
               \ll \rho L^C\sqrt{b+X^{-1/2}},
\end{equation}
since $X/\ell^2\le1$. If $|b_\ell|$ exceeds four times this
bound, take an interval in log scale of length $b$ on the
side of $\ell$ that stays inside the block. By the prime number
theorem it contains $\gg b\ell/L$ primes, all with coefficient
of modulus at least $|b_\ell|/2$ for large $L$.
This proves \eqref{eq:flat} in that case. In the other case use
\eqref{eq:floor}.

For $r_\ell=|b_\ell|/V$ the conditional characteristic function
on $\R^2$ is $\prod_\ell J_0(r_\ell|\xi|)$, with
$J_0(t)$ the circular average of $e^{\iii t\cos\theta}$.
We have $J_0(t)=1-t^2/4+O(t^4)$ near zero and for some $c>0$
\[
                  |J_0(t)|\le(1+c t^2)^{-1/4}.
\]
Indeed the modulus is strictly less than one away from zero.
For large $|t|$ remove intervals of length $O(|t|^{-1/2})$
at the stationary points and integrate by parts on the rest
to get $O(|t|^{-1/2})$. Decrease $c$ to cover the intermediate
compact set.

Fix a large integer $J$. By \eqref{eq:flat} we may partition
the radii into $J$ groups, each with sum of squares at least
$1/(2J)$. Fill the first $J-1$ groups up to the first crossing
of this threshold, using $\sum r_\ell^2=1$.
The product of Bessel functions is then bounded in modulus by
$(1+c|\xi|^2/(2J))^{-J/4}$. This remains integrable on
$\R^2$ after multiplication by $1+|\xi|^2$ for $J$ large enough.
On each compact set the characteristic functions converge uniformly
to $e^{-|\xi|^2/4}$ because $\sum r_\ell^4\le\max r_\ell^2$.
Fourier inversion proves \eqref{eq:condgauss}.
\end{proof}

\subsection{Passing from the conditional norm to the modulus}

Write $Y_0=|S|/J_{\rm ar}$. Under the initial law,
uniformly in the conditioning,
\begin{equation}\label{eq:conditional}
    \EE_>\big(Y_0^d+Y_0^{-u}\big)\ll_{d,u}1
                             \qquad(d>0,\ 0<u<2).
\end{equation}
Indeed Hoeffding's inequality on each coordinate of the
centred sum gives
$\PP_>(|S-B_0|>xV)\le4e^{-c x^2}$.
This handles the positive moments. The bounded density in
\eqref{eq:condgauss} gives a conditional bound $O_u(1)$
on the expectation of $(V/|S|)^u$ by integrating on the
unit disk after division by $V$. This suffices when
$|B_0|\le2V$. Otherwise on $|S|\ge |B_0|/2$ the reciprocal
of $Y_0$ is bounded. On its complement use H\"older with an
intermediate exponent $u'\in(u,2)$ for $V/|S|$. The remaining
factor is at most a constant times
\[
        (J_{\rm ar}/V)^u
                  \exp\big(-c(1-u/u')|B_0|^2/V^2\big),
\]
which is bounded as required.

To integrate under $\nu$, omit the primes in the last block
in the weight. Under $\nu^-$ the conditional estimate still
holds given all the outside primes. In \eqref{eq:omit} take
the higher exponent for the reciprocal strictly below two.
We obtain
\begin{equation}\label{eq:conditionalnu}
                \EE_\nu(Y_0^d+Y_0^{-u})\ll_{d,u}1 .
\end{equation}
\section{Finishing the transfer}\label{sec:transfer}

We work throughout under the weight of
Theorem~\ref{thm:transfer}. We first show that a small
conditional variance forces the product at the point to be
large in comparison with the integral, apart from a set
which is negligible for any fixed moment.

\subsection{The variance in the absence of a large point term}

For each fixed $N>0$ and $x\ge1$ we claim
\begin{equation}\label{eq:varsmall}
       \nu\{V< e^{-x}\rho A_L,\ Q\le e^x\rho A_L\}
                                              \ll_N e^{-Nx}.
\end{equation}
If $x>C_0T$ use \eqref{eq:floor} and \eqref{eq:polycost}
at order $2N$, taking $C_0$ sufficiently large in terms of $N$.
Suppose then $1\le x\le C_0T$.

Put $A=K(1+x)$ for a sufficiently large fixed $K$. For all
large $L$ we have $4\le A\le L^{2/3}$. In the relevant case
of Lemma~\ref{lem:damp} let $b$ be the larger of the two
parameters, so $b=8$ or $b=1$. By \eqref{eq:normratio} with
$m=L/A$, the ratios $W_{b,A}/A_L$ and $W_{b/2,A}/A_L$
have moments of every fixed real order bounded by a fixed
power of $2A$. Indeed the densities in the integrals have
ratio between constant multiples of $A^{-2}$ and one.
Consequently we may impose
\[
   W_{b,A}\ge e^{-x/2}A_L,\qquad
   W_{b/2,A}\le e^{A/8}A_L,\qquad
   \Delta\le e^{-2x}A_L^2
\]
outside a set of probability $O_N(e^{-Nx})$. For the first
condition use moment $-4N$, for the second use the first
moment and take $K$ large in terms of $N$. For the last
use \eqref{eq:meshtilt}, \eqref{eq:polycost} and the bound
on $x$.

If $\sigma L\le2A$, \eqref{eq:dampplus} now gives
$V\ge e^{-x}\rho A_L$ for $x$ sufficiently large.
If $\sigma L>2A$, on the event in \eqref{eq:varsmall}
we may further impose $Q_0\le e^x Q\le e^{2x}\rho A_L$
by \eqref{eq:pointcomp}, with the same probability cost.
After division by $\rho^2 A_L^2$, the last error in
\eqref{eq:dampminus} is then $O(e^{4x-2A})$.
The two errors inside the parenthesis after division by
$A_L^2$ are at most $e^{-A/4}$ and $e^{-2x}$.
This proves \eqref{eq:varsmall} for large $x$, which suffices.

If $\sigma L\le B$ for a fixed $B$, we can take $K>B$
and so use only \eqref{eq:dampplus}. This needs no condition
on $Q$. Integrating the resulting tail bound gives
\begin{equation}\label{eq:varinv}
            \EE_\nu(\rho A_L/V)^d\ll_{d,B}1
                        \qquad(d>0,\ \sigma L\le B).
\end{equation}

\subsection{The two ratios of norms}

Suppose $\rho A_L/J_{\rm ar}>e^x$. When $Q\le e^x\rho A_L$,
\eqref{eq:varsmall} bounds the probability. Otherwise,
by the triangle inequality,
\[
             e^x<\frac{Q}{\rho A_L}\le U_0+e^{-x}Y_0 .
\]
All positive moments on the right are bounded by
\eqref{eq:uppertail} and \eqref{eq:conditionalnu}. This gives
a bound $O_N(e^{-Nx})$ for every $N>0$ also in this case.
Consequently $\rho A_L/J_{\rm ar}$ has all fixed positive
moments bounded, and so does $Q/J_{\rm ar}$ since
\[
              Q/J_{\rm ar}\le Y_0+U_0\rho A_L/J_{\rm ar}.
\]
This proves the required estimate on $\cE/J_{\rm ar}$.

To control $J_{\rm ar}/\cE$ we avoid high inverse moments of
$Y_0$. Omit the last block in $F$ and in $\cE$. Under $\nu^-$,
conditional Jensen and the estimate following \eqref{eq:floor}
give for $r\ge2$
\[
     \EE_{\nu^-}(J_{\rm ar}/\cE^-)^r
                   \le 2^{r/2}\EE_{\nu^-}(|S|/\cE^-)^r .
\]
The right side is bounded by H\"older, \eqref{eq:normomit}
and $|S|/\cE\le1+U_0$ under the weight $F^-$.
Applying \eqref{eq:omit} and \eqref{eq:normomit} on the left
gives all fixed positive moments of $J_{\rm ar}/\cE$ under
$\nu$. Finally factor
$\cE/|S|=(\cE/J_{\rm ar})Y_0^{-1}$ and use H\"older with
an intermediate inverse order below two in
\eqref{eq:conditionalnu}. This proves \eqref{eq:all}.

\subsection{Products of sums}

Take $F=\prod_l\cE_l^{p_l}$, allowed by \eqref{eq:test}.
The ratio of expectations in \eqref{eq:mixednorm} is
\[
              \EE_\nu\prod_l(|S_l|/\cE_l)^{p_l}.
\]
For the upper bound apply H\"older. For $p_l<0$ allocate
reciprocal exponent $|p_l|/(2-\epsilon/2)$. Their sum is
at most $(2-\epsilon)/(2-\epsilon/2)<1$, leaving a fixed
positive proportion to divide among all other indices.
The estimates \eqref{eq:all} apply separately to every factor.
They also bound the expected absolute logarithm of each ratio.
Jensen gives the lower bound. This proves
Theorem~\ref{thm:transfer}.

\section{Brownian estimates for the local moment}\label{sec:barrier}

The local problem is to estimate, for a centred Gaussian field
$X(x)$ on $[0,1]$,
\[
                   Z=e^t\int_0^1 e^{2\alpha X(x)}\dd x .
\]
We assume the continuous field has covariance
\begin{equation}\label{eq:assume}
   \Cov(X(x),X(y))
       =\tfrac12\min(t,\log(1/|x-y|))+O(1).
\end{equation}
Only the bound on the error in \eqref{eq:assume} enters the constants.

\begin{prop}\label{prop:local}
For $t\ge0$ and $0\le q\le1$ one has
$\EE Z^q\asymp\cZ_t(q)$ with $\cZ$ as in \eqref{eq:localtable}.
The same conclusion holds on any interval of fixed positive length
after rescaling. At $\alpha=1$ or $\beta=\alpha q=1$ either adjacent
expression in \eqref{eq:localtable} gives the order.
\end{prop}

The agreement at the boundaries follows by substitution.
For the proofs we can use the factors
\[
     \left(\frac{\kappa_t}{\kappa_t+1-q}\right)^q
       \quad\text{and}\quad \kappa_t^{-2q}
\]
instead of $\kappa_t^q/(\kappa_t+1-q)$ in the first line
and $\kappa_t^{-2\beta}$ in the second line, respectively.
Indeed $(\kappa_t+1-q)^{1-q}\asymp1$, and
$\kappa_t^{2(\beta-q)}\asymp1$ since
$\beta-q=q(\alpha-1)$.
For the rest of the proof we use $T$ for the local
time $t$, which can be taken large. Changing it by a bounded
amount has bounded cost in \eqref{eq:assume} and in the table.

We will use two models. The first, on the real line, has covariance
\begin{equation}\label{eq:cone}
  \EE X_t^*(x)X_t^*(y)=\frac12\int_0^t(1-e^u|x-y|)_+\dd u
\end{equation}
and independent increments in time. Integrate real white noise
of intensity $\dd u\dd z$ on intervals in $z$ of length $e^{-u}$
centred at $x$ with weight $e^{u/2}/\sqrt2$. This gives
\eqref{eq:cone}, continuous on compact sets by the Gaussian
moment bound on increments. Its covariance satisfies
\eqref{eq:assume}. The second model has $T=nb$ with
$b=\log 2$. It is the binary branching random walk with
independent Gaussian steps of variance $b/2$. It starts at zero,
and the field is constant on each terminal dyadic interval.
Two points with a common prefix of $j$ bits are at distance at
most $2^{-j}$. The covariance $jb/2$ for their longest common
prefix is thus at most the right side of \eqref{eq:assume}
plus a bounded error. By Lemma~\ref{lem:gauss},
\begin{equation}\label{eq:treedom}
          \EE Z^q\ll\EE Z_{\rm tr}^q,\qquad
          Z_{\rm tr}=\sum_{|u|=n}e^{2\alpha X_u},
\end{equation}
where $X_u$ is the value at leaf $u$ and $0\le q\le1$. The tree also gives an
upper estimate for a sum over a grid with one point at a common
relative position in each terminal interval.

\subsection{Survival on a grid}

\begin{lem}\label{lem:survive}
For a fixed time step $b>0$, $D\ge0$ fixed, $y,d\ge0$ and
$n\ge1$,
\begin{equation}\label{eq:survive}
 \PP\{W_{jb}\le y+djb+D\log(1+jb),\ 1\le j\le n\}
       \ll_{b,D}(1+y)((1+n)^{-1/2}+d).
\end{equation}
\end{lem}

\begin{proof}
It suffices to take $0\le d\le1$. Write $p_j$ for the survival
probability to step $j$, with $p_0=1$, and $l_j$ for the boundary.
The expected distance below $l_j$ on survival, with the indicator
included, is at least $c\sqrt j\,p_j$. Indeed survival conditional
on $W_{jb}$ is decreasing in the endpoint, by the Gaussian bridge
formula. The conditional mean of $(-W_{jb})_+$ given survival
is therefore at least its unconditional mean, and this positive
part is bounded by the distance on survival.

Stop at the first crossing or at step $j$. The mean overshoot on
a crossing is bounded uniformly, since the threshold for the last
Gaussian increment is nonnegative. This follows by integrating
the conditional tail of a normal above such a threshold.
Optional stopping for the walk gives
\[
     \sqrt j\,p_j\ll 1+y+\sum_{i=1}^j(l_i-l_{i-1})p_{i-1}.
\]
Successive substitution bounds the right side by
$C(1+y)\exp(C'\sum_{i=1}^j(d+1/i)/\sqrt i)$.
It is $O(1+y)$ up to $j\le d^{-2}$, or at every time if
$d=0$. For larger $j$ use monotonicity of $p_j$.
\end{proof}

We use a density consequence. For $t=nb$, $x\in\R$ and $y,z\ge0$,
suppose the constraints on a walk ending at $W_t=x$ require
that on the first third it stay below $y+D\log(1+w)$ at grid
time $w$, and on the last third that
$W_{t-w}-x\le z+D\log(1+w)$ in reverse time. Its density at $x$
with these constraints is at most
\begin{equation}\label{eq:thirds}
    C (1+y)(1+z)(1+t)^{-3/2} e^{-c x^2/t}.
\end{equation}
Give the walk drift $x/t$. The two outside pieces cost at most
$C(1+y)(t^{-1/2}+|x|/t)$ and the same expression with $z$,
by Lemma~\ref{lem:survive} in the appropriate direction.
The intervening increments have a density bounded by $C/\sqrt t$.
Changing back to zero drift contributes $e^{-x^2/t}$, absorbing
the polynomial in $|x|/\sqrt t$. Times of fewer than three steps
follow from the free density.

\subsection{A bridge above a logarithmic curve}

For a Brownian motion killed at zero its transition density on the
positive half-line is
\begin{equation}\label{eq:killed}
 k_t(x,z)=\frac{e^{-(x-z)^2/t}-e^{-(x+z)^2/t}}{\sqrt{\pi t}}
                    \qquad(x,z>0).
\end{equation}
We shall need the following lower estimate for a curved boundary.

\begin{lem}\label{lem:arch}
Let $B$ be a Brownian bridge of duration $T$ from $x>0$ to $z>0$.
For fixed $K>0$ and $g(w)=K\log(1+\min(w,T-w))$,
\begin{equation}\label{eq:arch}
           \PP\{ B_w\ge g(w),\ 0\le w\le T\}
                       \gg_K 1-e^{-4xz/T}.
\end{equation}
\end{lem}

\begin{proof}
The expression on the right is the probability of positivity
by \eqref{eq:killed}. Put $B_w=x+(z-x)w/T+B_w^0$. Conditioned
on positivity,
\begin{equation}\label{eq:archmean}
                \EE[B_w^0\mid B\ge0]\ll \sqrt{w(T-w)/T}.
\end{equation}
Indeed the radius of a three-dimensional Brownian motion with
the same variance in each coordinate has transition density
$(z/x)k_t(x,z)$, by integrating the normal density over the
sphere of radius $z$. The ratios of radii cancel in the
finite-dimensional densities of a bridge. Thus the positive
bridge is the radius of a vector bridge with final direction
sampled conditionally on the radius. For each direction,
the norm of the interpolated vector is at most the interpolation
of the two norms. The expected norm of the centred part gives
\eqref{eq:archmean}.

Cameron--Martin translation by $-g$ in the centred bridge and
Jensen conditional on positivity bound the ratio of the two
probabilities from below by the exponential of the negative of
\[
       2\int_0^T\EE[B_w^0\mid B\ge0]\,(-\dd g'(w))
                              +\int_0^T|g'(w)|^2\dd w .
\]
Here integration by parts uses the zero endpoints of $B^0$.
The measure $-\dd g'$ is positive, including its atom at
$T/2$. The bound \eqref{eq:archmean} and the convergence of
$\int_0^\infty \sqrt w(1+w)^{-2}\dd w$ bound this expression
above in terms of $K$.
\end{proof}

\section{The local moment up to the critical power}\label{sec:below}

We prove the first line of \eqref{eq:localtable}. Write
$d=1-\alpha\ge0$, $\kappa=\kappa_T=d+s_T$ and $\delta=1-q$.
For the field in \eqref{eq:cone} set
\[
       N=\int_0^1 e^{2\alpha X_T^*(x)-\alpha^2T}\dd x.
\]
Its mean is one. We need
\begin{equation}\label{eq:sub}
                   \EE N^q\asymp
                       \left(\frac{\kappa}{\kappa+\delta}\right)^q.
\end{equation}
This suffices by Lemma~\ref{lem:gauss}. For the lower bound
it is enough to consider $3/4\le\alpha\le1$. Indeed increasing
$\alpha$ decreases $\EE N^q$ for this field. To check it,
differentiate the covariance of $2\alpha X_T^*$ in the Gaussian
interpolation formula. The derivative of the normalizing drift
cancels the terms from differentiating an exponential twice.
The terms left have sign $q(q-1)$ because the covariance kernel
is nonnegative. For $\alpha\le3/4$ the right side of
\eqref{eq:sub} is comparable to one.

\subsection{An upper bound using the critical martingale}

By \eqref{eq:treedom} use the tree and its normalized average
$N_{\rm tr}=e^{-(1+\alpha^2)T}Z_{\rm tr}$. Let $Y$ be the largest
value of $X_u-t$ over all vertices at times $t=jb$ including
the root. Since $\sum_{|u|=j}e^{2X_u-2jb}$ is a nonnegative
martingale starting at one,
\[
                 \PP(Y>y)\le e^{-2y}\qquad(y\ge0).
\]
Also
\begin{equation}\label{eq:leafcut}
      \EE[N_{\rm tr}\one_{Y\le y}]\ll (1+y)\kappa.
\end{equation}
For each summand tilt by its normalized exponential and retain
only the condition along its ancestral path. The path acquires
drift $\alpha$, so Lemma~\ref{lem:survive} gives
\eqref{eq:leafcut}.

If $\delta\le\kappa$ use Jensen. Otherwise divide the values of
$Y$ into intervals of length $1/\delta$, starting at zero.
On each use H\"older with the restricted mean to power $q$ and
the probability to power $\delta$. The bound is
\[
          \ll\sum_{j\ge0}
        \big((1+(j+1)/\delta)\kappa\big)^q e^{-2j}
                     \ll(\kappa/\delta)^q .
\]
We can always take $0<q<1$ in this argument since the two
endpoints are exact.

\subsection{A second moment below the line}

Return to \eqref{eq:cone}. Let $N_y$ be the integral defining
$N$ with each path required to stay below $w+y$ at all times
$0\le w\le T$. For $y\ge1$ and $3/4\le\alpha\le1$ we claim
\begin{equation}\label{eq:cutN}
        \EE N_y\gg\min(1,y\kappa),\qquad
        \EE N_y^2\ll e^{Cy}\kappa^2.
\end{equation}
For the first estimate, tilt at the chosen point. The distance
to the line starts at $y$ with drift $d$. Keep endpoints in
$y+dT+[\sqrt T,2\sqrt T]$ and use the probability of a
positive bridge.

For two points at distance $e^{-u}$ write $t=\min(u,T)$.
The tilt by both exponentials contributes at most $e^{2\alpha^2 t}$.
Until $t$ each marginal path under this tilt has mean
$2\alpha w+O(1)$ at time $w$, since
$\int_0^t e^{w-u}\dd w\le1$. After $t$ the two paths have
independent increments of drift $\alpha$. If their distances to
the line at $t$ are $z_1,z_2\ge0$, the conditional probability
of survival from then on is
\[
     \ll (1+z_1)(1+z_2)
                     \big(d+(1+T-t)^{-1/2}\big)^2
\]
by reflection, with the same bound when $t=T$. Use the arithmetic
mean of the two squares in place of the product. For each square
only keep the earlier constraints on that path. The two paths
need not agree before time $t$.

For either path the distance is bounded above, on the same
Brownian increments, by $x-(2\alpha-1)w+W_w$ with $x=y+C$.
On survival the expectation of the square of one plus its final
distance, including the survival indicator, is
\[
         \ll e^{Cy-(2\alpha-1)^2t}(1+t)^{-3/2}.
\]
For $t\ge1$ integrate $(1+z)^2 k_t(x,z)$ against the drift
factor $e^{2(2\alpha-1)(x-z)-(2\alpha-1)^2t}$.
Here $k_t(x,z)\ll xz t^{-3/2}$ and $2\alpha-1\ge1/2$.
For smaller $t$ the unrestricted second moment suffices.

The measure of the pairs in the distance variable is bounded by
$2e^{-t}\dd t$ below $T$ and a mass $2e^{-T}$ at $T$.
The three exponentials combine to $e^{-2d^2t}$. Splitting at
$T/2$ gives
\[
  \int_0^T (1+t)^{-3/2}
      \big(d^2+(1+T-t)^{-1}\big)\dd t\ll d^2+(1+T)^{-1}.
\]
The endpoint mass obeys the same bound after the exponential
factors are included. This proves \eqref{eq:cutN}.

Take $y=\max(1,1/(\kappa+\delta))$. Since $\delta y\ll1$,
interpolation between powers $q,1,2$ gives
\[
    \EE N^q\ge\frac{(\EE N_y)^{2-q}}{(\EE N_y^2)^{1-q}}
       \gg \left(\frac{\kappa}{\kappa+\delta}\right)^q .
\]
This finishes \eqref{eq:sub}.

\section{Upper estimates above the critical power}\label{sec:above}

Suppose $\alpha>1$. Throughout this section and the next let
\[
  d=\alpha-1,\quad s=s_T,\quad\kappa=d+s,\quad
  \delta=1-q,\quad \beta=\alpha q,\quad w=1-\beta .
\]
In particular $\delta-dq=w$. We first prove both upper
estimates on the tree in \eqref{eq:treedom}.

\subsection{A boundary depending on the time left}

For a vertex $u$ at time $t$ consider
$X_u-t+\ell_0(T)-\ell_0(T-t)$. Write $Y$ for the maximum over
all vertices including the root. We claim, for $y\ge0$,
\begin{align}
  \PP(Y>y)&\ll(1+y)e^{-2y},\label{eq:yupper}\\
  \EE[Z_{\rm tr}\one_{Y\le y}]&
     \ll e^{2\alpha m(T)}(1+y)e^{2dy} I(y),\label{eq:zyupper}\\
  I(y)&=\int_0^\infty (1+z)e^{-2dz-c(y-z)^2/T}\dd z .\notag
\end{align}
Give a single path drift one. Under this measure write $B_t=X_u-t$
at time $t$, and $l_t=y-\ell_0(T)+\ell_0(T-t)$. The density
for changing back, multiplied by the number of vertices at time
$t$, is $e^{-2B_t}$. On a first crossing at $t$ with $B_t=x>l_t$,
retain the constraints under $y$ on the first third. Reading back
from $x$ gives the upper boundary $\ell_0(v)$ after $v$ units of
reverse time, because $l_{t-v}-l_t\le\ell_0(v)$.
By \eqref{eq:thirds} the restricted density at $x$ is at most
$C(1+y)(1+t)^{-3/2}$. Integrate $e^{-2x}$ from $l_t$ to infinity
and sum using
\[
 \sum_{t=jb,\ 1\le j\le n}(1+t)^{-3/2}
               \left(\frac{1+T}{1+T-t}\right)^{3/2}\ll1 .
\]
This proves \eqref{eq:yupper}.

For \eqref{eq:zyupper} retain just the constraints along each
path. At $T$ write $x=y-\ell_0(T)-z$, $z\ge0$.
The backward boundary is $z+\ell_0(v)$, so the density is at
most $C(1+y)(1+z)T^{-3/2}e^{-c(y-z)^2/T}$ by \eqref{eq:thirds},
since $\ell_0(T)\ll\sqrt T$. Multiply by
$e^{2\alpha(T+x)-2x}$ and use
$e^{2\ell_0(T)}=(1+T)^{3/2}$. This gives the second claim.

\subsection{Moments with \texorpdfstring{$\beta\le1$}{beta at most one}}

Here $w\ge0$. If $d\ge s$ then $I(y)\ll\kappa^{-2}e^{-c'sy}$,
by splitting the integral at $y/2$. For $d<s$ the Gaussian
alone gives $I(y)\ll\kappa^{-2}(1+sy)$. When both $d<s$ and
$w<s$, Jensen already gives the desired bound. Indeed
\[
    \EE Z_{\rm tr}^q\le e^{q(1+\alpha^2)T}
                  =e^{2\beta T+qd^2T},
      \qquad s^{3\beta-2q-1}\asymp1
\]
in this corner, as required by \eqref{eq:localtable}.

In all other cases use intervals of width
\[
                        l=\max(1,1/(\kappa+w)).
\]
On $jl\le Y<(j+1)l$ apply H\"older with the probability at the
lower endpoint to power $\delta$ and the restricted mean at the
upper endpoint to power $q$. An atom at zero is covered by
the bound one. The factor $e^{2dql}$ is bounded, and
$e^{-2\delta jl+2dqjl}=e^{-2wjl}$. For $d\ge s$ the extra
decrease from $I$ gives overall decay $e^{-c(w+s)jl}$, since
$w+qs\gg w+s$. For $d<s$ we have $w\ge s$ and can absorb
the factor $1+s(j+1)l$ in half the exponential decay. Thus
\begin{align*}
 \EE Z_{\rm tr}^q
  &\ll e^{2\beta m(T)}\kappa^{-2q}
             \sum_{j\ge0}(1+(j+1)l)e^{-c(w+s)jl}\\
  &\ll e^{2\beta m(T)}\kappa^{-2q}
                              \frac{\kappa+w}{(s+w)^2}.
\end{align*}
The width of the intervals is important here. Unit intervals
would lose the numerator $\kappa+w$ when it is small.

\subsection{A lower tail on the binary tree}

For the other side of the moment transition we need an estimate
for the maximum $M_n^{\rm tr}$ at time $T=nb$ in the same tree.
For every fixed $a_0>0$,
\begin{equation}\label{eq:treeinv}
             \EE e^{a_0(m(T)-M_n^{\rm tr})}\ll_{a_0}1 .
\end{equation}
We include a proof. Fill in each edge by Brownian motion with
the given variance and put $c=m(T)/T$. Count leaves whose path
stays below $1+ct$ and ends between $cT-1$ and $cT$.
With drift $c$ the two requirements have probability
$\asymp T^{-3/2}$ by \eqref{eq:killed}, starting at distance
one and ending at distance between one and two. The change of
measure costs $e^{-c^2T+O(1)}$ on this event. Since
$e^{(1-c^2)T}\asymp(1+T)^{3/2}$, the expected count has
order one.

For a pair separating at time $t=jb$, let $u=T-t>0$.
Give all three path segments drift $c$. If the distance to the
boundary at separation is $z$, the change of measure costs at
most $C e^{-c^2(t+2u)-2cz}$. The exponential decay in $z$
comes from counting the common segment once. The killed kernels
on the segments are bounded by $C(1+z)(1+t)^{-3/2}$ and
$C(1+z)(1+u)^{-3/2}$, respectively, since the other endpoint
has distance between one and two. At $t=0$ use the atom $z=1$.
There are at most $e^{t+2u}$ ordered pairs of this type.
Integration gives the bound
\[
          C\frac{(1+T)^{(3/2)(1+u/T)}}
                     {(1+t)^{3/2}(1+u)^3}.
\]
For $t\le T/2$ it is $O((1+t)^{-3/2})$. For $t>T/2$
use $(1+T)^{u/T}\le1+u$. Thus the second moment is bounded
and there is a fixed positive probability of a value at least
$m(T)-1$.

For a deficit $x$ large choose $t$ the largest multiple of $b$
at most $\lambda x$, with $\lambda>0$ small. If
$\lambda x\le T/2$, the probability that any ancestor at time
$t$ is below $-x/2$ is at most $e^{t-x^2/(4t)}$. On the event that all ancestors are above that level, one
successful subtree suffices, since $m(T)-m(T-t)\le t$.
The probability of no success among the independent subtrees is
at most $\exp(-c_0e^t)$. If $\lambda x>T/2$, use a single
leaf and the Gaussian tail at $m(T)-x$. Choosing $\lambda$
sufficiently small gives a bound $O_D(e^{-Dx})$ for any fixed
$D>0$. This proves \eqref{eq:treeinv}.

\subsection{Moments with \texorpdfstring{$\beta\ge1$}{beta at least one}}

For any finite Gaussian field $(X_j)$ of variance $T/2$ the
identity
\begin{equation}\label{eq:mark}
 \EE\left(\sum_j e^{2\alpha X_j}\right)^q
    =e^{\beta^2 T}\sum_i\EE_i
                 \left(\sum_j e^{2\alpha(X_j-X_i)}\right)^{q-1}
\end{equation}
uses the probability of density $e^{2\beta X_i-\beta^2 T}$
in $\EE_i$. Expand one copy of the sum, then factor out its
chosen term inside the remaining power. Here $q-1=-\delta$.
The identity itself holds for all real $q$.

On the tree, the path to leaf $i$ now has drift $\beta$.
Read backwards, its last $t$ units of increments have sum
$\beta t-W_t$ for a Brownian motion $W$ on the grid.
The leaves branching away at this distance have an independent
first step and then a tree of duration $t-b$. By
\eqref{eq:treeinv} their largest value relative to that ancestor
is at least $m(t)$ up to a deficit having bounded exponential
moments of all fixed orders. This holds also for $t=b$.

From the path alone choose $t$ maximizing
\[
       H=\max_{t=jb,\ 0\le j\le n}
                              (W_t-(\beta-1)t-\ell_0(t)).
\]
Keep only the largest summand in the selected branch, using
$i$ itself when $t=0$. Conditional on the path, the selected
branch retains its original law. With $a_*=2\alpha\delta$ the
expectation on the right of \eqref{eq:mark} is bounded by
$C\EE e^{-a_* H}$. Lemma~\ref{lem:survive} and integration in
the boundary height give
\[
      \EE e^{-a_*H}\ll
      \min\big(1,(\beta-1+s)(1+1/a_*)\big)
                         \asymp\frac{\beta-1+s}{\kappa},
\]
taking one at $a_*=0$, since $\beta-1+a_*/2=d$.
There are $e^T$ leaves in \eqref{eq:mark}, proving the last
upper estimate of \eqref{eq:localtable}.

\section{Lower estimates from a distinguished point}\label{sec:tilt}

We finish Proposition~\ref{prop:local} for $\alpha>1$, keeping
the notation of Section~\ref{sec:above}. By Lemma~\ref{lem:gauss}
we may use the field \eqref{eq:cone}. Take $T=n\log 2$ and
write $b=\log 2$ as before. Averaging over $0<\theta<1$ the
sums on grids $(j+\theta)e^{-T}$, $0\le j<2^n$, gives the
integral with its factor $e^T$. By concavity it suffices to
prove the lower bound on each grid.

\subsection{Points at comparable distances}

Use \eqref{eq:mark} on the grid. For fixed $i$, arrange the
indices to each side of $i$ into groups
$2^{k-1}\le |j-i|<2^k$, and put $t=kb$ in such a group.
Under the tilted probability the difference $X_j-X_i$ has
mean $-\beta t+O(1)$ and variance $t+O(1)$.
Indeed the covariance of $X_i,X_j$ is
$(T-\log |i-j|)/2+O(1)$ for distinct indices.
The covariance of two differences at times $t,t'$ is at
least $\min(t,t')/2-O(1)$ by the triangle inequality.
Within a single group it is
\[
        \frac{t}{2}+\frac{t-\log\max(1,|j-l|)}2+O(1)
\]
for indices $j,l$. These formulas hold at the endpoints of
the grid as well.

Compare the differences to a field of means $-\beta t$
with a common term $-W_t$ and an additional independent field
\eqref{eq:cone} of duration $t$ for each group, on a grid of
spacing $e^{-t}$. At the distinguished site retain the
deterministic zero. The covariance between different groups
may decrease substantially near their boundary. An increase
is bounded by a constant, and the variances change by $O(1)$.
Since the outer power in \eqref{eq:mark} is $-\delta$,
Lemma~\ref{lem:gauss} gives a lower bound by this new model
up to a constant. Complete each group to a full grid of
$2^k$ sites. Adding terms to the denominator preserves the
lower bound.

For $t=kb$ write $U_t$ for the sum of the exponential masses
of the two additional fields divided by $e^{2\alpha m(t)}$.
They are independent of $W$. By the grid upper estimate just
proved, for a sufficiently small fixed $\eta>0$ such that
$\alpha\eta\le1/2$,
\begin{equation}\label{eq:auxmoment}
        \EE U_t^\eta\ll (d+s_t)^{-2\eta}\le\kappa^{-2\eta}.
\end{equation}
Consequently each expectation in \eqref{eq:mark} is bounded
below by a constant times
\begin{equation}\label{eq:auxsum}
      \EE\left(1+\sum_{t=kb,\ 1\le k\le n}
          e^{2\alpha(-W_t+wt-\ell_0(t))}U_t\right)^{-\delta}.
\end{equation}
For $K$ large fixed put
\[
 H_*=\sup_{0\le t\le T}\big\{-W_t+wt-\ell_0(t)
                          +K\log(1+\min(t,T-t))\big\}.
\]
Conditionally on $W$ the moment of order $\eta$ of the
parenthesis in \eqref{eq:auxsum} is
$O(\kappa^{-2\eta}e^{2\alpha\eta H_*})$, by subadditivity
and \eqref{eq:auxmoment}. It suffices to take
$2\alpha\eta K>1$ with fixed margin. Markov's inequality
gives, with $a_*=2\alpha\delta$,
\begin{equation}\label{eq:auxlow}
      \EE Z^q\gg e^{(1+\beta^2)T}
                        \kappa^{2\delta}\EE e^{-a_*H_*}.
\end{equation}

\subsection{Choosing the final height}

If $w\le0$, take $y=1/(a_*+s)$ and keep the endpoint of
$W_t-wt$ in $-wT+[\sqrt T,2\sqrt T]$. By
Lemma~\ref{lem:arch} applied after adding $y$ to the path,
the probability that $H_*\le y$ is at least
$c\min(1,y(s-w))$. Indeed the bridge can be required to
clear the logarithmic curve even without $\ell_0(t)$.
Now $a_*y\le1$, $-w+a_*/2=d$ and
$\kappa^{2\delta}\asymp1$ since $\delta\le d$.
This proves the last lower estimate in \eqref{eq:localtable}.

Let $w\ge0$ and take $\kappa^{-1}\le y\le2\kappa^{-1}$.
Write $l=(s+w)^{-1}$. Keep the endpoint of $W_t-wt$ at
$-\ell_0(T)-y+z$, $l\le z\le2l$. Its density there is at least
\[
      c s\,\exp(-w^2T+2w\ell_0(T)+2wy)
\]
because $wz\ll1$ and $y,z,\ell_0(T)\ll\sqrt T$.
The bridge raised by $y+t\ell_0(T)/T$ runs from $y$ to $z$.
Its probability to stay above the arch in Lemma~\ref{lem:arch}
is at least $c yz/T$, as $yz/T$ is bounded.
By concavity $\ell_0(t)\ge t\ell_0(T)/T$, so this event
implies $H_*\le y$. Integrating over $z$ gives
\begin{equation}\label{eq:auxprob}
    \PP(H_*\le y)\gg
       y e^{2wy}\frac{s^3 e^{-w^2T+2w\ell_0(T)}}{(s+w)^2}.
\end{equation}

When $a_*\ge s$, integrate \eqref{eq:auxprob} against
$a_*e^{-a_*y}\dd y$ on the specified range of $y$.
Since $a_*-2w=2d$ this supplies the factor
$a_*/\kappa^2\asymp(\kappa+w)/\kappa^2$ in place of
$y e^{2wy}$. When $a_*<s$, use $y=1/\kappa$ alone,
since then $\kappa\asymp s$, $w<s$ and $a_*y\le1$.
The same lower estimate results. Finally
\[
 e^{(1+\beta^2)T-w^2 T+2w\ell_0(T)} s^3
                          =e^{2\beta m(T)},\qquad
        \kappa^{2\delta-2}=\kappa^{-2q}.
\]
Substitution into \eqref{eq:auxlow} proves the middle line of
\eqref{eq:localtable} and finishes Proposition~\ref{prop:local}.

\section{A lower bound from one path}\label{sec:direct}

Here is a second proof of the lower bound around $\beta=1$
and on the whole side $\beta\ge1$. It uses no estimate on the
tree. Its point is that on a favourable path at one site, the
conditional mean of a sum with exponent \emph{two} already
controls the mass with exponent $2\alpha$.

Suppose $\alpha\ge1$, $0\le q\le1$ and
$\beta=\alpha q\ge1-Cs_T$ for fixed $C\ge0$. Then
\begin{equation}\label{eq:direct}
 \EE\left(\frac1L\int_0^1|P_L(\iii t)|^{2\alpha}\dd t\right)^q
     \gg_C e^{(1+\beta^2-2q)T}
               \frac{s_T+(\beta-1)_+}{s_T+\alpha-1}.
\end{equation}
In particular $1+\beta^2-2q=(2\alpha-2)q+(1-\beta)^2$.
For fixed $\alpha>1$ and $0\le1-\beta\le Cs_T$, this gives
the lower bound $c_{\alpha,C}e^{(2\alpha-2)qT}/\sqrt T$
discussed in Section~\ref{sec:route}.

By Section~\ref{sec:compare} we may use \eqref{eq:cone},
rounding $e^T$ to an integer in that model at bounded cost.
By concavity use the grids $(j+\theta)e^{-T}$ as before.
With $X_j$ the terminal field at the grid points, use
\eqref{eq:mark}. Under the weight at site $i$, its path read
backwards in increments,
\[
          Y_s=X_T^*(x_i)-X_{T-s}^*(x_i),
\]
has drift $\beta$ and variance $s/2$ at time $s$. Set
$h_1=(s_T+\alpha-\beta)^{-1}$. Consider the event
\begin{equation}\label{eq:gooddirect}
             Y_s\ge s+\log(1+s)-h_1\quad(0\le s\le T).
\end{equation}
For $j\ne i$ put $d=|j-i|$, $u=\log d$ and $k(s)=(1-de^{-s})_+$.
Regression of the Gaussian increments at $j$ on those at $i$
gives the exact conditional expectation
\[
 \EE_i\big[e^{2(X_j-X_i)}\mid Y\big]
  =\exp\left(-2\int_0^T (1-k(s))\dd Y_s+
                         \int_0^T(1-k(s)^2)\dd s\right).
\]
The tilt is measurable in $Y$. The last integral is at most $u+2$.
By integration by parts the first integral before its multiplier
$-2$ is a weighted average of $Y_s$ over $s\ge u$, including a
terminal atom, since $1-k$ equals one up to $u$ and then decreases.
On \eqref{eq:gooddirect} it is at least $u+\log(1+u)-h_1$. Hence
\[
  \EE_i\left[\sum_j e^{2(X_j-X_i)}\ \middle|\ Y\right]
       \ll e^{2h_1}\left(1+\sum_{d\ge1}\frac1{d(1+\log d)^2}\right)\ll e^{2h_1} .
\]
The sum with exponent $2\alpha$ is at most the power $\alpha$
of this sum with exponent two. By Markov, with conditional
probability at least $1/2$ on \eqref{eq:gooddirect}, the latter
sum is at most $C_1 e^{2h_1}$. The power $q-1$ of the sum with
exponent $2\alpha$ is then bounded below by a positive constant,
since $\alpha(1-q)h_1\le1$.

Write $Y_s=\beta s+W_s$. Restrict $W_T$ to the interval
$[(C+2)\sqrt T,(C+3)\sqrt T]$, of probability bounded below.
Conditionally on the endpoint,
\[
                Y_s-s+h_1-\frac{s}{T}\log(1+T)
\]
is a bridge from $h_1$ to $z\ge h_1+\sqrt T+(\beta-1)_+T$
for large $T$. By concavity,
$\log(1+s)-(s/T)\log(1+T)\le\log(1+\min(s,T-s))$.
Lemma~\ref{lem:arch} thus bounds the conditional probability
of \eqref{eq:gooddirect} from below by a constant times
\[
   \min(1,h_1(s_T+(\beta-1)_+))
          \asymp_C \frac{s_T+(\beta-1)_+}{s_T+\alpha-1}.
\]
For $\beta\ge1$ use $\alpha-1=(\alpha-\beta)+(\beta-1)$.
For $\beta<1$ use $1-\beta\le Cs_T$. Now sum over $e^T$
sites in \eqref{eq:mark}. The grid spacing and the factor
$1/L$ together supply $e^{-2qT}$, proving \eqref{eq:direct}.

\section{Summing contributions on a common walk}\label{sec:walk}

We need a moment estimate twice, for groups of points at
comparable distances and for frequency bands near zero. No
independence is needed among the random coefficients.

\begin{lem}\label{lem:walk}
Fix $b>0$ and take
\[
        U_i=e^{2\alpha W_{ib}}D_i\qquad(0\le i\le n)
\]
where the vector $(D_i)$ is nonnegative and independent of $W$.
Suppose $0<r\le r_{\max}$ for a fixed $r_{\max}$. All moments
of order $r$ used below are assumed finite. If $r$ is bounded
away from zero, then
\begin{equation}\label{eq:walk}
      \EE\max_i U_i^r\asymp \EE\left(\sum_i U_i\right)^r
                                \asymp\sum_i\EE U_i^r .
\end{equation}
For $0<r\le1$, divide the indices in order into groups $G$ of
length $\lceil r^{-2}\rceil$, allowing a shorter last group.
Uniformly down to zero,
\begin{equation}\label{eq:walksmall}
             \EE\max_i U_i^r\gg\sum_G\max_{i\in G}\EE U_i^r .
\end{equation}
If the $D_i$ are deterministic then also
\begin{equation}\label{eq:walkdet}
       \EE\left(\sum_i U_i\right)^r
                      \ll\sum_G\max_{i\in G}\EE U_i^r .
\end{equation}
Constants may depend on $b,r_{\max}$ and the interval for $\alpha$.
\end{lem}

\begin{proof}
Cauchy--Schwarz on the coefficients and the Gaussian moment
formula give
\begin{equation}\label{eq:pair}
  \EE U_i^{r/2}U_j^{r/2}
   \le e^{-\alpha^2 r^2 b|i-j|/4}
                           \sqrt{\EE U_i^r\,\EE U_j^r}.
\end{equation}
On any set of indices with successive gaps at least $c/r^2$
for a fixed $c>0$, the exponential has bounded row sums.
Hence $\EE(\sum_i U_i^{r/2})^2\ll\sum_i\EE U_i^r$ there.
Use
$\sum_i U_i^r\le(\max_i U_i)^{r/2}\sum_i U_i^{r/2}$
and Cauchy--Schwarz. This proves the lower bound on the
maximum in \eqref{eq:walk} when $r$ is bounded below.
For \eqref{eq:walksmall} select the index of largest moment
in each group and use every second group, taking the better
of the two classes.

For the upper bound in \eqref{eq:walk} let $k\ge r_{\max}$
be a positive integer. Bound the power of the sum by
$(\sum_i U_i^{r/k})^k$. In the expansion, H\"older on the
coefficients bounds the expectation for indices $i_1,\ldots,i_k$
by
\begin{equation}\label{eq:walkloss}
 \exp\left(-\frac{\alpha^2r^2 b}{k^2}
          \sum_{a<c}|i_a-i_c|\right)
                       \prod_{a=1}^k(\EE U_{i_a}^r)^{1/k}.
\end{equation}
Indeed the variance of the average of the $k$ walk values is
the average of their variances less the sum of the variances
of their pairwise differences divided by $k^2$.
Bound the geometric mean by the arithmetic mean. For each
term of the latter keep only the distances to its own index
in the exponent. Summing the other indices then costs a bounded
factor for $r$ bounded below. This proves \eqref{eq:walk}.

For \eqref{eq:walkdet} on a group of length at most $m=\lceil
r^{-2}\rceil$ starting at $i_0$, factor out $e^{2\alpha W_{i_0b}}$.
The remaining exponential has maximum with bounded $r$th
moment by reflection, since $r\sqrt m$ is bounded. Also $m^r$
is bounded. Thus the cost of the group is at most a constant
times $e^{\alpha^2 r^2 i_0 b}\max_{i\in G}D_i^r$.
Finish by subadditivity over groups.
\end{proof}

All the group estimates still hold when the prescribed length
is changed by a factor bounded above and below. Each group
then meets only a bounded number of the old groups and conversely.

\section{Local moments above order one of the mass}\label{sec:high}

\begin{prop}\label{prop:high}
For $Z$ as in Section~\ref{sec:barrier}, $t\ge0$ and
$1<q\le q_{\max}$ with $q_{\max}>1$ fixed, the estimate
$\EE Z^q\asymp\cZ_t(q)$ holds with \eqref{eq:hightable}.
It is uniform as $q$ decreases to one.
\end{prop}

The two exponential terms after distributing the prefactor
in \eqref{eq:hightable} have exponents $1+\beta^2$ and
$(1+\alpha^2)q$. The former comes from one marked site and
the latter from the mean raised to the power $q$. Near equality
we must also include intermediate distance scales.

\subsection{Reducing the power by one}

For this section write $\delta=q-1>0$,
$\lambda=\delta(1-\alpha^2q)$. Write $T$ for the time, which
we can round to $nb$ with $b=\log 2$ at bounded cost. For
the table this follows from the bounded exponents and from
the two endpoint terms. Use the field \eqref{eq:cone} on
a grid of $2^n$ sites of spacing $e^{-T}$, one at the left
end of each cell. The piecewise constant extension changes
every covariance by $O(1)$, since distances change by at most
$e^{-T}$ and distances less than $e^{-T}$ can be replaced by
$e^{-T}$ in \eqref{eq:assume}. Thus Lemma~\ref{lem:gauss}
compares the moment to that of the sum on the grid.

Mark a site $i$ using \eqref{eq:mark}. Group the other sites on
each side by $2^{l-1}\le |j-i|<2^l$, at time $t=lb$.
Separate the two parities of $l$. For a bounded number of
nonnegative terms the power $\delta$ of their sum is comparable
to the sum of their powers, uniformly for $\delta$ bounded
above. Apply this to the four families and the term at $i$.

Within a family, two different groups of times $t<t'$ have
mutual distances comparable to $e^{t'-T}$. By the covariance
calculation in Section~\ref{sec:tilt}, the differences $X_j-X_i$
in these two groups have covariance $t/2+O(1)$. Thus we can
use a two-sided comparison with one common term $W_t-\beta t$
and an independent field of time $t$ in each group.
For an upper estimate complete a partial group in this model
to $2^{l-1}$ sites. For the lower estimate at least one side
of $i$ has every group complete through time $T-b$.
Recombine the parities using the same walk, again at bounded
cost regardless of dependence. The additional fields may be
taken independent of each other and of the walk.

Write $Z_t'$ for the sum of the additional exponentials in
a full group at time $t$. The sites now have spacing $e^{-t}$
on an interval of length $1/2$. By bounded rescaling and the
grid comparison its moments have the same orders as those of
$Z$ at time $t$. Define
\[
       D(s)=\EE\left(1+\sum_{\substack{t=lb\\1\le l,\ t\le s}}
              e^{2\alpha(W_t-\beta t)}Z_t'\right)^\delta .
\]
The $e^T$ choices of $i$ in \eqref{eq:mark} give
\begin{equation}\label{eq:highermark}
             D(T-b)\ll e^{-(1+\beta^2)T}\EE Z^q\ll D(T).
\end{equation}

\subsection{Small remaining power}

Let $0<\delta\le1$. For an upper bound on $D(T)$, condition
on $W$ and replace $Z_t'$ by its mean, of order
$e^{(1+\alpha^2)t}$, using Jensen. The resulting contribution
at time $t$ has moment of order $\delta$ comparable to
\[
            e^{(\delta(1+\alpha^2-2\alpha\beta)
                                      +\alpha^2\delta^2)t}
                                 =e^{\lambda t}.
\]
By \eqref{eq:walkdet} the cost is bounded by a constant times
the sum of maxima of this exponential in groups of length
$\lceil\delta^{-2}\rceil$, including time zero. The latter
sum has order
\begin{equation}\label{eq:highergroups}
                1+e^{\lambda T}+\delta^2\int_0^T e^{\lambda t}\dd t .
\end{equation}
Indeed for a monotone sequence the sum of group maxima dominates
the global maximum and the total sum divided by the group length.
Conversely it is at most the sum of the complete group averages
plus twice the global maximum, by telescoping. The grid step
is fixed, and a change from $T$ to $T-b$ has bounded cost.

If $\lambda\le-\delta^2/4$ the expression \eqref{eq:highergroups}
is bounded. The marked site alone gives the lower bound.
Otherwise $\alpha^2(1+\delta)<1+\delta/4$ implies
$1-\alpha\gg\delta$. By Proposition~\ref{prop:local} at power
$\delta$ we then have
\[
                 \EE (Z_t')^\delta\asymp e^{(1+\alpha^2)\delta t}
\]
since $\kappa_t\gg\delta$ and $(c\delta)^\delta$ is bounded
below for fixed $c>0$. Now use \eqref{eq:walksmall} in
$D(T-b)$ with the actual random coefficients. The same sum
of maxima gives the lower bound.

\subsection{Induction for the remaining orders}

Suppose $\delta\ge1$. Increase the upper bound on $q$ by one
at a time, so the formula is available at order $\delta$,
including the elementary mean at $\delta=1$.
By \eqref{eq:walk} we can add the individual moments in $D(s)$.
Jensen now gives the lower bound $c e^{\lambda t}$ for the term
at $t$. Their sum with the initial one is comparable to
\eqref{eq:highergroups} since $1\le\delta\le q_{\max}$.

For the upper estimate multiply the induction bound at
$\delta$ by $e^{(\alpha^2\delta^2-2\alpha\beta\delta)t}$.
Up to a constant the resulting bound is
\[
 e^{\lambda t}+e^{(1-2\alpha^2\delta)t}
       \left(1+(\delta-1)^2
                   \int_0^t e^{(\delta-1)(1-\alpha^2\delta)v}\dd v\right).
\]
If $\alpha^2\delta\le1-c$ for fixed $c>0$, this is
$O_c(e^{\lambda t})$ by integration, using
$1-2\alpha^2\delta+(\delta-1)(1-\alpha^2\delta)=\lambda$.
Take $c<\min(1/4,1/(2q_{\max}))$. In the remaining range
$\alpha^2q>(1-c)(1+1/\delta)$ exceeds one by a fixed amount.
Both $\lambda$ and $1-2\alpha^2\delta$ are then bounded
above by a negative constant. The bound is
$O((1+t)e^{-c't})$ for some $c'>0$, hence summable.
This completes the induction and proves Proposition~\ref{prop:high}.

\section{Covariances on distant intervals}\label{sec:far}

On the positive half-line define
\begin{equation}\label{eq:halfline}
 B_j^2=\frac1L\int_j^{j+1}|P_L(\iii t)|^{2\alpha}\dd t,\qquad
 A_+^2=\frac1L\int_1^\infty |P_L(\iii t)|^{2\alpha}\frac{\dd t}{t^2}.
\end{equation}
We will sometimes take expectations with a weight $F$ of the form
\eqref{eq:test} depending on the logarithms $\log|P_M(0)|$ for
any finite set of cutoffs $M\ge1$. Write
$\EE_\nu H=\EE(FH)/\EE F$. Bounds can depend on the constants
in \eqref{eq:der} and the fixed parameters of the test class.
In particular we allow $F=1$.

\begin{prop}\label{prop:far}
For $0<p\le p_{\max}$ with any fixed $p_{\max}\ge 2$,
\begin{equation}\label{eq:far}
           \EE A_+^p\asymp\cH_T(p).
\end{equation}
For $0<p_0<1$ fixed and every fixed $d>0$,
\begin{equation}\label{eq:farquotient}
   \EE_\nu\left((A_+/\mu)^{p_0}+(\mu/A_+)^d\right)\ll_{p_0,d}1 .
\end{equation}
The results hold also for the negative half-line, or with a factor
in the integrand of $A_+^2$ bounded above and below by positive
constants.
\end{prop}

It suffices to prove both statements for the Gaussian fields in
Section~\ref{sec:compare}. Moreover, take a smooth nonincreasing
function $\psi$ on $[0,\infty)$ with values in $[0,1]$, equal
to one up to one and zero from two on. We may use
\begin{equation}\label{eq:smoothfield}
         \wt X_M(t)=\Re\sum_\ell
               g_\ell\ell^{-1/2-\iii t}\psi((\log\ell)/M)
\end{equation}
in place of every $\log |P_M(\iii t)|$, including the sites at
zero in $F$. Indeed each covariance changes by $O(1)$ by
\eqref{eq:mertens}. Apply the comparisons to the numerator
and denominator of a weighted expectation separately.
We use the notation in \eqref{eq:halfline} also in this model,
with the integrands $e^{2\alpha\wt X_L(t)}$. Write $B=B_1$
and $\bar\mu=\EE B$, with expectation under the original
Gaussian probability. By Propositions~\ref{prop:local} and \ref{prop:high},
\begin{equation}\label{eq:onec}
          \EE B^p\asymp\cC_T(p)\quad(0\le p\le p_{\max}),
            \qquad \bar\mu\asymp\mu .
\end{equation}

The covariance need only be small on average over the separation
of intervals. To obtain arbitrary inverse moments, we will also
need this average on a progression after removing the small primes.

\begin{lem}\label{lem:osc}
Let $\chi$ be smooth, nondecreasing, zero up to one and equal
to one from two on. For $H\ge1$ and integers $j\ge1$ set
\begin{align*}
 b_{L,M,H}(u)&=\chi(u/H)^2\psi(u/L)\psi(u/M),\\
 \Lambda_j(H)&=\sup_{\substack{w\ge1,\ |w-j|\le1\\M\ge1}}
       \left|\sum_\ell\ell^{-1-\iii w}b_{L,M,H}(\log\ell)\right|.
\end{align*}
For any fixed $C>0$,
\begin{equation}\label{eq:osc1}
       \sup_{U\ge1}\frac1U\sum_{1\le j\le U}e^{C\Lambda_j(1)}
                      \ll_C1 .
\end{equation}
This also holds with the factor $\chi^2$ omitted. For $x$
sufficiently large set $H=x^4$ and $D=\lceil e^{x/8}\rceil$.
Then for every $N>0$
\begin{equation}\label{eq:osc2}
  \sup_{U\ge1}\frac1U\sum_{1\le j\le U}
             (e^{C\Lambda_{Dj}(H)}-1)\ll_{C,N} e^{-Nx}.
\end{equation}
Both bounds are uniform in $L$.
\end{lem}

\begin{proof}
Consider first a block $R<\log\ell\le2R$, with $R\ge1$.
On the window $w\ge1$, $|w-j|\le1$, let $E_j(R)$ be the
supremum over $w$ and $R\le u\le2R$ of
\[
       \left|\sum_{R<\log\ell\le u}\ell^{-1-\iii w}
                  -\int_R^u e^{-\iii w t}\frac{\dd t}{t}\right|.
\]
We have $E_j(R)\ll1$ by Mertens and
\begin{equation}\label{eq:blockerror}
             \frac1U\sum_{j\le U}E_j(R)\ll e^{-c\sqrt R}.
\end{equation}
For $U\le e^{c_0\sqrt R}$ and $c_0>0$ small, partial
summation with the prime number theorem gives this pointwise,
with error $O((1+U)e^{-c_1\sqrt R})$, $c_1>c_0$.
For larger $U$ the integral alone has mean bound
$O(\log(2U)/(UR))$ by integration by parts. For the sum
choose a grid in $u$ of mesh at most $e^{-c_0\sqrt R/8}$
and cardinality $O(1+R e^{c_0\sqrt R/8})$. The cost of
rounding is $O(e^{-c_2\sqrt R})$ by summing the prime
reciprocals over one grid interval with the prime number theorem.

For each grid point let $P(w)$ be the corresponding prime sum.
For $l=0,1$,
\[
       \frac1U\int_1^{U+1}|P^{(l)}(w)|^2\dd w
                    \ll (1+R)^C(e^{-R}+U^{-1}).
\]
For coefficients $a_n$ of the polynomial in the integrand
before squaring, the diagonal uses
$\sum_{n>e^R}\log^2(2n)/n^2$. The unnormalized off-diagonal
is bounded by a constant times
\[
     \left(\sum |a_n|\right)^2+(1+R)\sum n|a_n|^2.
\]
For $m<n\le2m$ use $1/\log(n/m)\le n/(n-m)$ and split the
product into squares. For $n>2m$ the first bound suffices.
Both terms are polynomially bounded in $1+R$. Now apply the
one-dimensional Sobolev inequality on the windows and sum over
the grid points. The bounded overlap, the grid cardinality and
$U>e^{c_0\sqrt R}$ give \eqref{eq:blockerror} by Cauchy--Schwarz.

Use the blocks $R=2^l H$, $l\ge0$. Partial summation preserves
the error bound up to a constant since $b_{L,M,H}$ has bounded
variation. In the exponential of the sum of the errors, adding
block $l$ costs at most $C'e^{C'(l+1)} E_j(2^lH)$ in the
difference, by the pointwise bound. Hence the mean excess over
one is $O_C(e^{-c'\sqrt H})$. Keeping only multiples of $D$
costs a factor at most $D$ in this last estimate, using the
full average up to $DU$.

The integral for the smooth weight on the full line of positive
logarithms is $O_k((wH)^{-k})$ for every integer $k\ge1$.
Indeed the $k$th derivative of $b_{L,M,H}(u)/u$ is
$O_k(u^{-1-k})$ on its support in $u\ge H$. Integrate by
parts $k$ times. This proves \eqref{eq:osc1}, including the
version without $\chi$ since the omitted part uses a bounded
set of primes. For \eqref{eq:osc2} use $\sqrt H=x^2$ in
the error and choose $k$ sufficiently large in terms of $N$
in the integral, where $w\ge D-1$.
\end{proof}

\section{From one interval to a half-line}\label{sec:aggregate}

In this and the next two sections we use the Gaussian model
\eqref{eq:smoothfield}. To describe a contribution at scale
$y>0$, put
\[
       H_j=\frac{B_j^2}{B_j^2+j^2y^2},\qquad
       p_j=\EE H_j,\qquad Z=\sum_{j\ge1}H_j,\quad S_*=\sum_{j\ge1}p_j .
\]
Under the initial probability, stationarity makes the $p_j$
decreasing. They are summable by the second moment of $B$.
We first show
\begin{equation}\label{eq:support}
 \EE_\nu\min(1,A_+^2/y^2)
          \asymp\min\big(1,\EE[(B/y)\min(1,B/y)]\big).
\end{equation}
In particular the weight at zero does not occur on the right.

Use \eqref{eq:cross} with the blocks of $F$ and of $H_j$, or
with the three blocks of $F,H_j,H_k$, where $k-j\ge2$.
For $H_j$ the required derivative bound follows from
$\dd\log(u/(1+u))/\dd\log u=1/(1+u)$.
Twice the absolute covariance of the fields in one interval
and at a point in $F$ is bounded by $\Lambda_j$ of
Lemma~\ref{lem:osc} without the cutoff $\chi$. For the two
intervals use $\Lambda_{k-j}$. Consequently
\begin{align}
 e^{-C\Lambda_j}p_j&\le \EE_\nu H_j\le e^{C\Lambda_j}p_j,
                                                        \label{eq:oneH}\\
 \EE_\nu H_jH_k&\le
       e^{C(\Lambda_j+\Lambda_k+\Lambda_{k-j})}p_jp_k .
                                                        \label{eq:twoH}
\end{align}
By \eqref{eq:osc1} and partial summation,
$\sum_j e^{C\Lambda_j}p_j\ll S_*$. The same sum with negative
sign is at least $c S_*$ by Cauchy--Schwarz. In
\eqref{eq:twoH} bound the exponential by the average of the
three individual exponentials with tripled coefficient. For
the one depending on $k-j$ use partial summation with
$p_{j+d}$ as a function of $d$ at fixed $j$. The diagonal
and immediate neighbours cost $O(S_*)$ by \eqref{eq:oneH}.
We obtain
\[
      \EE_\nu Z\asymp S_*,\qquad \EE_\nu Z^2\ll S_*+S_*^2 .
\]
Cauchy--Schwarz gives
\[
    \frac{(\EE_\nu Z)^2}{\EE_\nu(Z+Z^2)}
       \le \EE_\nu\frac{Z}{1+Z}\le \min(1,\EE_\nu Z).
\]
Since $j\le t\le2j$ on $[j,j+1]$,
$Z/(1+Z)\asymp\min(1,A_+^2/y^2)$. Finally
\[
          S_*=\EE\sum_{j\ge1}\frac{B^2}{B^2+j^2y^2}
                 \asymp\EE[(B/y)\min(1,B/y)]
\]
by splitting at $j=B/y$. This proves \eqref{eq:support}.

\subsection{Integrating the truncated contributions}

For $p$ in a compact subinterval of $(0,2)$,
\begin{equation}\label{eq:halfint}
 \EE_\nu A_+^p\asymp \bar\mu^p+
     \EE\left[B\one_{B>\bar\mu}\int_{\bar\mu}^B v^{p-2}\dd v\right].
\end{equation}
Indeed, integrate \eqref{eq:support} against $y^{p-1}\dd y$.
For a deterministic amplitude $b$ the left kernel integrates
to $(1/p+1/(2-p))b^p$. On $y\le\bar\mu$ the right side of
\eqref{eq:support} is comparable to one by retaining $B\ge\bar\mu/2$.
On $y\ge\bar\mu$ the outside minimum is unnecessary.
Outcomes with $B\le\bar\mu$ contribute at most
$B^2\bar\mu^{p-2}/(2-p)$, whose expectation is $O(\bar\mu^p)$.
With $B>\bar\mu$ there is the integral in \eqref{eq:halfint}
and the term $B^p/(2-p)$. The latter is absorbed using
\[
 B^p=B\bar\mu^{p-1}+(p-1)B\int_{\bar\mu}^B v^{p-2}\dd v .
\]
For fixed $0<p_0<1$ the integral is at most
$\bar\mu^{p_0-1}/(1-p_0)$. Thus \eqref{eq:onec} and
\eqref{eq:halfint} give the positive part of \eqref{eq:farquotient}.
At $p=1$ the additional term is exactly
$\EE[B\log^+(B/\bar\mu)]$. Estimating this term is essential
when $\alpha$ approaches two.

\section{Inverse moments on the half-line}\label{sec:spacing}

To prove the remaining part of \eqref{eq:farquotient} it suffices
to establish in the smooth model, for every fixed $J>0$,
\begin{equation}\label{eq:smallfar}
                 \nu(A_+<e^{-x}\bar\mu)\ll_J e^{-Jx}
                                    \qquad(x\ge1).
\end{equation}
We use the freedom to discard intervals in a lower bound on
the mass. Even after retaining only one interval in $D$ there
will be enough contributions at a suitably reduced scale.

\subsection{Removing a part of the small primes}

For large $x$ take $H=x^4$ and $D=\lceil e^{x/8}\rceil$ as in
Lemma~\ref{lem:osc}. Choose $\chi$ there so that
$\chi_0=(1-\chi^2)^{1/2}$ is smooth as well, using the sine and
cosine of a smooth function increasing from zero to $\pi/2$.
Represent the Gaussian at each prime by
\[
          g_\ell=\chi((\log\ell)/H)g_\ell'
                   +\chi_0((\log\ell)/H)g_\ell''
\]
with two independent families of standard complex normals.
The two terms give independent fields $X'$ and $X''$ under
the original probability. Denote by $A_+',B_j'$ the norms using
only $X'$ at cutoff $L$. Keep the whole weight $F$.
Write $\bar\mu'=\EE B_1'$ and $y=e^{-x/3}\bar\mu'$.
On the retained intervals let
\[
    H_j'=\frac{(B_{Dj}')^2}{(B_{Dj}')^2+(Djy)^2},
 \qquad p_j'=\EE H_j',\quad Z'=\sum_{j\ge1}H_j',\quad
 S'=\sum_{j\ge1}p_j'.
\]
As in Section~\ref{sec:aggregate} the $p_j'$ decrease and
$S'\asymp \bar\mu'/(Dy)\asymp e^{5x/24}$. Here it suffices
to use $Dy\le\bar\mu'/2$ for the lower bound. These statements
also cover the case where $X'$ is identically zero.

\subsection{Centred moments}

For every integer $m\ge1$ and every $N>0$ we claim
\begin{equation}\label{eq:highZ}
        \EE_\nu (Z'-S')^{2m}\ll_{m,N}
                     (S')^m+e^{-Nx}(S')^{2m}.
\end{equation}
Expand a finite partial sum, grouping equal indices so that
$j_1,\ldots,j_l$ are distinct with multiplicities $a_1,\ldots,a_l$.
Compare
$\EE_\nu\prod_i(H'_{j_i}-p'_{j_i})^{a_i}$ to
$\prod_i\EE(H'_{j_i}-p'_{j_i})^{a_i}$. The absolute difference
is at most
\begin{equation}\label{eq:decorr}
 C_m\prod_i p'_{j_i}
 \left[\exp\left(C_m\left(
       \sum_i\Lambda_{Dj_i}(H)+
                 \sum_{i<k}\Lambda_{D|j_i-j_k|}(H)\right)\right)-1\right].
\end{equation}
To see this expand all centred powers. For every resulting
monomial apply \eqref{eq:cross} between the interval blocks and
the block containing $F$, taking all blocks independent at
the other end of the interpolation. Each positive power of
$H_j'$ has mean at most $p_j'$ and logarithmic derivative of
bounded variation for fixed $m$. A constant term from the
expansion at $j$ is also at most $p_j'$. The covariance between
an interval and a coordinate in $F$ has the same factor $\chi^2$
as between intervals, since the latter coordinate uses the full
field. Thus Lemma~\ref{lem:osc} applies to all the pairs.
Taking absolute values after comparing each monomial gives
\eqref{eq:decorr}.

Bound the excess in square brackets by an average of individual
excesses with the exponential coefficient multiplied by the
number of terms. By \eqref{eq:osc2} and partial summation
against $p'_j$, the total over the distinct indices is
$O_{m,N}(e^{-Nx}(S')^l)$, treating differences by fixing
the smaller index as in \eqref{eq:twoH}. In the independent
product a singleton gives zero. Thus at most $m$ distinct
indices remain, each with absolute moment $\ll_m p'_j$.
Summing and using $S'\gg1$ proves \eqref{eq:highZ} for the
truncated centred sums with the full $S'$ on the right.
Pass to the limit by Fatou, since the series converges almost
surely under the initial law and hence under $\nu$.

On $A_+'<y$ one has $Z'\le4$. Choosing $m,N$ large enough
in terms of $J$ and using Markov gives
\begin{equation}\label{eq:primedsmall}
           \nu(A_+'<e^{-x/3}\bar\mu')\ll_J e^{-Jx}.
\end{equation}

\subsection{Putting back the omitted field}

By Mertens, the variances in the omitted field are $O(\log(2H))$.
Jensen over that field in the square root defining $B_1$ gives
$\bar\mu\ll H^{C}\bar\mu'$ under the original law.
Condition on all $g_\ell'$. Normalize
$e^{2\alpha X'_L(t)}\dd t/t^2$ on $[1,\infty)$ to a probability
measure, and let $U$ be the average of $X''_L(t)$ against it.
By Jensen,
\[
                       A_+/A_+'\ge e^{\alpha U}.
\]
Conditionally under the initial law, $U$ is centred normal
of variance $O(\log(2H))$. Moreover for all fixed $a_0>0$
\[
           \EE_\nu[e^{-a_0 U}\mid(g_\ell')_\ell]\ll_{a_0}H^{C_{a_0}} .
\]
Indeed exponential tilting translates the omitted parts of the
arguments of $F$ by their conditional covariances with $-a_0 U$,
all $O_{a_0}(\log(2H))$. Apply the Lipschitz bound on $\log F$
to the ratio of the two conditional means.

For large $x$ we have $\bar\mu/\bar\mu'\le e^{x/3}$, and the last
estimate with $a_0$ sufficiently large gives
$\nu(\alpha U<-x/3)\ll_J e^{-Jx}$, since $H=x^4$.
Together with \eqref{eq:primedsmall} this proves
\eqref{eq:smallfar}. Integrating and using \eqref{eq:onec} proves
\eqref{eq:farquotient}.

\section{The transition at the first moment}\label{sec:first}

We now evaluate \eqref{eq:halfint} under the initial law and
prove \eqref{eq:far}. For $p\le1/2$, the two ratios in
\eqref{eq:farquotient} at $p_0=d=1/2$ give
$\EE A_+^p\asymp\mu^p\asymp\cH_T(p)$ by Jensen.
For $p\ge3/2$ we have $\cH_T(p)\asymp\cC_T(p)$ since
$\Theta_T(p)\gg1$. The lower bound follows from $A_+\ge B/2$.
For $3/2\le p\le2$ use
$A_+^p\le\sum_{j\ge1}B_j^p/j^p$ and stationarity.
For $p\ge2$ use the triangle inequality in $L^{p/2}$ on
$A_+^2\le\sum_{j\ge1}B_j^2/j^2$.
In both cases \eqref{eq:onec} gives the desired bound.

For $\alpha\le11/10$ and
$0<p\le3/2$ substitution in \eqref{eq:localtable} gives
$\cC_T(p)\asymp\mu^p$, since $\beta\le33/40$.
Hence Jensen from $p=3/2$ and the same lower bound suffice.
In this range $\Theta_T(p_*)\asymp1$.

\subsection{How large is a typical value under a power of the norm?}

For $\alpha\ge11/10$ and $1\le u\le3/2$ use the probability
$\PP_u$ with density $B^u/\EE B^u$.
Write $D=\log(B/\bar\mu)$ and $D_u=\log(B/\|B\|_u)$.
We prove
\begin{align}
  \EE_u D_+&\ll\Theta_T(u), \label{eq:sizeupper}\\
  \PP_u(D\ge c\Theta_T(u))&\ge c
        \qquad\text{if }\Theta_T(u)\ge C_0 . \label{eq:sizelower}
\end{align}
It is important here to estimate finite differences of the
logarithms of the norms, since the norms themselves are known
up to bounded ratios.

Put $R=\sqrt{1+T}$, $x_u=(\alpha u/2-1)R$. Uniformly for
$1/2\le u\le2$, \eqref{eq:onec} gives
\begin{align*}
   \log\EE B^u &=
       u\big((\alpha-1)T-\tfrac{3\alpha}{4}\log(1+T)\big)
                                    +G(x_u)+O(1),\\
 G(x)&=\begin{cases}
    2\log(R/(1-x)),&x\le0,\\
    2\log R+\log(1+x)+3x(\log R)/R+(1-R^{-2})x^2,&x\ge0 .
 \end{cases}
\end{align*}
Indeed the factors involving $\kappa_T$ in the last two lines
of \eqref{eq:localtable} are bounded above and below in the
present range of $\alpha$ after removing the displayed
dependence on $x_u$. For $T$ large,
\begin{equation}\label{eq:Gslope}
 |G(x_u)|+\left|\left(\frac{G(x_u)}u\right)'\right|
      \ll\Theta_T(u),\qquad
 \left(\frac{G(x_u)}u\right)'\gg\Theta_T(u)
                 \quad(\Theta_T(u)\ge C_1),
\end{equation}
away from $x_u=0$. To check this, multiply the derivative by
$u^2$. The result is $(R+x)G'(x)-G(x)$ at $x=x_u$.
On the left this is
$2((R+1)/(1-x)-1-\log(R/(1-x)))$.
On the right it is
\[
 (1-R^{-2})(2Rx+x^2)+\frac{R+x}{1+x}
                              -\log(1+x)+\log R .
\]
Use $\Theta_T(u)=R(1+(x_u)_+)/(1+(x_u)_-)$ and $|x_u|\ll R$.

Two direct consequences of the formula for $\Theta$ are
\begin{align}
 \Theta_T(u+v)&\ll\Theta_T(u)
                   &&(0\le v\le c_0/\Theta_T(u)),\notag\\
 \Theta_T(u-v)&\gg\frac{\Theta_T(u)}{1+v\Theta_T(u)}
                   &&(0\le v\le u-1/2),\label{eq:thetaslope}
\end{align}
for $c_0$ sufficiently small. For the latter, the function
$w(x)=(1+x_+)/(1+x_-)$ satisfies
$w(x-z)\gg w(x)/(1+zw(x))$ for $z\ge0$, by considering
$x\le0$, $0\le z\le x$, and $0<x<z$.

We have $\log(\|B\|_u/\bar\mu)\ll\Theta_T(u)$.
For $v=c_0/\Theta_T(u)$, decreasing $c_0$ so that $u+v\le2$,
\eqref{eq:Gslope} and \eqref{eq:thetaslope} give
\[
      \EE_u e^{vD_u}
               =(\|B\|_{u+v}/\|B\|_u)^{u+v}\ll1 .
\]
This proves \eqref{eq:sizeupper}. For the other tail take first
$K$ large fixed and then $C_0$ much larger. Set $v=K/\Theta_T(u)$.
Throughout $[u-v,u]$ the lower bound in \eqref{eq:Gslope}
applies by \eqref{eq:thetaslope}. Thus
\[
 \log\EE_u e^{-vD_u}
       =(u-v)\log(\|B\|_{u-v}/\|B\|_u)
                      \le O(1)-c_1\log(1+K).
\]
The $O(1)$ is independent of $K$, since the estimates for the
norms were used only at the two endpoints. Make the expectation
at most $1/4$. By Markov and $D\ge D_u$ this yields
\eqref{eq:sizelower}.

\subsection{Evaluating the additional term}

For $p$ bounded away from zero and $p\le3/2$, the integral
term in \eqref{eq:halfint} is comparable to
\[
       \EE B^{p_*}\,\|B\|_{p_*}^{p-p_*}
                   \EE_{p_*}\min(D_+,1/|p-1|),
\]
with $1/0=\infty$. Factor out the lower endpoint of the integral
for $p<1$ and the upper endpoint for $p>1$, using
$1-e^{-x}\asymp\min(1,x)$ for $x\ge0$.
For $\Theta_T(p_*)\ge C_0$, \eqref{eq:sizeupper} and
\eqref{eq:sizelower} give the factor
$\Theta_T(p_*)/(1+|p-1|\Theta_T(p_*))$. For bounded $\Theta$
the upper estimate still holds, and the lower estimate follows
from $\bar\mu^p$ if $p\le1$ and $A_+\ge B/2$ if $p\ge1$.
This proves \eqref{eq:far} and completes Proposition~\ref{prop:far}.

\section{The bands close to zero}\label{sec:near}

Write $n=\lfloor T\rfloor$. Divide $|t|\le1$ into bands
\[
 \cI_i=\{e^{-i-1}<|t|\le e^{-i}\}\quad(0\le i<n),
       \qquad \cI_n=\{|t|\le e^{-n}\}.
\]
We also use the logarithms $Z_j$ in \eqref{eq:short}.
We may need values of $j$ arbitrarily large compared with $T$
because other sums may use larger cutoffs.

\subsection{A common part of the fields}

In the comparison of Section~\ref{sec:compare}, replace the
Gaussian versions of $Z_j$ by $W_j$ and, on $\cI_i$, the
Gaussian field $X_L(t)$ by
\begin{equation}\label{eq:bandmodel}
              W_i+X^*_{i,T}(t).
\end{equation}
Here $X^*_{i,T}$ uses the noise in \eqref{eq:cone} between times
$i$ and $T$. All bands use the same noise, independent of $W$.
The covariance error in the joint vector is $O(1)$. Indeed
\eqref{eq:logcov} gives $\min(i,j)/2+O(1)$ between the band
and $Z_j$, including the last band since $0\le T-n<1$.
For $t\in\cI_i$ and $u\in\cI_j$, $i\le j$, compare first to
the integral in \eqref{eq:cone} from zero to $T$. Replacing
the part up to $i$ by $i/2$ costs $O(1)$ since
$|t-u|\le2e^{-i}$. The missing part between $i$ and $j$
is bounded, since either $j-i\le1$ or $|t-u|\gg e^{-i}$.
The part after $j$ is unchanged. In particular the comparison
works even for two points close to a common boundary.

In the new model change variables $t=e^{-i}u$ and write
$l=T-i$. The range $I_i=e^i\cI_i$ lies in $[-1,1]$ and
contains an interval of length bounded below. The rescaled
field has the law of $X_l^*(u)$. In each realization of the
new model the part of $A_L^2$ from band $i$ is comparable to
\begin{equation}\label{eq:bandterm}
       R_i(W)^2 N_i^2,\qquad
       N_i^2=\frac{e^{-l}}{\omega_l^2}
                    \int_{I_i}e^{2\alpha X^*_{i,T}(e^{-i}u)}\dd u .
\end{equation}
Indeed the denominator after rescaling is
$(h e^i+e^{-l})^2+u^2\asymp\max(1,h e^i)^2$.
In the last band $e^{-l}$ is bounded below.
By Propositions~\ref{prop:local} and \ref{prop:high},
\begin{equation}\label{eq:Nlocal}
       \EE N_i^p\asymp\omega_l^{-p}\cC_l(p)
                \qquad(0\le p\le p_{\max}).
\end{equation}
For the intervals in this formula one can enclose and inscribe
intervals of bounded positive length, changing time by $O(1)$
under a bounded rescaling. There is $\eta>0$, depending only on
the compact range of $\alpha$, such that for $0\le p\le2\eta$
the right side of \eqref{eq:Nlocal} is bounded above and below.
It suffices to take $\alpha\eta\le1/2$ and $\eta\le1/4$.

\subsection{A uniform inverse estimate for a band}

We will use
\begin{equation}\label{eq:Ninv}
                   \EE N_i^{-d}\ll_d1\qquad(d>0).
\end{equation}
The argument works for the same expression at every real time
$l\ge0$ on a fixed interval of positive length.
On the unit interval, \eqref{eq:Nlocal} at $\eta$ and $2\eta$
gives a probability bounded below of exceeding a fixed positive
constant, by Paley--Zygmund. To estimate the probability of falling
below $e^{-x}$ for large $x$, split the time at $b=\lambda x$ with
$\lambda>0$ small. If $l\ge b$, choose at least $c e^b$ intervals
of length $e^{-b}$ inside the domain, separated by at least that
length. The noise after $b$ on these intervals is independent.
After rescaling, each has the same law at time $l-b$.
The probability of no success among them is at most
$\exp(-c'e^b)$.

On the first successful interval, chosen using the late fields
alone, average the early field against the late exponential
normalized to mass one. Conditionally this average $G$ is normal
of variance at most $b/2$. By Jensen the contribution to $N_i$
is bounded below by
\[
            c e^{-b}\frac{\omega_{l-b}}{\omega_l}
                             e^{\alpha G}\gg e^{-C b+\alpha G}.
\]
The last estimate follows directly from \eqref{eq:omega}.
For $l<b$ Jensen on the whole interval gives the same last
bound with a Gaussian of variance at most $b/2$.
Taking $\lambda$ sufficiently small in terms of $D$ shows that
$\PP(N_i<e^{-x})\ll_D e^{-Dx}$ for each $D>0$.
This proves \eqref{eq:Ninv}.

\section{From the integral to the positive moments of the sum}
\label{sec:energy}

We can now prove Theorem~\ref{thm:positive}. Take $0<p\le p_{\max}$
for any fixed $p_{\max}\ge2$, and $q=p/2$. We first show
\begin{equation}\label{eq:Forder}
             \EE A_L^p\asymp\cH_T(p)+\cJ_T(p,h).
\end{equation}
On $|t|\ge1$ apply Proposition~\ref{prop:far} since
$(h+1/L)^2+t^2\asymp t^2$. When $h$ is bounded below,
stationarity also controls the remaining integral by two unit
intervals with comparable weights. In that case $\cH_T(p)$
suffices over the whole line.

For $|t|\le1$ use \eqref{eq:bandmodel} and set
$U_i=R_i(W)^2 N_i^2$. By \eqref{eq:Nlocal} and independence
of the additional fields from $W$,
\[
             \EE U_i^q\asymp
           \frac{e^{\beta^2 i}\cC_{T-i}(p)}{(1+h e^i)^p}.
\]
For $p$ bounded below, \eqref{eq:walk} shows that
$\EE(\sum_i U_i)^q$ is comparable to the sum of these
terms. This gives $\cJ_T(p,h)$ since the groups have bounded
length. No further comparison of the fields on adjacent bands
is needed.

Take now $0<p\le\eta$ with $\eta$ as in \eqref{eq:Nlocal}.
The lower bound follows from \eqref{eq:walksmall}, since
$\lceil p^{-2}\rceil$ differs from $\lceil q^{-2}\rceil$
by at most a bounded factor. For the upper bound use one
group $G$ of length at most $m=\lceil p^{-2}\rceil$.
Write $R_i(W)^2=e^{2\alpha W_i}a_i$, with $a_i$ deterministic.
As in the proof of \eqref{eq:walkdet}, factoring out the
exponential at the start $i_0$ gives
\[
 \EE\left(\sum_{i\in G}U_i\right)^q
   \ll m^q e^{\beta^2 i_0}\max_{i\in G}a_i^q\,
                                  \EE\max_{i\in G}N_i^p .
\]
The last expectation is at most
$(\sum_{i\in G}\EE N_i^\eta)^{p/\eta}\ll m^{p/\eta}\ll1$.
Also $m^q\ll1$ and $\EE N_i^p\gg1$.
Hence this bound is $O(\max_{i\in G}\EE U_i^q)$.
Sum by subadditivity. This proves \eqref{eq:Forder} uniformly
over the full range of orders.

Finally \eqref{eq:mixednorm} for one sum gives
\[
         \EE |S|^p\asymp\EE Q^p+\rho^p\EE A_L^p .
\]
For $a<0$ the local factors of the first expectation are
$1+\beta^2\ell^{-1-2\sigma}+O(\ell^{-2-4\sigma})$.
Indeed the squared coefficients of
$(1-z)^{-\beta}$ at degrees at least two give the remainder.
Thus $\EE Q^p\asymp e^{\beta^2 r}$ by \eqref{eq:multiplier}
and Mertens. For $a\ge0$ it vanishes. Theorem~\ref{thm:positive}
follows.

\section{How many terms are close to a maximum?}\label{sec:bridges}

To compare logarithms we will use a smooth function of the
weights \eqref{eq:weights}. The cost of smoothing must remain
bounded when the number of terms tends to infinity. We need
this property even upon specifying several maxima on the same
walk.

\subsection{Occupation near a concave boundary}

\begin{lem}\label{lem:occupy}
Let $(l_i)_{0\le i\le n}$ be concave in the sense of second
differences. Give a Gaussian walk of step variance $1/2$ arbitrary
fixed endpoint values $W_0\le l_0$, $W_n\le l_n$. Condition the
bridge on $W_i\le l_i$ at all interior integers. Under this
conditional law, for every $c,d>0$,
\begin{equation}\label{eq:occupy}
       \EE\left(\sum_{i=0}^n e^{-c(l_i-W_i)}\right)^d\ll_{c,d}1 .
\end{equation}
The bound is uniform in the length, boundary and endpoints.
\end{lem}

\begin{proof}
Set $y_i=l_i-W_i$. For $n\ge2$ the density in the nonnegative
interior coordinates is proportional to
$\exp(-\sum_i(\Delta y_i-\Delta l_i)^2)$, where
$\Delta z_i=z_i-z_{i-1}$. Relative to the nonnegative bridge
with zero endpoints and zero boundary, this is a tilt by
\[
    \exp\left(2y_0y_1+2y_n y_{n-1}
          +2\sum_{i=1}^{n-1}(2l_i-l_{i-1}-l_{i+1})y_i\right)
\]
up to a constant. It is increasing in every interior coordinate.

The reference bridge is associated. Indeed the one-step transition
density from $x$ to $z\ge0$ at each interior step is proportional
in $z$ to $e^{-(z-x)^2}g_i(z)$ with $g_i$ independent of $x$,
accounting for the remaining path to zero. The likelihood ratio
for a higher starting position is increasing in $z$, so the
transition quantiles are increasing in $x$. Thus the coordinates
are increasing functions of independent uniform variables.
Association for the latter follows by induction from the covariance
inequality in one variable. Truncate the increasing tilt and take
limits. The expectation of any bounded decreasing function of the
interior coordinates is therefore no larger than under the
reference law.

For the reference law, the walk kernel from zero to $z\ge0$
at time $j\ge1$ with nonnegative interior coordinates is
$O((1+z)(1+j)^{-3/2})$ by \eqref{eq:thirds}. At time $n$
from zero to zero the kernel is exactly $1/(n\sqrt{\pi n})$.
Conditional on return to zero, the increments are exchangeable.
Almost surely their first $n$ partial sums starting with zero
are distinct. Exactly one of the $n$ cyclic shifts starts at
the minimum and gives nonnegative partial sums. This proves
the kernel identity. For $0<i<n$ the product of two kernels
divided by the return kernel gives
\[
   \EE e^{-c y_i}\ll_c
          \frac{n^{3/2}}{(1+i)^{3/2}(1+n-i)^{3/2}},
\]
after integrating in $y_i$. The sum is bounded. Together with
the two endpoint contributions and association, this proves
\eqref{eq:occupy} for $d=1$.

For higher integer moments write the sum as $U$ and expand
$U^d=\sum_i e^{-c y_i}U^{d-1}$. Conditional on $y_i$, the
two pieces are again constrained bridges with concave boundaries.
By induction the conditional moment of $U^{d-1}$ is bounded
uniformly, using the power inequality for a sum of two terms.
At the endpoints use the induction hypothesis directly.
This gives the integer moments and hence all positive moments.
Lengths zero and one are immediate.
\end{proof}

\subsection{Several prescribed maxima}

Take the $k$ parameter choices of Theorem~\ref{thm:couple}.
Write $R_{l,i}$ for the weights of the $l$th sum. Let $\cG$ be
generated by all maxima $\max_i R_{l,i}(W)$, their maximizing
indices and the values $W_{r_l}$. In particular $Y$ is
$\cG$-measurable. We claim that for any fixed $c,d>0$,
\begin{equation}\label{eq:several}
 \EE\left[\left(\sum_i
    \left(\frac{R_{l,i}(W)}{\max_j R_{l,j}(W)}\right)^c\right)^d
                   \,\middle|\,\cG\right]\ll_{c,d,k}1 .
\end{equation}

Write $\log R_{l,i}(W)=\alpha_l W_i+b_{l,i}$. On either
side of the break in $\max(1,h_l e^i)$ the sequence $b_{l,i}$
is convex. To see this put $z=1+t$, $b=|\alpha-1|$.
The derivative of the nonaffine part of $\log\omega_t$ is
\[
 \begin{cases}
  -1/(4z(1+b\sqrt z)),&\alpha\le1,\\[2pt]
  (-3\alpha/4+1/(2(1+b\sqrt z)))/z,&\alpha>1.
 \end{cases}
\]
Both are increasing. In the second case use
$1/(2(1+w))+w/(4(1+w)^2)\le1/2$ for $w\ge0$.

Split the times at the prescribed indices, the endpoints of
the index intervals and both integers at each break. Include
the maximizing indices as well. Condition further on the values
of the walk at these splitting times. If $m_l$ is the logarithm
of the $l$th band maximum, each intervening piece is a bridge
required to stay below
\[
             l_i=\min_{j\ {\rm active}}\frac{m_j-b_{j,i}}{\alpha_j}.
\]
Here a choice is active if it has a band throughout the piece.
Isolated times can be counted separately. This conditional law
follows by first fixing the maximizing indices, then factoring
the normal densities with the indicated path values fixed.
Ties within a choice have probability zero. If two maxima occur
at the same index, one fixes the value there only once.
The boundary is concave as the minimum of concave sequences.
For any active $j$,
$m_j-\log R_{j,i}\ge\alpha_j(l_i-W_i)$. Apply
Lemma~\ref{lem:occupy} on each of the bounded number of pieces,
then remove the additional conditioning. This gives
\eqref{eq:several}.

\section{Short products and smooth weights}\label{sec:weights}

Choose $\eta>0$ as in \eqref{eq:Nlocal}, decreasing it if
necessary, and put for a single choice of parameters
\begin{equation}\label{eq:smooth}
  C(z)=\left(\mu^\eta+\sum_i R_i(z)^\eta\right)^{1/\eta},\qquad
  D_*(z)=\big((\rho C(z))^\eta+Q_*(z)^\eta\big)^{1/\eta}.
\end{equation}
We will evaluate these functions at the short products $Z$ of
\eqref{eq:short} or at the walk $W$.
Write $J_l(z)=\log D_{*,l}(z)$ and $J(z)=(J_l(z))_{l\le k}$.
The functions $\log C(z)$ and $\log D_*(z)$ are Lipschitz in
the maximum norm with constant at most $\alpha$.
Taking logarithms in \eqref{eq:smooth} gives logarithms of
sums of exponentials of the single coordinates, including the
constant and the point term. In particular, if $g$ on $\R^k$
has bounded first three derivatives, then
\begin{equation}\label{eq:weight}
          F(Z)=e^{g(J(Z))},\qquad \dd\nu=F(Z)\dd\PP/\EE F(Z)
\end{equation}
is an allowed weight in Section~\ref{sec:far}. All statements below
are uniform for these derivative bounds fixed. A Lipschitz $g$ can
be smoothed at bounded multiplicative cost in the weight by
convolution with a fixed smooth probability density supported in
the unit ball. Its change in value is bounded by $\Lip(g)$ and
the resulting first three derivatives by $O_k(\Lip(g))$.

\subsection{One coupling on the whole time axis}

Use the independent block coupling of \cite[Section~5]{PoulyPseudo}.
We give the details needed for weighted estimates. For $j\ge1$
let $\xi_j=Z_j-Z_{j-1}$. These independent increments have
mean zero and variance $1/2+O(e^{-j})$ by Mertens with remainder
and the logarithmic series. The sum of the absolute third moments
of their prime summands is $O(\exp(-e^{j-1}/2))$. All exponential
moments of $|\xi_j|$ of fixed order are uniformly bounded, by
centring and summing the squared oscillations of the prime terms.
The variable $Z_0$ is bounded.

Couple each $\xi_j$ by quantiles with a normal $\eta_j$ of
variance $1/2$, independently between blocks, adding uniforms
at atoms if needed. The usual Berry--Esseen inequality gives
a difference of distribution functions $O(e^{-j})$. Integrating
over $[-j,j]$ and using the exponential moments outside gives
$\EE|\xi_j-\eta_j|\ll e^{-c j}$, by the integral formula for
the distance of coupled quantiles. Thus for fixed $a_0>0$
\begin{equation}\label{eq:quanterr}
    \EE(e^{a_0|\xi_j-\eta_j|}-1)\ll_{a_0} e^{-c_{a_0}j}
\end{equation}
by Cauchy--Schwarz. Use the $\eta_j$ as increments of $W$ and
fill the steps with independent Brownian bridges.

For any positive function $V$ of finitely many coordinates of
$W$ with $\log V$ Lipschitz of bounded constant in the maximum
norm, this construction gives
\begin{equation}\label{eq:couplingweight}
   \EE\left[V\exp\left(a_0\sup_{i\ge0}|Z_i-W_i|\right)\right]
                       \ll_{a_0} \EE V .
\end{equation}
To check this, condition on all pairs except the $j$th. Relative
to its value with $\eta_j$ set to zero, $V$ is bounded between
$e^{\pm C|\eta_j|}$. By \eqref{eq:quanterr} and Cauchy--Schwarz
the cost of inserting $e^{a_0|\xi_j-\eta_j|}$ in this weighted
conditional expectation is at most $1+C'e^{-c'j}$.
All factors from other pairs are constant at this step. Iterate
and use monotone convergence on the sum of the absolute errors.

\subsection{The cost of smoothing the maximum}

With $Y$ as in Theorem~\ref{thm:couple}, for every Lipschitz $g$
of bounded constant and every fixed $d>0$,
\begin{equation}\label{eq:smoothcost}
    \EE\left[e^{g(Y)}\exp(d\|J(Z)-Y\|_\infty)\right]
                                      \ll_d \EE e^{g(Y)} .
\end{equation}
For the change from $Z$ to $W$ this follows from
\eqref{eq:couplingweight} since $g(Y)$ is Lipschitz on paths.
For $J(W)-Y$ it follows from \eqref{eq:several}, as
$e^{g(Y)}$ is $\cG$-measurable. Indeed the sum in
$D_{*,l}^\eta$ divided by the largest term is at most two plus
the band sum divided by its own maximum. Use Cauchy--Schwarz
under the weight to combine the two estimates.

In particular
\begin{equation}\label{eq:Fmean}
     \EE e^{g(J(Z))}\asymp\EE e^{g(Y)}
                              \asymp\EE e^{g(J(W))}.
\end{equation}
Use the Lipschitz bound and \eqref{eq:smoothcost} for one side
and Jensen under the weight $e^{g(Y)}$ for the other.
The bound \eqref{eq:smoothcost} also holds with $e^{g(J(Z))}$
as weight on both sides. Furthermore every moment in
\eqref{eq:several} stays bounded in expectation under the
weight $e^{g(J(W))}$, by comparing it to $e^{g(Y)}$ and using
Cauchy--Schwarz. This last observation will allow us to choose
one good band even when the probability measure is changed by
several sums.

In \eqref{eq:weight} and these comparisons we may also include
$\log C_l(Z)$ and $Z_{r_l}$ among the arguments of $g$. The
corresponding walk arguments in the unsmoothed vector are
\[
          \log M_{0,l}(W),\qquad W_{r_l},\qquad
              M_{0,l}(W)=\max(\mu_l,\max_i R_{l,i}(W)).
\]
Both are $\cG$-measurable, and exactly the same bounds hold
for the errors. Indeed \eqref{eq:several} gives the result for
the first coordinate, and the second requires only the coupling.
Throughout the following comparisons we allow these additional
coordinates, still requiring the derivatives through order
three of $g$ to be bounded.

\section{Comparisons under the weight of several sums}\label{sec:mixed}

Fix any one of the $k$ sums and omit its subscript, keeping
all the parameters in the weight \eqref{eq:weight}. All
expectations in this section are uniform over these choices.
In particular some of the cutoffs used by the weight may be
much larger than the $L$ of the selected sum.

\subsection{Ratios involving the energy}

\begin{prop}\label{prop:quotient}
For some $\eta_0>0$ and each fixed $d>0$ one has
\begin{equation}\label{eq:quotient}
       \EE_\nu\left((A_L/C(Z))^{\eta_0}
                         +(C(Z)/A_L)^d\right)\ll_d1 .
\end{equation}
\end{prop}

\begin{proof}
The integrals and the powers of $C$ in the numerators of
these weighted expectations, multiplied by $F$, are of the
form \eqref{eq:test}.

Take $0<\eta_0\le\eta$ as in \eqref{eq:Nlocal}.
On $|t|\ge1$ use $C(Z)\ge\mu$ for the positive power
of the energy, and apply Proposition~\ref{prop:far}.
For the reverse ratio split $C$ into the term $\mu$ and
the power sum of the bands, at bounded cost after raising
to power $d$. The former divided by $A_L$ has the required
moments by the same proposition. For the latter we may keep
only the part of $A_L$ given by $|t|\le1$.

For all remaining terms use \eqref{eq:bandmodel}
simultaneously with \eqref{eq:short}. The weight becomes
$e^{g(J(W))}$. By \eqref{eq:bandterm}, conditionally on $W$,
the moment of order $\eta$ of the square root of the near
integral is $O(\sum_i R_i(W)^\eta)$ by \eqref{eq:Nlocal}.
For the reverse ratio choose the first index maximizing
$R_i(W)$ and keep just this band in the integral. The factor
$N_i^{-d}$ has bounded expectation by \eqref{eq:Ninv}
independently of the path selecting the index. The remaining
factor is
\[
         \left(\sum_i (R_i(W)/\max_j R_j(W))^\eta\right)^{d/\eta}.
\]
Its expectation under the new weight is bounded by the
observation following \eqref{eq:Fmean}. The comparison
of the normalization of the weight costs only a bounded
factor. This proves \eqref{eq:quotient}.
\end{proof}

\subsection{The logarithmic error}

By \eqref{eq:pointcomp}, $Q$ and $Q_*(Z)$ when present have
ratio with all fixed real moments bounded. Thus
\eqref{eq:quotient} gives, for some $c_1>0$ independent of
the derivative bounds on $g$, and every fixed $d>0$,
\begin{equation}\label{eq:quotientfull}
        \EE_\nu\left((\cE/D_*(Z))^{c_1}
                            +(D_*(Z)/\cE)^d\right)\ll_d1 .
\end{equation}
Here and below the implied constants may depend on those bounds.
Indeed both norms are comparable to the larger of their two
components with constants depending at most on $\eta$. The
ratio of maxima is at most the larger of the component ratios.

Together with \eqref{eq:all}, H\"older and summation over the
$k$ coordinates give, for some $d_0>0$,
\begin{equation}\label{eq:ariweight}
                 \EE_\nu e^{d_0\|U-J(Z)\|_\infty}\ll1
\end{equation}
where $J$ denotes just the original $k$ coordinates.
For any $g$ in Theorem~\ref{thm:couple}, smoothing as in
Section~\ref{sec:weights} permits the use of
\eqref{eq:ariweight}. To return to $e^{g(Y)}$ use
$g(Y)\le g(J(Z))+B\|J(Z)-Y\|_\infty$ before smoothing.
Cauchy--Schwarz under the smooth weight, with
\eqref{eq:smoothcost}, \eqref{eq:Fmean} and
\eqref{eq:ariweight}, gives \eqref{eq:path} for $2c\le d_0$.
This proves Theorem~\ref{thm:couple}.

For \eqref{eq:mixedorder} first replace the $|S_l|$ by
$\cE_l$ using \eqref{eq:mixednorm}. Now use the weight
$\prod_l D_{*,l}(Z)^{p_l}$, which has the form \eqref{eq:weight}.
The expectation under it of
$\prod_l(\cE_l/D_{*,l}(Z))^{p_l}$ is bounded above and below.
For the upper bound allocate at most half the reciprocal
exponents in H\"older to the positive orders, taking
$\sum_l(p_l)_+\le c_1/2$. The remaining orders can use
arbitrary inverse powers in \eqref{eq:quotientfull}, for
example with reciprocal exponents $1/(2k)$ each. For the
lower bound use Jensen on the logarithm as at the end of
Section~\ref{sec:transfer}. Equation \eqref{eq:Fmean}
completes the proof.
\section{Small disks at every radius}\label{sec:disks}

In this section suppose $\sigma L\le B$ with $B$ fixed.
Use the single sum and the maximum $M_0(W)=\max(\mu,\max_i R_i(W))$
without the point term. We first prove the claims of
Theorem~\ref{thm:disk} with $M_0(W)$ in place of $D$.

When $a<0$ we have $T-r\ll_B1$ and $\rho\gg_B1$. Thus
$Q_*(Z)\ll_B R_r(Z)$ by \eqref{eq:weights}. In particular
$D_*(Z)\asymp_B C(Z)$ for both signs of $a$. By
\eqref{eq:varinv} and \eqref{eq:quotient} we have
$\EE_\nu(C(Z)/V)^d\ll_{d,B}1$ for every fixed $d>0$
under the weights of Section~\ref{sec:mixed}. By
\eqref{eq:all} and \eqref{eq:quotientfull},
$\EE_\nu(J_{\rm ar}/C(Z))^c\ll_B1$ for some $c>0$.

\subsection{Keeping the translation and the variance together}

For each of the weights
\begin{equation}\label{eq:diskweights}
        F=C(Z)^{-b}\quad(b>0\text{ fixed}),\qquad
        F=\frac{y^2}{y^2+C(Z)^2}\quad(y>0)
\end{equation}
the logarithm is a smooth function of $\log C(Z)$ with bounded
first three derivatives, uniformly in $y$ for the second weight.
There is a constant $K$ such that
\begin{equation}\label{eq:jointgood}
     \nu\{K^{-1}C(Z)\le V\le K C(Z),\ |B_0|\le K C(Z)\}\ge1/2 .
\end{equation}
Indeed this follows from the two preceding moment bounds and
$J_{\rm ar}=|B_0|+V$ by Markov's inequality.

Let $\cP$ be the sigma-field of the primes up to $\sqrt X$.
From \eqref{eq:condgauss},
\begin{equation}\label{eq:smallupper}
   \PP(|S|\le y\mid\cP)\ll \min(1,y^2/V^2)
         \le \frac{y^2}{y^2+C(Z)^2}\left(1+\frac{C(Z)^2}{V^2}\right).
\end{equation}
The last expression can depend on the remaining phases. The
inequality holds pointwise, and after taking expectations
the bound on $\EE_\nu(C(Z)/V)^2$ with the second weight in
\eqref{eq:diskweights} gives the upper bound by a constant
times the mean of that weight.

On the event $E$ in \eqref{eq:jointgood} for the same weight,
integrate the conditional density over the disk of radius
$\min(y,V)$ about zero. Only values of $k_X$ on the disk
of radius $1+K^2$ are needed, since $|B_0|/V\le K^2$.
By \eqref{eq:condgauss} there is a uniform positive lower
bound on this compact set for large $X$. Hence pointwise
\[
       \PP(|S|\le y\mid\cP)\gg
                  \one_E\,\frac{y^2}{y^2+C(Z)^2}.
\]
Take expectations and use \eqref{eq:jointgood}. With
\eqref{eq:Fmean} this proves
\begin{equation}\label{eq:discreteDisk}
        \PP(|S|\le y)\asymp
          \EE\frac{y^2}{y^2+C(Z)^2}
                     \asymp \EE\min(1,y^2/M_0(W)^2).
\end{equation}

\subsection{The density at zero}

By conditional inversion the density is
\[
             g_X(z)=\EE\big[V^{-2}k_X((z-B_0)/V)\big].
\]
For each fixed $b>0$, the moment bound on $C(Z)/V$ with the first
weight of \eqref{eq:diskweights} and \eqref{eq:Fmean} imply
\[
                \EE V^{-b}\ll_b\EE C(Z)^{-b}\asymp_b\EE M_0(W)^{-b}.
\]
Thus \eqref{eq:condgauss} gives
\[
     \sup_z g_X(z)\ll\EE M_0(W)^{-2},\qquad
     \sup_z\|\nabla^2 g_X(z)\|\ll\EE C(Z)^{-4}.
\]
The bounds justify differentiation under the expectation by
Fourier inversion as in Lemma~\ref{lem:flat}.
For $|z|\le\mu\le C(Z)$ use the event of \eqref{eq:jointgood}
with $b=2$ and the lower estimate of \eqref{eq:condgauss} on
a fixed disk. This gives $g_X(z)\gg\EE M_0(W)^{-2}$ throughout
that range. It also shows that the uniform error in
\eqref{eq:condgauss} is negligible at zero after averaging.
In particular
\begin{equation}\label{eq:gzero}
          g_X(0)\sim\frac1\pi\EE\big[V^{-2} e^{-|B_0|^2/V^2}\big].
\end{equation}
Taylor expansion integrated on the disk of radius $y$
cancels the linear term. The remainder is
$O(y^4\EE C(Z)^{-4})=O(y^4\mu^{-2}\EE C(Z)^{-2})$.
This proves \eqref{eq:tiny}, and positivity at zero gives
divergence of the moments of order at most $-2$.

Finally for any $R>0$ and $0<u<2$,
\[
        u\int_0^\infty\min(1,y^2/R^2)y^{-u-1}\dd y
                                       =\frac{2 R^{-u}}{2-u}.
\]
Apply this to \eqref{eq:discreteDisk} by Tonelli to obtain
\eqref{eq:inverse} with $M_0(W)$ in place of $D$, with constants
uniform even as $u$ approaches two.

\section{Evaluating the small value estimates}\label{sec:lower}

We first evaluate the expression without the product term.
For every
positive nonincreasing function $b$ with $\log b$ Lipschitz
of bounded constant, we claim
\begin{equation}\label{eq:decrease}
        \EE b(\log M_0(W))\asymp \EE b(\log\mu+\alpha H_v).
\end{equation}
All the functions needed in Section~\ref{sec:disks} have
logarithmic Lipschitz constant at most two.

\subsection{Removing the bands after time \texorpdfstring{$r$}{r}}

The logarithm of the maximum of the terms $R_i(W)$ in
\eqref{eq:weights} changes by at most a nonnegative random
variable $U$ of uniformly exponential tail, independent of
the path up to $r$, when the terms with $i>r$ are removed.
Indeed if there are later bands, then
\[
  \log R_{r+j}(W)-\log R_r(W)
            \le C-j/4+\alpha(W_{r+j}-W_r),\qquad j>0 .
\]
The denominator contributes $-j+O(1)$. By
\eqref{eq:omega} the derivative of $\log\omega_{T-i}$ in
$i$ is at most $(1-\alpha^2)/2+1/4$ for $\alpha\le1$ and
$1-\alpha+3\alpha/4$ for $\alpha>1$. Both are at most $3/4$.
The claimed bound follows from the maximum of Brownian motion
with negative drift. Removing these terms costs a bounded
factor in \eqref{eq:decrease}. For the lower estimate restrict
to $U$ bounded by a large constant. At $r=0$ this suffices
since $\omega_T\ll\mu$ and $h$ is bounded.

For $0\le i\le r$, $r\ge1$, write
\begin{equation}\label{eq:driftband}
  \log R_i(W)=\log\omega_T+\alpha(W_i+vi+\delta_i),\qquad
  \delta_i=\frac1\alpha\log\frac{\omega_{T-i}}{\omega_T}-vi .
\end{equation}
The derivatives in Section~\ref{sec:bridges} show that
$\delta_i$ is increasing and convex with $\delta_0=0$. Also
\begin{equation}\label{eq:deltabound}
     \delta_i\le C\log\frac{1+T}{1+T-i}
                \le C\log\frac{1+r}{1+r-i},\qquad v_+\delta_r\ll1 .
\end{equation}
For the last inequality, when $\alpha<1$ use
$\delta_r\le(2\alpha)^{-1}\log(1+1/(1-\alpha))$ and
$v_+\ll1-\alpha$ on the given compact set.

\subsection{Two barriers for a decreasing function}

Let $H_v^{\rm gr}$ be the maximum in \eqref{eq:v} restricted
to the integer times. By the chord of the convex function
in \eqref{eq:driftband},
\begin{equation}\label{eq:chord}
        H_v^{\rm gr}\le\max_{i\le r}(W_i+vi+\delta_i)
                             \le H_{v+\delta_r/r}.
\end{equation}
Writing $F_v(x)=\PP(H_v\le x)$, we have, for $x\ge0$,
\begin{equation}\label{eq:twoF}
    \PP(H_v^{\rm gr}\le x)\ll F_v(x+1),\qquad
              F_{v+\delta_r/r}(x)\gg F_v(x).
\end{equation}
For the first comparison, condition on $W_r+vr=x-z$ with
$z\ge0$. The probability of staying below $x$ on the grid
is at most
\[
                       C\min(1,(1+x)(1+z)/r).
\]
If $x,z\le\sqrt r$ use \eqref{eq:thirds} with constant
barriers at each end and divide by the density of the
endpoint for a centred walk, which is $\gg1/\sqrt r$.
If $z\ge\sqrt r$ and $z\ge x$, give the walk the drift
of the chord from zero to $x-z$ and use only the first
third of the constraints. Conditioning on the endpoint
costs a bounded ratio of densities for this piece.
Lemma~\ref{lem:survive} gives a bound
$C(1+x)(1/\sqrt r+(z-x)/r)$, as required.
If $x$ is the larger endpoint distance reverse the bridge.
For bounded $r$ the bound one suffices. The continuous
probability with the same endpoint below the raised boundary
$x+1$ equals $1-e^{-4(1+x)(1+z)/r}$. Integrating proves the
first inequality.

For the second we may take $x>0$. The ratio equals
\[
  \EE\left[\exp\left(2\delta_r W_r/r-\delta_r^2/r\right)
                                      \,\middle|\,H_v\le x\right].
\]
We claim that
$\EE[W_r\mid H_v\le x]\ge -v_+ r-C\sqrt r$.
For $v>0$ the conditional distribution of $W_r+vr$
is obtained from the driftless one by an increasing exponential
weight in the endpoint. It therefore suffices to treat $v\le0$.
In that case the conditional density of $W_r=w$ is proportional
on $w\le x-vr$ to
\[
                  e^{-w^2/r}(1-e^{-4x(x-vr-w)/r}).
\]
On $[-2\sqrt r,-\sqrt r]$ the second factor is at least its
value at $-\sqrt r$. For $w<-\sqrt r$ it is at most
$|w|/\sqrt r$ times that value by concavity. These bounds give
the claim. Now apply Jensen and
$\delta_r^2/r+v_+\delta_r\ll1$.

Integrating \eqref{eq:twoF} for decreasing functions, using the
Lipschitz bound to absorb the shift by one, proves comparison
of the middle maximum in \eqref{eq:chord} with $H_v$. We still
take the maximum of the log of the band contribution with
$\log\mu$. For $\alpha\le3/2$, $\omega_T\asymp\mu$, so this
costs only a bounded shift after replacing $\omega_T$ by $\mu$.
For $\alpha>3/2$ the drift is negative bounded away from zero.
The probability that $H_v$ stays bounded is bounded below
uniformly. Since $\omega_T\ll\mu$, both expectations in
\eqref{eq:decrease} are comparable to $b(\log\mu)$ in this
case. This finishes \eqref{eq:decrease} and proves
Theorem~\ref{thm:disk}.

\subsection{The three inverse regimes}

We verify \eqref{eq:inversef}. For $r=0$ it is immediate.
Suppose $r\ge1$ and $v\le0$. Reflection gives
\[
                F_v(x)\asymp\min(1,x(s+|v|)),\qquad x\ge0 .
\]
For the upper estimate take the difference of the two normal
distribution functions in \eqref{eq:driftcdf} without the
exponential, then bound the extra term by $1-e^{-4|v|x}$.
For the lower estimate restrict $W_r$ to $[-2\sqrt r,-\sqrt r]$
and use the probability of a positive bridge. Integration
gives the first line of \eqref{eq:inversef}.

Write $I(\lambda,v)=\EE e^{-\lambda H_v}$. Reversing at the
endpoint and tilting by $e^{-\lambda W_r}$ gives exactly
\begin{equation}\label{eq:reverse}
       I(\lambda,v)=e^{(\lambda^2/4-\lambda v)r}
                              I(\lambda,\lambda/2-v).
\end{equation}
Indeed the reversed differences $W_{r-t}-W_r$ acquire drift
$\lambda/2$ under this tilt. This proves the second line.
In the third case, if $\lambda<s$, both sides have order one
by Brownian scaling. Otherwise integrate the probability of
staying below $x$ against $\lambda e^{-\lambda x}\dd x$,
using the endpoint gap $z$. The result is comparable to
\[
 \lambda s e^{-v^2r}
   \int_0^\infty\int_0^\infty e^{-(\lambda-2v)x-2vz-(x-z)^2/r}
                   \min(1,xz/r)\dd x\dd z .
\]
One of the two linear coefficients is at least $s/2$.
The exponential in the integral is thus at most
$C e^{-c((s+\lambda-2v)x+(s+v)z)}$ by using the Gaussian
in the difference. Bound the minimum by $xz/r$. For the
reverse estimate take $x$ between one and two times
$(s+\lambda-2v)^{-1}$ and $z$ between one and two times
$(s+v)^{-1}$. Both are $O(\sqrt r)$ there. This gives
the last line of \eqref{eq:inversef}.

For $\alpha=1$ and $a=0$, $D=m_T e^{H_0}$.
Equation \eqref{eq:inversef} gives \eqref{eq:centralinverse}
and the two assertions on the density in
Theorem~\ref{thm:centralball}. For $y\le m_T$ use
$\EE D^{-2}\asymp1$ in \eqref{eq:disk}. For $y\ge m_T$
put $b=\log(y/m_T)$ and use the half-normal density. The
part of \eqref{eq:disk} with $H_0\le b$ gives
$\asymp\min(1,b/\sqrt r)$. The rest is at most $C/\sqrt r$
and at least $c/\sqrt r$ when $0\le b\le1$ by integrating
over $b\le H_0\le b+1$. This proves \eqref{eq:centralball}.

\section{Keeping both endpoint distances}\label{sec:distances}

We give the estimate for every $a$ including $a<0$, with no
upper bound on $b=\sigma L$. Take $0<u\le2-\epsilon$.
When $r=0$, removing the bands after $r$ as in
Section~\ref{sec:lower} gives
\[
         \EE |S|^{-u}\asymp_\epsilon
                         \max(\rho\mu,\one_{a<0})^{-u}
\]
by \eqref{eq:mixedorder}. For $r\ge1$ the two endpoints
have different roles. The starting point must allow for
the contribution from the half-line. The final point must
allow for the product.

\subsection{Replacing a curved boundary by its chord}

Set
\begin{equation}\label{eq:gaps}
 \begin{gathered}
  x_0=\alpha^{-1}(\log\mu-\log\omega_T)_+,\qquad
  z_0=\alpha^{-1}\one_{a<0}(b-\log\omega_{T-r})_+,\\
  v_0=(\alpha r)^{-1}\log(\omega_{T-r}/\omega_T),\qquad
  w=v_0+(z_0-x_0)/r,\qquad B=\rho\max(\mu,\omega_T).
 \end{gathered}
\end{equation}
For every positive nonincreasing $f_0$ with $\log f_0$
Lipschitz of bounded constant,
\begin{equation}\label{eq:both}
  \EE f_0(\log M(W))\asymp
  \EE f_0\left(\log(\rho\omega_T)+
       \alpha\max(x_0,H_{v_0},W_r+v_0r+z_0)\right).
\end{equation}

Indeed the removal of bands after $r$ still works in the
presence of any contribution from the path up to $r$.
Write $l_i=vi+\delta_i$ as in \eqref{eq:driftband}. Then
$l_0=0$, $l_r=v_0r$ and
\[
       0\le v_0 i-l_i\le C\log(1+\min(i,r-i)).
\]
The lower inequality is convexity. For the upper use
$(i/r)\log(1+r)\le\log(1+i)$ near zero and
$\delta_r-\delta_i\le C\log(1+r-i)$ near the end, by the
derivative bounds giving \eqref{eq:deltabound}.
The substitutions for the two endpoints are exact upon taking
the maxima there. Thus the maximum on the right of
\eqref{eq:both} with the common scaling and shift dominates
the truncated logarithm on the left.

For the other direction fix a level $y\ge x_0$ after removing
the common scaling and shift, and condition on
$W_r+v_0r=y-z$. We need $z\ge z_0$. The grid constraint
on $W_i+v_0 i$ allows the level $y$ to be raised by
$v_0i-l_i$. Its conditional probability is at most
\[
                       C\min(1,(1+y)(1+z)/r).
\]
This is the grid argument in the proof of \eqref{eq:twoF}.
For $y,z\le\sqrt r$ use \eqref{eq:thirds} with the two
logarithmic allowances and divide by the density of the
centred walk at $y-z$. When one distance is larger, the
one-sided estimate \eqref{eq:survive} from the closer end
allows exactly the same logarithmic term. The probability
for the continuous chord at level $y+1$ and the same endpoint
is $1-e^{-4(1+y)(1+z)/r}$, which dominates the last upper
bound up to an absolute factor. Integration over the endpoint
and then over the levels of $f_0$, absorbing the bounded shift
by the Lipschitz property, proves \eqref{eq:both}.

\subsection{A formula with three ranges}

Put $s=s_r$ and $\lambda=\alpha u$. For $r\ge1$ we have
\begin{equation}\label{eq:three}
 \frac{\EE|S|^{-u}}{B^{-u}}\asymp_\epsilon
 \begin{cases}
  \min\{1,(x_0+\lambda^{-1})(s-w+z_0/r)\}, &w\le0,\\[3pt]
  e^{-w^2r}(s+\lambda)s\,P R\,
       \min\{1,(x_0+P)(z_0+R)/r\},&0\le 2w\le\lambda,\\[3pt]
  e^{(\lambda^2/4-\lambda w)r}
       \min\{1,(z_0+\lambda^{-1})(s+w-\lambda/2+x_0/r)\},
                                                &2w\ge\lambda ,
 \end{cases}
\end{equation}
where $P=(s+\lambda-2w)^{-1}$ and $R=(s+2w)^{-1}$ in the
middle case. If $b$ remains bounded the estimate holds on
$0<u<2$ with the right side multiplied by $2/(2-u)$ and
constants independent of $u$. Indeed for these parameters
$M(W)\asymp M_0(W)$, as in Section~\ref{sec:disks}, and
the integration there handles the factor $2/(2-u)$.

To prove \eqref{eq:three}, use \eqref{eq:mixedorder}
and \eqref{eq:both} for $f_0(y)=e^{-u y}$.
Integrate the distribution function against the decreasing
exponential, with the level $x+x_0$ and final gap $z+z_0$.
The resulting expression after division by $B^{-u}$ is
\begin{equation}\label{eq:twointegral}
 \frac{\lambda}{\sqrt{\pi r}}\int_0^\infty\!\int_0^\infty
 e^{-\lambda x-(x-z-wr)^2/r}
 \left(1-e^{-4(x+x_0)(z+z_0)/r}\right)\dd x\,\dd z .
\end{equation}

If $w\le0$, at fixed $x$ the Gaussian in $z$ is centred at
$x-wr\ge0$. For the lower bound keep $z$ between one and two
times $\sqrt r$ above this centre. For the upper bound use one
and the first absolute moment after truncation. Thus integration
in $z$ including the factor $1/\sqrt{\pi r}$ gives order
\[
           \min(1,(x+x_0)(z_0+x-wr+\sqrt r)/r).
\]
Averaging in $x$ against an exponential law of mean $1/\lambda$
puts $x=1/\lambda$ in this formula up to bounded factors.
For the lower bound keep $1\le\lambda x\le2$, and for the
upper use at most quadratic growth. The $1/\lambda$ in the
second factor can be dropped since for $1/\lambda\ge\sqrt r$
the minimum already equals one without it. This proves the
first line. If $2w\ge\lambda$, complete the square and exchange
$x,z$. This replaces $w$ by $\lambda/2-w$ and interchanges the
endpoint distances, giving the third line with its stated
exponential.

In the remaining range, if $\lambda<s$ both expressions have
order one since $0\le wr\le\sqrt r/2$. For a direct lower
bound in the integral take $2\le\lambda x\le3$ and keep $z$
between one and two times $\sqrt r$ above its centre.
Otherwise pull out $e^{-w^2r}$. The remaining linear coefficients
are $\lambda-2w$ and $2w$, both nonnegative and one at least
$s/2$. Together with $e^{-(x-z)^2/r}$ these exponentials
are bounded by $C e^{-c(x/P+z/R)}$. Indeed when $x,z$ are
within a factor two of each other the linear terms suffice,
and otherwise the difference controls the larger coordinate
on scale $\sqrt r$. This gives the upper estimate by integrating
against the exponential bounds. For the lower estimate use
$P\le x\le2P$ and $R\le z\le2R$. This proves \eqref{eq:three}.

\subsection{An example with no divisor weight}

Let $\alpha=1$, $a<0$ and $0<u<2$ be fixed. With $H$ as
in \eqref{eq:profilepar},
\[
   B=e^{-H},\qquad x_0=0,\qquad
   z_0=b+\tfrac14\log(1+T-r),\qquad w=H/r .
\]
If $w\ge u/2$, the last minimum in \eqref{eq:three} is bounded
below. Indeed when $r$ is large we have $b\gg_u r$ in this case
since $T-r\le1+\log^+ b$. For $r$ bounded use $s\gg1$.
The last line gives \eqref{eq:rightone}.

If $w\le u/2$, then $H=b+O_u(\log(2+r))$ and
$R\asymp_u r/(b+\sqrt r)$, so $z_0+R\asymp_u b+\sqrt r$.
For $w\le u/4$ we have $P\asymp_u1$. For $u/4\le w\le u/2$
we have $z_0+R\asymp_u r$. In both cases the factor multiplying
$e^{-w^2r}$ in the middle line is comparable to $sP$.
Use $\Phi(-x)\asymp e^{-x^2/2}/(1+x)$ for $x\ge0$ and
$uH-w^2r=u^2r/4-(H-ur/2)^2/r$ to get \eqref{eq:rightone}.

\section{The accuracy of the central law}\label{sec:accuracy}

We prove Theorems~\ref{thm:window} and \ref{thm:centre}.
Allow both signs of $a$ in the range of Theorem~\ref{thm:window}.
In particular $|v|\ll_K(1+r)^{-1/2}$ and $\mu\asymp\omega_T$.
We work first in one coordinate. Assume $r\ge1$.
For $B_i=W_i+vi$, write
\[
           U'=\max_{i\le r}(B_i+\delta_i),\qquad
           I=\arg\max_{i\le r}(B_i+\delta_i),\qquad
           U_0=\max_{i\le r}B_i ,
\]
with the deterministic corrections of \eqref{eq:driftband}.
We will use that $U'$ has small mass in every interval of
length one and that only a few paths can cross a given level
when the corrections are removed.

\subsection{The index of the maximum}

For $1\le i\le r$, $y\ge0$,
\begin{equation}\label{eq:index}
   \PP(U'\in\dd y,I=i)\ll_K
     \frac{(1+y)(1+\delta_i)e^{-c y^2/(1+i)}}
                {(1+i)^{3/2}(1+r-i)^{1/2}}\,\dd y .
\end{equation}
The endpoint at $i$ must be $B_i=y-\delta_i$. For the
earlier part, $B_j\le y$ is necessary. By \eqref{eq:thirds}
the driftless density is at most
$C(1+y)(1+\delta_i)i^{-3/2}e^{-c(y-\delta_i)^2/i}$.
Giving the walk drift $v$ multiplies it by
$e^{2v(y-\delta_i)-v^2 i}$.
Use $\delta_i\ll\log(1+i)$ from \eqref{eq:deltabound}
and $v^2i\ll_K1$. For the later part we must have
$B_{i+j}-B_i\le0$ since $\delta_i$ increases.
The probability is at most $C_K/\sqrt{1+r-i}$ by
Lemma~\ref{lem:survive}. This proves \eqref{eq:index}.
The same last constraint gives $\PP(I=0)\ll_K1/\sqrt{1+r}$.

For any fixed $b\ge0$,
\begin{equation}\label{eq:indexsum}
 \sup_{y\ge0}\sum_{i=1}^r
  \frac{(1+y)(1+\delta_i)^b e^{-c y^2/(1+i)}}
                    {(1+i)^{3/2}(1+r-i)^{1/2}}
          \ll_{K,b}(1+r)^{-1/2}.
\end{equation}
For $i\le r/2$ we have $\delta_i\ll1$ and
$\sum_{i\ge1}i^{-3/2} e^{-c y^2/(1+i)}\ll(1+y)^{-1}$.
For $i>r/2$ bound $(1+y)e^{-c y^2/(1+i)}$ by $C\sqrt{1+r}$
and use \eqref{eq:deltabound}, summing in dyadic ranges of
$1+r-i$. It follows that $U'$ has probability
$O_K((1+r)^{-1/2})$ in every interval of length one.
Also $0\le U'-U_0\le\delta_I$. If $U_0\le y<U'$ then
$0\le y<U'\le y+\delta_I$. Integrate \eqref{eq:index} on
these intervals and apply \eqref{eq:indexsum} with $b=3$.
The crossing probability is again $O_K((1+r)^{-1/2})$.
Finally integration of \eqref{eq:index} on the whole half-line
gives
\[
      \PP(I=i)\ll_K\frac{1+\delta_i}{\sqrt{1+i}\sqrt{1+r-i}}.
\]
By \eqref{eq:deltabound}, $\EE e^{c_K\delta_I}\ll_K1$
for sufficiently small $c_K>0$.

\subsection{Other terms in the maximum}

Start with $\log(\rho\omega_T)+\alpha U'$ and take its maximum
with $\alpha W_r$ when $a<0$. The resulting variable has
probability $O_K((1+r)^{-1/2})$ in every interval of length
one by the preceding bound and the normal density.
The term $\log(\rho\mu)$ in \eqref{eq:maximum} can shift
the maximum by at most a constant, since $U'\ge0$.
As in Section~\ref{sec:lower}, adding the bands after $r$
shifts it by at most a nonnegative variable with exponential
tail independent of the path up to $r$. Condition on this
bound and cover the possible interval by intervals of length
one. The change in probability at every level is
$O_K((1+r)^{-1/2})$, and $Y_l$ itself obeys the same estimate
on intervals of length one. Its logarithmic error relative to
the starting expression with the possible point term has a
bounded exponential moment. When $r=0$ the probability estimates
are immediate, and the same argument for the exponential moment
works since $\max(1,h)$ is bounded.

Thus \eqref{eq:threshold} allows the replacement of the vector
of arithmetic logarithms by the maxima in \eqref{eq:maximum}
at the cost in \eqref{eq:jointlaw}. Indeed the exponential of
minus the distance to a face is summed over unit intervals.
For the previous changes and the passage from $U'$ to $U_0$,
a change of the joint indicator requires at least one individual
crossing. The point term is unchanged. No independence between
the coordinates is used.

\subsection{Filling the unit steps}

Here is a comparison that also works for a drift outside the
window. For any real $v$ put $B_i=W_i+vi$ and
$U_0=\max_{0\le i\le r}B_i$. Then
\begin{equation}\label{eq:griderr}
    \PP(H_v-U_0>x\mid U_0)\ll e^{-4x^2}\qquad(x\ge1).
\end{equation}
Indeed conditional on the grid, a bridge above its two
endpoints by gaps $s+x,t+x$ has crossing probability
$e^{-4(s+x)(t+x)}$. Take $s=U_0-B_i$, $t=U_0-B_{i+1}$.
A union bound gives a conditional upper bound
$e^{-4x^2}\sum_{i<r} e^{-4(U_0-B_i)}$.
The conditional mean of the sum given $U_0$ is bounded by
the proof of \eqref{eq:several} with one affine drift.
This proves \eqref{eq:griderr}.

In particular for any $c>0$, uniformly in $y$,
\begin{equation}\label{eq:gridcross}
   \PP(U_0\le y<H_v)\ll_c\EE e^{-c|U_0-y|}
                              \ll_c\EE e^{-c|H_v-y|}.
\end{equation}
For the last inequality use the uniformly positive conditional
probability of $H_v-U_0$ being bounded by a large absolute
constant. In the window, differentiating \eqref{eq:driftcdf}
bounds the density of $H_v$ by $2/\sqrt{\pi r}+4v_-$
for $r\ge1$. Thus \eqref{eq:gridcross} costs $O_K(r^{-1/2})$
per coordinate. This completes \eqref{eq:jointlaw}.
Combining the exponential moments of the errors by H\"older
with \eqref{eq:path} proves the other assertion of
Theorem~\ref{thm:window}.

At $\alpha=1$, $a=0$ we have $\omega_T=m_T$,
$v=0$ and $r=\lfloor T\rfloor$. Extending the maximum from
$r$ to $T$ costs at most the maximum of the new Brownian
increments over an interval of length at most one. In the
distribution function the cost is $O(1/T)$ by the half-normal
formula. This proves \eqref{eq:centralerror} and
\eqref{eq:centralcdf} and hence Theorem~\ref{thm:centre}.

\section{The normal transition to the Euler product}\label{sec:normal}

We prove Theorem~\ref{thm:rightnormal}. We continue to take
$0<u<2$ in a compact interval, $a<0$ and $r\ge1$.
Use the probability $\PP_*$ of density $Q^{-u}/\EE Q^{-u}$
and write $R=|S|/Q$. In particular
\[
               \frac{\EE|S|^{-u}}{\EE Q^{-u}}=\EE_* R^{-u}.
\]
To compare the last expectation with a probability we need
estimates close to a level that can be atypical even under
$\PP_*$. We give the argument in a form that will work also
when the maximum replaces the final point.

\subsection{A test near the crossing}

For positive $C_0,\widehat Q$ set
\[
           G=\log(\widehat Q/(\rho C_0)),\qquad
           w_c(y)=(e^y+e^{-y})^{-c},\qquad F=Q^{-u}w_c(G).
\]
Suppose for all sufficiently small $c>0$ this is an allowed
test in Theorem~\ref{thm:transfer} and under the corresponding
probability $\nu$ we have, for some fixed $\eta>0$ and every
fixed $k>0$,
\begin{equation}\label{eq:localize}
 \EE_\nu\left[(Q/\widehat Q)^k+(\widehat Q/Q)^k+
                (C_0/A_L)^k+(A_L/C_0)^\eta\right]\ll_k1 .
\end{equation}
Then, for sufficiently small $c>0$,
\begin{equation}\label{eq:indicator}
     \EE_*|R^{-u}-\one_{G\ge0}|\ll\EE_* w_c(G).
\end{equation}
For $G<0$ use
\[
        R^{-u}\le
       (\cE/|S|)^u(C_0/A_L)^u(Q/\widehat Q)^u e^{uG}.
\]
For $G\ge0$ we have
$|R-1|\le U_0(A_L/C_0)(\widehat Q/Q)e^{-G}$, with $U_0$
as in \eqref{eq:uppertail}. Thus for $0<c\le1$,
\[
 |R^{-u}-1|\ll
      \big(U_0(A_L/C_0)(\widehat Q/Q)e^{-G}\big)^c
                                     (1+(\cE/|S|)^u).
\]
Use the derivative on $|R-1|\le1/2$, and $\cE\ge Q$ otherwise.
Choose $c$ below the lower bound for $u$ and small in terms
of $\eta$ and the distance of $u$ from two. After dividing
by $w_c(G)\asymp e^{-c|G|}$, H\"older under $\nu$ with
\eqref{eq:all} and \eqref{eq:localize} bounds the expectation
by a constant. This gives \eqref{eq:indicator}.

\subsection{When the reversed drift is positive}

Suppose $d\ge\epsilon$ in \eqref{eq:profilepar}. Take
$\widehat Q=Q$ and $C_0=\mu$, so $G=\log Q+H$.
We prove \eqref{eq:localize}. In the weight we may replace
$Q$ by $e^{\alpha Z_r}$ at bounded cost in the expectations
involving $A_L$. Indeed use \eqref{eq:multiplier} with
Lemmas~\ref{lem:replace} and \ref{lem:gauss} in numerator and
denominator separately. Proposition~\ref{prop:far} now
gives the bound on all powers of $\mu/A_L$ and the required
positive moment for the part of $A_L$ on $|t|\ge1$.

For the remaining bands compare to \eqref{eq:bandmodel}.
By \eqref{eq:Nlocal}, conditioning on $W$, the cost at a
sufficiently small positive power $\eta$ is at most a constant
times $\sum_i (R_i(W)/\mu)^\eta$.
Under the factor $e^{-\alpha u W_r}$ of the weight the walk
has mean $-\alpha u\min(i,r)/2$. For $i\le r$ the deterministic
part of $\log(R_i/\mu)$ including this mean is at most
\[
                 -\alpha d i+C\log(1+i)+C
\]
by \eqref{eq:driftband} and \eqref{eq:deltabound}.
After $r$ it decreases by at least $(i-r)/4-O(1)$ from
its value at $r$. The centred Gaussian costs
$e^{\eta^2\alpha^2 i/4}$ in this moment. By Gaussian translation,
the additional weight $w_c(\alpha W_r+H)$ increases the
estimate by at most
$\exp(c\eta\alpha^2\min(i,r)/2)$ since $\log w_c$ is
$c$-Lipschitz. Taking $\eta$ and $c$ sufficiently small in
terms of $\epsilon$ and the compact parameter ranges makes
the bounds summable. This proves \eqref{eq:localize}.

\subsection{An additional change of probability}

Write $K(t)=\log\EE Q^t$, with $m=\alpha^2r/2$ as in
\eqref{eq:profilepar}. Uniformly for bounded $t$, including
after up to three differentiations,
\begin{equation}\label{eq:cgf}
                        K(t)=t^2 m/2+O(1).
\end{equation}
The logarithm of a local factor equals
$(\alpha t)^2\ell^{-1-2\sigma}/4+O(\ell^{-2-4\sigma})$
with the same accuracy for the derivatives. This follows
by expanding at the large primes, where the constant and
linear Fourier coefficients provide the first two terms in
the mean square of the analytic factor. The remaining finitely
many local logarithms have bounded derivatives. Sum by
\eqref{eq:multiplier} and Mertens.

Under the density $e^{t\log Q-K(t)}$ the prime terms are
independent, and the sum of their third absolute centred
moments is bounded by $C\sum_\ell\ell^{-3/2}$. By Berry--Esseen
the distribution function of $G$ is within $O(1/\sqrt r)$ of
that of a normal with mean $H+tm$ and variance $m$. Indeed
the exact mean and variance differ from these by $O(1)$
by \eqref{eq:cgf}. For bounded $r$ increase the constant.
In particular every unit interval has probability $O(1/\sqrt r)$.

For $|x|\le c_1\sqrt r$ take $\theta=-x/\sqrt m$, with
$c_1$ so small that $|\theta|\le c/2$. Use the new parameter
$t=-u+\theta$, so $H+tm=0$. Returning to $\PP_*$ multiplies
the integrand by $e^{-\theta G}$ and the expectation by
\begin{equation}\label{eq:normalcost}
      e^{K(-u+\theta)-K(-u)+\theta H}
       =e^{\theta x\sqrt m+\theta^2m/2+O(|\theta|)}
       =e^{-x^2/2+O(|\theta|)}.
\end{equation}
For $w_c(G)$ the integrand after multiplication is bounded
by $e^{-c|G|/2}$. Summing on unit intervals gives
$\EE_* w_c(G)\ll e^{-x^2/2}/\sqrt r$.

If $x\le0$ evaluate the probability of $G\ge0$, otherwise
that of $G<0$. The return factor $e^{-\theta G}$ on the
chosen half-line, extended by zero on the other one, is
bounded by one and has bounded total variation. Its integral
against the centred normal of variance $m$ is
$e^{x^2/2}\Phi(-|x|)$. The cost of Berry--Esseen after
\eqref{eq:normalcost} is $O(e^{-x^2/2}/\sqrt r)$.
The error $O(|\theta|\Phi(-|x|))$ from the outside factor
has the same bound by the normal tail estimate. This gives
the first range of \eqref{eq:rightnormal} by \eqref{eq:indicator}.

For $|x|>c_1\sqrt r$ take $\theta$ of sign opposite to $x$
and of sufficiently small fixed magnitude. The middle expression
of \eqref{eq:normalcost} is now $O(e^{-c'\sqrt r |x|})$.
Both integrands are summable on unit intervals with bounded
sum of suprema, giving a further $O(1/\sqrt r)$. The normal
tail obeys the same bound after decreasing $c'$. This proves
Theorem~\ref{thm:rightnormal}.

\section{The transition governed by the reversed path}
\label{sec:profile}

We prove Theorem~\ref{thm:rightwalk}. Here $\alpha$ stays
in a compact subinterval of $(0,1)$ and $d$ can have either
sign. A test of $\log Q$ alone would miss paths whose earlier
values dominate the integral. Instead take
\begin{equation}\label{eq:Gsmooth}
 \widehat Q=e^{\alpha Z_r},\qquad C_0=C(Z),\qquad
 G(Z)=\alpha Z_r+b-\log C(Z),\qquad
                       \phi(y)=\frac1{1+e^{-y}}.
\end{equation}
Then \eqref{eq:localize} follows from \eqref{eq:pointcomp}
and Proposition~\ref{prop:quotient}. For the latter first
replace $Q$ in the weight by $\widehat Q$ using
\eqref{eq:multiplier} in the covariances as in
Section~\ref{sec:normal}. The extra argument $Z_r$ was
allowed at the end of Section~\ref{sec:weights}.
Since $|\phi(y)-\one_{y\ge0}|\le e^{-|y|}$ we have
\begin{equation}\label{eq:smoothstar}
      \EE_* R^{-u}=\EE_*\phi(G(Z))+O(\EE_* w_c(G(Z))).
\end{equation}

\subsection{Replacement with an absolute error}

Write $\wt W_i=W_i-\alpha u\min(i,r)/2$. We claim
\begin{align}
 \EE_*w_c(G(Z))&\asymp \EE w_c(G(\wt W)),                 \label{eq:localw}\\
 \EE_*\phi(G(Z))&=\EE\phi(G(\wt W))+
                             O(\EE w_c(G(\wt W))).         \label{eq:localphi}
\end{align}
An estimate up to bounded ratios on the second line would
lose the profile. Work directly under $\PP_*$. At each
prime $\ell\le X$ set $X_\ell=-\log|1-f(\ell)/\sqrt\ell|$,
entering the vector $Z$ with the cutoff indicators.
The terms remain independent, and
\[
  \EE_* X_\ell=-\frac{\alpha u}{2\ell^{1+\sigma}}+O(\ell^{-3/2}),
     \qquad
  \Var_* X_\ell=\frac1{2\ell}+O(\ell^{-3/2}).
\]
Indeed the local density relative to uniform measure is
$1-\alpha u\ell^{-1/2-\sigma}\Re f(\ell)+O(\ell^{-1})$.
Use the first harmonic of the logarithmic series and the
vanishing of the unweighted mean. Absolute third moments,
even multiplied inside the expectation by an exponential of
fixed order in $|X_\ell|$, are $O(\ell^{-3/2})$.

Replace each $X_\ell$ by a normal with the displayed leading
mean and variance. The derivatives of orders one to three of
$\phi\circ G$ have norms as in \eqref{eq:der} bounded by
$C w_c\circ G$, since the derivatives of $G$ are bounded in
that norm and those of $\phi$ decay exponentially.
The weight $w_c\circ G$ satisfies the same derivative bound
and the ratio bound of \eqref{eq:der}.
Thus in the Taylor argument of Lemma~\ref{lem:replace} the
absolute cost at each prime for either function is at most
$C\ell^{-3/2}$ times the expectation of the weight at that step.
These expectations are all comparable, by summability of
the relative errors for the weight and the ratio bound for
the first few primes. The resulting Gaussian vector differs
from $\wt W$ by $O(1)$ entrywise in means and covariances,
by Mertens and \eqref{eq:multiplier}. Interpolate as in
Lemma~\ref{lem:gauss}, first for the weight, then bounding
the derivative of the expectation of $\phi\circ G$ by the
expectation of the weight times a constant. This proves both
claims.

\subsection{Reversing the times}

Now $\mu=\omega_T$ and
$\log\omega_{T-i}=\log\omega_T+\alpha vi+O(1)$ uniformly,
since $\kappa_{T-i}$ is bounded above and below.
In $C(\wt W)$ remove the terms after $r$. The change in
the logarithm is bounded by a nonnegative variable depending
only on the increments after $r$ with a uniformly bounded
exponential moment of some positive order. Indeed by
Section~\ref{sec:lower} the sum of their $\eta$th powers
divided by $R_r(\wt W)^\eta$ is bounded by
\[
         C\sum_{j\ge1} e^{\eta(\alpha(W_{r+j}-W_r)-j/4)} .
\]
This has a small positive moment by subadditivity and a
geometric sum.

In the remaining terms replace the deterministic factors by
the above exponential approximations, at bounded logarithmic
cost. Factoring out the endpoint and reading time backwards
now gives the approximation
\[
 G(\wt W)\ \text{ by }\ \alpha(z-H_d^{\rm gr}),\qquad
 H_d^{\rm gr}=\max_{0\le j\le r,\ j\in\Z}
             \big(W_{r-j}-W_r+dj\big).
\]
Indeed $(b-\log\omega_T)/\alpha-vr=z+O(1)$.
The logarithmic cost of replacing the power sum by this maximum
has exponential moments of every fixed order conditional on
$H_d^{\rm gr}$ by \eqref{eq:several} applied to this single
affine drift. Here the reversed increments form a walk with
the original centred law. The term $\mu^\eta$ duplicates the
initial term up to a bounded factor.

Consequently, decreasing $c$ if necessary, the expectation
in the right side of \eqref{eq:localw} and the absolute
difference between $\EE\phi(G(\wt W))$ and
$\PP(H_d^{\rm gr}\le z)$ are at most
$C\EE e^{-c|H_d^{\rm gr}-z|}$. For the first assertion
condition on the grid maximum and use the exponential bound
on the error. For the second, on each side of zero the error
of the smoothed indicator is bounded by the exponential of
minus the distance to zero. A crossing requires an error at
least that distance. Apply \eqref{eq:gridcross} on the reversed
path. This bounds the total error in replacing \eqref{eq:smoothstar}
by $\PP(H_d\le z)$ by $C\EE e^{-c|H_d-z|}$.

Differentiating \eqref{eq:driftcdf}, for $y>0$ the density
of $H_d$ is at most
\[
     \frac{2e^{-(y-dr)^2/r}}{\sqrt{\pi r}}+4d_-e^{-4d_- y}
                   \ll (r^{-1/2}+d_-)e^{-c' d_- y}.
\]
There is no atom at zero for $r\ge1$. Integrating the exponential
error against this bound, decreasing $c'$ in terms of the bound
on $d_-$, gives \eqref{eq:rightwalk}.

\section{Making cancellation possible on the right}\label{sec:balance}

For the rest of the paper take $a<0$ and $b=\sigma L\le K(1+T)$
for a fixed $K>0$. Constants can depend on $K$. Thus
\[
 r=\lfloor T-\log^+ b\rfloor=T-O(\log(2+T)),\qquad r\ge T/2
\]
for $X$ large enough. Abbreviate $A=A_L$. In
Theorem~\ref{thm:transfer} we used $\cE$ to estimate moments
strictly above order $-2$. To approach this order we need to know
when the product can be cancelled by the truncation error.
For $y\ge0$ and $1\le u\le2$ put
\begin{equation}\label{eq:cost}
 \begin{gathered}
    D_y^2=y^2+\rho^2 A^2,\qquad E_y^2=D_y^2+Q^2,\qquad E_0=\cE,\\
    F_{N,y,u}=E_y^{-u}(D_y/E_y)^N,\qquad
                     I_u(y)=\EE F_{N,y,u}.
 \end{gathered}
\end{equation}
The large fixed number $N$ suppresses the case in which the
product is much larger than both the radius and the norm of the
error. The order of $I_u(y)$ will be independent of $N$ once
it is sufficiently large.

\begin{thm}\label{thm:compensate}
For all sufficiently large fixed $N$ the following hold,
with constants allowed to depend on $N$.
\begin{align}
 g_X(0)&\asymp I_2(0),\qquad
       \PP(|S|\le y)\asymp y^2 I_2(y) \quad(y>0),\label{eq:compdisk}\\
 \EE |S|^{-u}&\asymp \EE M(W)^{-u}+\frac{I_u(0)}{2-u}
                              \quad(1\le u<2).             \label{eq:comppole}
\end{align}
Moreover \eqref{eq:rightdensity} holds.
\end{thm}

In \eqref{eq:comppole} the second term accounts for the pole.
Its coefficient can be much smaller than the first expectation.
For fixed sufficiently large $X$, continuity also gives
$\lim_{u\uparrow2}(2-u)\EE |S|^{-u}=2\pi g_X(0)$.
We evaluate $I_u(y)$ in Section~\ref{sec:rules}.

\subsection{A comparison between the weights}

\begin{lem}\label{lem:cost}
There are $C,N_0$ independent of $u,y$ such that, for each
fixed $N\ge N_0$,
\begin{equation}\label{eq:costcmp}
       I_u(y)\asymp_N\EE F_{N_0,y,u},
       \qquad I_u(y)\gg_N e^{-Cb}\EE F_{0,y,u}.
\end{equation}
Under the probability of weight $F_{N,y,u}$ the event
$Q\le C_N D_y$ has probability at least $c_N>0$ for suitable
constants $C_N,c_N$.
\end{lem}

\begin{proof}
The last assertion follows from the first comparison applied
to $N$ and $N+2$, since the ratio of the two expectations
gives the weighted mean of $(D_y/E_y)^2$.
For bounded $b$ we have $\rho\gg1$ and $Q/A$ has bounded
moments of each fixed positive order under $F_{0,y,u}$.
Indeed retain $0\le t\le1/L$ in $A$ and replace the field
there by the one at $\sigma$ in all covariances, as in
\eqref{eq:pointleft}. Markov proves the comparisons in this case.

Assume now that $b$ is large. All the weights in \eqref{eq:cost}
are allowed tests in Section~\ref{sec:compare}. We need only
compare their expectations. Thus use the Gaussian $X_L(t)$
of \eqref{eq:Gfield} for the logarithms in $A$, and take
\[
                  Q=e^{\alpha Z},\qquad Z=X_{\exp r}(0),
\]
by \eqref{eq:multiplier}. In this model let $\nu_0$ have
weight $F_{0,y,u}$ and put $U=D_y/Q$. It suffices to prove
\begin{equation}\label{eq:targetmove}
  \nu_0(U\ge1)\gg e^{-Cb},\qquad
       \EE_{\nu_0}\min(1,U^N)\ll_N\nu_0(U\ge1).
\end{equation}
In fact $D_y/E_y\asymp\min(1,U)$. We first find a direction
in which $Q$ decreases faster than the field at frequencies
away from zero.

\subsubsection*{A translation on a block of primes}
Fix a small $\epsilon>0$ with $l=\epsilon b<r/3$. Write
\[
   t_l=e^{l-r},\qquad Y_l=Z-X_{\exp(r-l)}(0),\qquad
                v_l=\Var Y_l=l/2+O(1).
\]
Translate $Y_l$ by $-s/\alpha$ for $s\ge0$, keeping fixed
the Gaussian coordinates orthogonal to it. The change in
$\log Q$ is $-s$ and the changes in every $\alpha X_L(t)$
are in $[-s,s]$, since each prime contributes at most its
variance to the absolute covariance with $Y_l$.

On $\cI_l=\{t:t_l\le |t|\le e^{D T}\}$ for fixed $D>0$,
the absolute changes are at most $s/2$ for large $b$.
Indeed $2\Cov(X_L(t),Y_l)$ is a sum of cosines with weights
$1/\ell$ over $e^{r-l}<\log\ell\le e^r$. The prime number
theorem and partial summation replace it by
\[
      \int_{e^{r-l}}^{e^r}\cos(tz)\frac{\dd z}z
          + O\left((1+e^{D T})\exp(-c e^{(r-l)/2})\right).
\]
The integral is bounded by parts, since $|t|e^{r-l}\ge1$.
Thus the covariance is $O(1)$ whereas $v_l\to\infty$.
With $A(\cI)$ denoting restriction of the integral for $A^2$
to $\cI$ before taking the square root, both
$\rho A(\cI_l)/Q$ and $y/Q$ increase by a factor at least
$e^{s/2}$.

For $|Y_l|\le C_1 b$ and $0\le s\le C_2 b$, the image of
any event in this strip has $\nu_0$-probability at least
$e^{-C_3s}$ times its previous probability. The normal density
ratio is
\[
         \exp\left(\frac{sY_l}{\alpha v_l}
                       -\frac{s^2}{2\alpha^2v_l}\right)
\]
and the weight ratio is at least $e^{-2s}$. For every fixed
$M>0$ we have $\nu_0(|Y_l|>C_1b)\ll e^{-Mb}$ on choosing
$C_1$ sufficiently large. Indeed tilting by $e^{\pm Y_l}$
translates every argument of the weight by $O(l)$, and
$\log F_{0,y,u}$ has bounded Lipschitz constant.

\subsubsection*{A first lower bound}
For $|t|\le2t_l$ and any fixed real $v$,
\begin{equation}\label{eq:young}
     \EE_{\nu_0}e^{v(X_L(t)-Z)}
                  \le e^{C_v(1+l+\log b)} .
\end{equation}
Both the variance of the difference and its covariances with
all field values in the weight are $O(1+l+\log b)$. Up to
$\log\ell=e^{r-l}$ use the phase variation as in
\eqref{eq:pointleft}. Above that cutoff use the harmonic prime
sum and $T-r=\log b+O(1)$. Gaussian translation proves the bound.

Fix $\epsilon=\epsilon_0(K)$ at first and take $D=1$.
The deterministic measure in $A^2$ has mass
$\asymp e^{-l}/b$ on $[t_l,2t_l]$. Apply Jensen to a negative
power of the integral on this interval normalized by its
deterministic mass and use \eqref{eq:young}. It follows that
$\rho A(\cI_l)/Q\ge e^{-C_4 b}$ outside an event of probability
at most $1/4$, by taking $C_4$ large. Impose $|Y_l|\le C_1 b$
at cost at most $1/4$. With $s=2C_4 b$ the translation sends
this set into $U\ge1$. This proves the first part of
\eqref{eq:targetmove} with $C$ now fixed.

\subsubsection*{Removing the two extreme frequency ranges}
Choose $M>C+2$. The mass of the measure on $|t|>e^{D T}$
is $O(e^{-(D+1)T})$. Without restriction on $t$, Mertens
gives $e^{C'T}$ as an upper bound in \eqref{eq:young} at
$v=2\alpha$. Thus by choosing $D$ sufficiently large in terms
of $M,K$ we have $\rho A(|t|>e^{D T})/Q\le e^{-b/2}$ except
on a set of probability $O(e^{-Mb})$.

For $|t|<t_l$ choose $\epsilon$ anew. The deterministic mass
is at most $\pi$, so for each fixed $k\ge2$ Jensen gives
\[
  \EE_{\nu_0}(\rho A(|t|<t_l)/Q)^k
         \ll_k e^{-kb+C'_k(1+l+\log b)}
\]
by \eqref{eq:young}. Take $k>4(M+1)$, then take $\epsilon$
small enough. We obtain the same bound as for the high
frequencies with the same exceptional probability. Impose
also the bound on $|Y_l|$ with this $M$.

On the remaining set, if $e^{-j-1}\le U<e^{-j}$ with
$0\le j\le b/3$ integral, then
\[
          \frac{\sqrt{y^2+\rho^2 A(\cI_l)^2}}{Q}
                                  \ge e^{-j-1}/2 .
\]
Translate with $s=2(j+2)$. The probability of this part of
the set is $O(e^{C_5(j+1)}\nu_0(U\ge1))$. Sum with the
factor $e^{-Nj}$ for $N>C_5+1$. The contribution of
$U<e^{-b/3}$ is absorbed for $N>3M$ by the first part of
\eqref{eq:targetmove}, as are the exceptional sets.
This proves the second part and completes the proof.
\end{proof}

\section{The density and the pole of the inverse moment}\label{sec:origin}

We return to the prime phases. In this section write
$J=J_{\rm ar}$, $F_N=F_{N,0,2}$ and take $N$ large enough for
Lemma~\ref{lem:cost} with $N>2C$. We first prove a bound on
the variance when the product at the point is large.

\subsection{How much can the last primes move the sum?}

For every weight in Theorem~\ref{thm:transfer} we have
\begin{equation}\label{eq:Vupper}
    \EE_\nu U^k\ll_k1\quad(k>0),\qquad
                U=\frac{V}{\rho A+e^{-b/2}Q}.
\end{equation}
To see this, delete the last block $L/2<\log\ell\le L$ in the
weight and in the denominator, as in Section~\ref{sec:deletion}.
All positive moments of the two ratios of the denominators are
bounded, by \eqref{eq:delete} applied with the whole denominator
written using the logarithms of $A$ and $Q$. By \eqref{eq:omit}
and H\"older it suffices to bound the moments after deletion
for $k\ge2$ arbitrarily large.

Under this law, condition on all outside phases. Conditional
Jensen bounds $V^k$ by the conditional moment of order $k$ of
$S-P_{L/2}(\sigma)^\alpha$, since the conditional mean minimizes
the mean squared distance. Use \eqref{eq:uppertail} for $S-P^*$,
with the moment comparison for the two norms $A$ before and
after deletion. For the difference of products let $Z$ be
the sum of the complex logarithms of the last factors times
$\alpha$. They are centred, with sum of squared oscillations
\[
             \ll\sum_{L/2<\log\ell\le L}\ell^{-1-2\sigma}
                                  \ll e^{-b}.
\]
By Hoeffding and $|e^Z-1|\le |Z|e^{|Z|}$, the conditional
moment of order $k$ of the difference is
$O_k((e^{-b/2}Q_0)^k)$ with $Q_0=|P_{L/2}(\sigma)|^\alpha$.
This proves \eqref{eq:Vupper}.

The density $k_X$ of Lemma~\ref{lem:flat} satisfies for any
fixed $D>0$ and $0\le j\le2$
\begin{equation}\label{eq:conddecay}
       \|\nabla^j k_X(z)\|\ll_D(1+|z|)^{-D}.
\end{equation}
Indeed the Fourier argument bounds all derivatives through
order three, by choosing enough groups. For the density itself,
average over a disk of radius $(1+|z|)^{-D}$ using the gradient
bound and the tail estimate following \eqref{eq:conditional}.
For each successive derivative use a difference quotient of
step $(1+|z|)^{-D}$ with exponent $2D$ in the preceding bound.
In particular the density error in \eqref{eq:condgauss} is
$o(1)(1+|z|)^{-D}$ by using \eqref{eq:conddecay} with $2D$.

\subsection{Disks at arbitrary radii}

For $y>0$, conditioning on the small primes gives
\begin{equation}\label{eq:condcost}
 \PP(|S|\le y\mid\cP)\ll_N
        \frac{y^2}{(J+y)^2}\left(\frac{V+y}{J+y}\right)^N.
\end{equation}
For $J\le4y$ use the bound one. For $J>4y$ with $V\ge J/4$
use bounded density in units of $V$. Otherwise use
\eqref{eq:conddecay} with $D=N+2$ since $|z-B_0|\ge J/2$
on $|z|\le y$.

By \eqref{eq:Vupper}, the right side of \eqref{eq:condcost}
is bounded by a constant times
\[
 y^2 (1+U)^N(1+E_0/J)^{N+2}
                   (F_{N,y,2}+e^{-Nb/2}F_{0,y,2}).
\]
Indeed $E_y/(J+y)\le1+E_0/J$, while
$V+y\ll(1+U)(D_y+e^{-b/2}Q)$. Apply \eqref{eq:all}
and \eqref{eq:Vupper} under each of the two weights.
Lemma~\ref{lem:cost} absorbs the second contribution.
This proves the upper bound in \eqref{eq:compdisk}.

For the other direction, weight by $F_{N,\delta y,2}$ for a
small fixed $\delta>0$ to be chosen. On a set of probability
at least $c>0$ under this weight,
\begin{equation}\label{eq:goodcomp}
   Q\le C_1(\rho A+\delta y),\qquad
       J\le C_2 E_0,\qquad |S-P^*|\le C_2\rho A .
\end{equation}
First apply Lemma~\ref{lem:cost}, then
Theorem~\ref{thm:transfer}, taking $C_2$ large enough
in terms of $C_1$ and the probability bound from the lemma.
The constants are independent of $\delta$.

If $\rho A\le\delta y$, these inequalities imply $|S|\le y$
when $\delta$ is chosen sufficiently small. Otherwise
$Q\le 2C_1\rho A$, so we may further require $V\ge c'\rho A$
in this second case at probability cost at most $c/2$ by
\eqref{eq:varsmall}. Now $V\asymp\rho A$ and $|B_0|/V\ll1$.
The lower bound in \eqref{eq:condgauss} on a compact set
gives
\[
       \PP(|S|\le y\mid\cP)\gg
              \min(1,y^2/V^2)\gg_\delta y^2 F_{N,\delta y,2}.
\]
The good set can depend on all phases. On its retained part,
the sum of $\one_{|S|\le y}$ and $\PP(|S|\le y\mid\cP)$
is at least $c''y^2 F_{N,\delta y,2}$, since
$y^2 F_{N,\delta y,2}\le\delta^{-2}$ also in the first case.
Taking expectations proves the lower bound because
$F_{N,\delta y,2}\asymp_\delta F_{N,y,2}$.
Letting $y$ tend to zero at fixed $X$ proves the claim for
$g_X(0)$, using continuity and the positive minimum of the
finite product modulus.

\subsection{The pole at two}

We have $\EE E_0^{-u}\asymp\EE M(W)^{-u}$ even for $u=2$.
This is the comparison after \eqref{eq:ariweight} applied to
the norms alone. Also $\EE |S|^{-u}\gg\EE E_0^{-u}$ by Jensen
under weight $E_0^{-u}$ and \eqref{eq:all} at a positive power
of $|S|/E_0$. For the second lower bound in \eqref{eq:comppole}
use $F_{N,0,u}$. With probability bounded below under this
weight we have $Q\ll\rho A$, $J\ll E_0$ and $V\gg\rho A$,
as in \eqref{eq:goodcomp} at $y=0$. On this event the
conditional density is $\gg V^{-2}$ on $|z|\le V$.
Integrating $|z|^{-u}$ gives a conditional expectation
$\gg V^{-u}/(2-u)\gg F_{N,0,u}/(2-u)$, proving this bound.

For the upper bound, outside $|z|\le J/4$ the cost is
$O(J^{-u})$. Inside use \eqref{eq:conddecay} as in
\eqref{eq:condcost}, obtaining at most
\[
             C_N\frac{J^{-u}}{2-u}(V/J)^N .
\]
The expectation of $J^{-u}$ is $O(\EE E_0^{-u})$ by
\eqref{eq:all}. For the second expression use the same
comparison as after \eqref{eq:condcost}, with the power
$N+u$ of $1+E_0/J$ and weights $F_{N,0,u}$ and $F_{0,0,u}$.
The result is $O(I_u(0)/(2-u))$. This proves
\eqref{eq:comppole}.

\subsection{Uniform control near zero}

We give details because the bound $\EE V^{-2}$ for the density
can be much too large on the right. Use $C=C(Z)$ as in
\eqref{eq:smooth} and $\widehat Q=e^{\alpha Z_r}$. Write
$\widehat F_N$ for $F_N$ with $A,Q$ replaced by
$C,\widehat Q$. For each fixed $k>0$ we have
\begin{equation}\label{eq:weighinv}
     \EE\widehat F_N\ll\EE F_N,\qquad
     \EE [F_N(\mu/A)^k]\ll_k\EE F_N ,
\end{equation}
also with $N=0$. Indeed $\widehat F_N$ is an allowed weight
in Section~\ref{sec:mixed}. With probability bounded below,
$A/C$ and $Q/\widehat Q$ are both bounded above and below
by \eqref{eq:quotient} and \eqref{eq:pointcomp}. This gives
the first comparison. On $A\le C$,
\[
        F_N\le\widehat F_N
                \max(1,C/A,\widehat Q/Q)^{N+2}.
\]
Use the moments of the ratios on the right and $\mu\le C$.
On $A>C$ we already have $\mu/A\le1$. This proves
\eqref{eq:weighinv}.

Suppose $|z|\le\rho\mu$. For $d=2,4$ we bound the derivatives
of order $d-2$ of the conditional density. If $J>4\rho\mu$,
\eqref{eq:conddecay} bounds them by
$C_N J^{-d}(V/J)^N$. Their expected absolute values on this
event are at most
\[
                 C'_N(\rho\mu)^{2-d}\EE F_N .
\]
Indeed repeat the comparison after \eqref{eq:condcost}
at $y=0$ with the additional factor $E_0^{2-d}$ absorbed
using $E_0\ge\rho A$ and \eqref{eq:weighinv} under each
weight. H\"older also uses the moments of $U$ and $E_0/J$.

On the remaining event $\cB=\{J\le4\rho\mu\}$ we claim
\[
        \EE[\one_{\cB} V^{-d}]
                 \ll(\rho\mu)^{2-d}\EE\widehat F_N .
\]
Under $\widehat F_N$ on $\cB$, $\widehat Q/(\rho C)$ has
all fixed positive moments bounded, since it is at most
$4(\widehat Q/Q)(E_0/J)$. So does $\rho C/V$ on this event.
Indeed for large $x$, impose $C/A,E_0/J\le e^{x/5}$ outside
a set of weighted probability $O_D(e^{-Dx})$ for any fixed $D$.
If $\rho C/V>e^x$, we then have $V<e^{-4x/5}\rho A$ and
$Q\le4e^{2x/5}\rho A$. Apply \eqref{eq:varsmall} at $3x/5$.
This proves the moment bound. Now use
\[
     V^{-d}\le(\rho\mu)^{2-d}(\rho C)^{-2}(\rho C/V)^d,\qquad
     (\rho C)^{-2}=\widehat F_N
           (1+(\widehat Q/(\rho C))^2)^{1+N/2}
\]
and H\"older, proving the claim.

These bounds justify the derivative estimates and also show
that \eqref{eq:gzero} holds throughout the present range, by
the weighted error following \eqref{eq:conddecay}. For a
lower bound on this disk take the event used for the second
lower bound in \eqref{eq:comppole}, now under $F_N$, and
further require $A\ge c\mu$ by \eqref{eq:weighinv}. Then
$|z-B_0|/V$ is bounded and the conditional density is
$\gg V^{-2}\gg F_N$. This proves the claim for $g_X(z)$.
Taylor expansion as in Section~\ref{sec:disks} gives
\eqref{eq:rightdensity}, completing Theorem~\ref{thm:compensate}.

\section{Explicit orders of the small disk probabilities on the right}
\label{sec:rules}

We now evaluate $I_u(y)$ in \eqref{eq:cost}. When the product
is small enough on the paths that matter for the moment,
the two endpoint distances suffice. In a second range, a
single normally distributed coordinate determines whether the
integral is large enough to cancel the product. Further to
the right, higher moments of the integral enter. The case of
small $\alpha$ also allows a path that rises to the required
level and descends again.

Use $R=\sqrt{1+T}$, $\tau=\alpha^2$ and $m=\tau r/2$.
Put
\begin{equation}\label{eq:normalorder}
 l_y=-\log\max(y,\rho\mu),\qquad
 \mathfrak n_u(t)=\frac1R\exp\left(\frac{u^2m}2-\frac{(t-um)^2}{2m}\right).
\end{equation}
We first give the rule for choosing an order of the moment
on the half-line. Define $h_0,p_c,\Delta$ by
\begin{equation}\label{eq:htable}
 \begin{array}{c|ccc}
      &h_0&p_c&\Delta\\ \hline
  \alpha\le1 &(\tau-1)/2 &2/\tau &(1-\tau)/2\\
  1\le\alpha\le2 &\alpha-1&2/\alpha&0\\
  \alpha\ge2 &\tau/4&1&\tau/4-1 .
 \end{array}
\end{equation}
For bounded $p\ge0$ the exponential growth in \eqref{eq:farorder}
is
\begin{equation}\label{eq:hp}
 \log\cH_T(p)=T \mathfrak h(p)+O(\log(2+T)),\qquad
 \mathfrak h(p)=p h_0+\Delta(p-p_c)_++\tfrac\tau4(p-p_c)_+^2 .
\end{equation}
In particular $\log\mu=h_0T+O(\log(2+T))$. To check
\eqref{eq:hp}, use the table for $\cC$ at $\max(p,1)$.
Above $p_c$ one has $\mathfrak h(p)=1-p+\tau p^2/4$. At $p_c$
the slope increases by $\Delta$. We will need the actual
$\cH_T$ including its factors of polynomial size.

\subsection{Choosing the moment}

For large $b$ the ratio $\rho A/Q$ has to take an unusually
large value for cancellation to occur. A positive power $p$
of this ratio under the weight $Q^{-u}$ inserts $A^p$,
changes the power of $Q$ to $-u-p$ and costs $e^{-bp}$.
This leads us to choose $p$ minimizing
\begin{equation}\label{eq:opt}
       \Psi_b(p)=(u+p)^2 m/2-bp+T \mathfrak h(p),\qquad p\ge0 .
\end{equation}
The minimizer is unique. With
$B_-=(u+p_c)m+h_0T$ and $B_+=B_-+\Delta T$ it is
\begin{equation}\label{eq:optp}
 p=
 \begin{cases}
  ((b-um-h_0T)/m)_+,& b<B_-,\\
  p_c,& B_-\le b\le B_+,\\
  p_c+(b-B_+)/(m+\tau T/2),&b>B_+ .
 \end{cases}
\end{equation}
To see how precisely one needs this choice, keep $m$ fixed
and write $p'$ for the choice with $b$ replaced by $b'$.
The two one-sided slopes in \eqref{eq:opt} give
\eqref{eq:optp} and
\begin{equation}\label{eq:stability}
  \frac m2(p'-p)^2\le\Psi_b(p')-\Psi_b(p)
                            \le\frac{(b'-b)^2}{2m}.
\end{equation}
Indeed subtracting $m(x-p)^2/2$ from $\Psi_b(x)$ leaves a
convex function still minimized at $p$ on $x\ge0$. This gives
the first bound. Exchanging $b,b'$ gives an upper bound of
$(b'-b)(p'-p)-m(p'-p)^2/2$, which proves the second.
Thus a change of order $\sqrt m$ in the linear coefficient
costs at most a bounded factor in the exponential, even at the
corner. We still need the factors of smaller order.

Define
\begin{equation}\label{eq:sharp}
 \cD_u=\frac{\cH_T(p)}{R J(p)}e^{(u+p)^2m/2-bp},\qquad
             J(p)=1+\frac{\Delta R}{1+\Delta R^2|p-p_c|}.
\end{equation}
The factor $1/R$ comes from a normal density. The further
division by $J(p)$ is needed at a corner. At $p=p_c$ the mass
of the moment can be spread over a length of order $\Delta T$
in the logarithm of the norm. Only a window of length $O(R)$
is useful at a given displacement.

\begin{thm}\label{thm:rules}
Take $1\le u\le2$ and $y\ge0$ in \eqref{eq:cost} with $N$
sufficiently large. All comparisons below are uniform, with
the same convention on constants as in
Theorem~\ref{thm:compensate}.

\smallskip
\noindent\emph{The first ranges for $\alpha\ge3/4$.}
For a sufficiently small fixed $c>0$ one has
\begin{equation}\label{eq:rules1}
  I_u(y)\asymp
   \begin{cases}
   \EE\max(y,M(W))^{-u},& l_y\le um-cr,\\
   \mathfrak n_u(l_y),& |l_y-um|\le cr .
   \end{cases}
\end{equation}
In the first line use the right side of \eqref{eq:three}
multiplied by $B_y^{-u}$, with
\begin{equation}\label{eq:raise}
 B_y=\max(y,B),\quad x_y=x_0+\alpha^{-1}\log(B_y/B),\quad
 w_y=v_0+(z_0-x_y)/r
\end{equation}
in place of $B,x_0,w$. The parameters on the right are from
\eqref{eq:gaps}.

\smallskip
\noindent\emph{The first range for $\alpha<3/4$.}
Set
\begin{equation}\label{eq:smallpar}
 \gamma=\tau u/2-\Delta,\qquad H'=b+\Delta(T-r),\qquad
                         D=\log^+(y e^{b+\Delta T})
\end{equation}
with $D=0$ at $y=0$. For $x\ge0$ put
\begin{equation}\label{eq:endcdf}
 F_D(x)=\Phi\left(\frac{x-D-\gamma r}{\sqrt m}\right)
             -e^{4\gamma x/\tau}
                  \Phi\left(\frac{-x-D-\gamma r}{\sqrt m}\right).
\end{equation}
If $H'-D\le(\gamma+1-\tau/8)r$, then
\begin{equation}\label{eq:rules2}
        I_u(y)\asymp e^{u^2m/2}
                   \int_{H'}^\infty e^{-u(x-H')}\dd F_D(x).
\end{equation}

\smallskip
\noindent\emph{All remaining cases.}
Here $p$ in \eqref{eq:optp} is bounded above and bounded
away from zero. One has
\begin{equation}\label{eq:rules3}
       I_u(y)\asymp\cD_u+\one_{y\ge\rho\mu}\mathfrak n_u(-\log y),
\end{equation}
omitting the second term at $y=0$.
\end{thm}

The division at $3/4$ is convenient for the proofs. In
\eqref{eq:rules2} the quantity $\gamma$ can have either
sign. It is the drift after reversing time under the inverse
power of the product. Here $F_D$ is the distribution function
of the maximum of this path when just the terminal value
is increased by $D$. In \eqref{eq:rules3} the term $\cD_u$
comes from the norm of the integral while the second term
comes from a product already of size comparable to the radius.

\subsection{The two changes for the unweighted density}

We deduce \eqref{eq:unitright} from Theorem~\ref{thm:rules}.
Take $\alpha=1$, $u=2$ and $y=0$. Now $l_y=H=b+\tfrac12\log R$.
For $H\le(1-c)r$ the end of Section~\ref{sec:distances} applied
to the maximum at $\lambda=2$ gives
\[
         I_2(0)\asymp e^r\Phi\left(\frac{H-r}{\sqrt{r/2}}\right)
                       \asymp R^{-1} e^{r-(H-r)^2/r}.
\]
The second expression continues to hold until $H=(1+c)r$ by
\eqref{eq:rules1}. Expanding the exponent gives the first line
of \eqref{eq:unitright} throughout this range, since
$2-b/r$ is bounded below and $(\log R)^2/r$ is bounded.

For $H>(1+c)r$ the last rule applies. Here $h_0=\Delta=0$,
$p_c=2$ and $B_-=B_+=2r$. For $b\le2r$ the minimizer is
$p=2b/r-2$ and $\cH_T(p)\asymp (1+(1-p/2)R)^{-p/2}$
by \eqref{eq:localtable} and \eqref{eq:farorder}.
For $b\ge2r$ it is $p=2+2(b-2r)/(r+T)$ and
$\cH_T(p)\asymp e^{(p-2)^2T/4}$. Substituting these values
in \eqref{eq:sharp} gives \eqref{eq:unitright}. In particular
for $b$ near $r$, $H-r=O(\sqrt r)$, the ratio of $I_2(0)$
to $\EE Q^{-2}$ has order $1/\sqrt T$.

\section{A reversed walk with a raised endpoint}\label{sec:return}

We begin the proof of Theorem~\ref{thm:rules} with the two
cases where powers of a maximum suffice. In this section
$1\le u\le2$. The identity
\begin{equation}\label{eq:phicost}
 F_{N,y,u}=Q^{-u}\phi_{N,u}(D_y/Q),\qquad
 \phi_{N,u}(v)=\frac{v^N}{(1+v^2)^{(N+u)/2}}
                           \asymp\min(v^N,v^{-u})
\end{equation}
will also be useful in the remaining cases.

\subsection{Raising the initial level}

Suppose $l_y\le um-cr$ as in the first line of
\eqref{eq:rules1}. By \eqref{eq:gaps} and \eqref{eq:raise},
$\alpha r w_y=l_y+O(1)$. Indeed
\[
   \alpha r w_y=-\log B_y+(\log\omega_{T-r}-b)_+
\]
and the last term is bounded since $T-r\le1+\log^+ b$.
Thus $\lambda-2w_y$ is bounded below by a positive constant
for $\lambda=\alpha u$.

Let $Y_y=\max(y,M(W))$. The comparisons of
Sections~\ref{sec:weights} and \ref{sec:mixed} give
\begin{equation}\label{eq:trap}
 B_y^N\EE Y_y^{-u-N}\ll I_u(y)
              \le\EE F_{0,y,u}\asymp\EE Y_y^{-u}.
\end{equation}
To see this, replace $A,Q$ by $C(Z),\widehat Q$ as in
\eqref{eq:weighinv}. Under the weight obtained by making
these changes, the original and new norms are comparable
on a set of probability bounded below. This suffices for a
lower bound on the original expectation. At $N=0$ use also
the moments of $C(Z)/A,\widehat Q/Q$ for the upper bound.
The numerator after replacement in $D_y^N/E_y^{u+N}$
is at least $B_y^N$ since $C(Z)\ge\max(\mu,\omega_T)$.
For the remaining negative powers use \eqref{eq:Fmean}
including the constant $y$ in the maximum.

Section~\ref{sec:distances} applies to $Y_y$ at both orders
with the changes in \eqref{eq:raise}, since the initial
level has just been raised. The bounds on $u$ there only
enter the passage to the arithmetic sum. In \eqref{eq:twointegral}
for $Y_y^{-u}$ a fixed proportion of the integral comes from
$x$ bounded. Indeed for $w_y\le0$ keep $1\le\lambda x\le2$.
In the middle range use $P\le x\le2P$ from that proof, with
$P$ bounded since $\lambda-2w_y$ is bounded below. On this
part of the integral changing $\lambda$ to $\alpha(u+N)$
costs a bounded factor. Hence the outer expressions in
\eqref{eq:trap} are comparable, proving the first assertion.

\subsection{When the walk can turn back}

We prove \eqref{eq:rules2}. Suppose $\alpha<3/4$ and use
\eqref{eq:smallpar}. In the smooth norm $C$ of \eqref{eq:smooth}
retain the terms for $i\le r$ and replace $\omega_{T-i}$ by
$e^{-\Delta(T-i)}$ at bounded cost. The term $\mu$ duplicates
the first one up to a constant. Thus set
\[
 C'=\left(\sum_{i=0}^r e^{\eta(\alpha Z_i-\Delta(T-i))}\right)^{1/\eta},
 \qquad
 \widehat F_j=\widehat Q^{-u}\phi_{j,u}
                    \left(\frac{\sqrt{y^2+\rho^2(C')^2}}{\widehat Q}\right)
\]
with $\widehat Q=e^{\alpha Z_r}$. This weight is allowed in
Section~\ref{sec:weights}. The occupation bound there just
requires one affine boundary stopped at $r$ and the value at
that time.

For bounded positive $j$ let $\nu$ have weight $\widehat F_j$.
For $d=2/\tau-1/32$ we have
\begin{equation}\label{eq:extra}
       \EE_\nu[(A/C')^d+(C'/A)^k]\ll_k1\qquad(k>0).
\end{equation}
For the second term keep the bands up to $r$ in the proof of
Proposition~\ref{prop:quotient}. For the first, $d>2$ and
$\tau d/2<1$ with a fixed margin. In particular
$\cC_T(d)\ll\mu^d$ by \eqref{eq:hightable}. On the half-line
we may sum the moments under the weight. Indeed the cost
of interval $j'$ is at most $C e^{C\Lambda_{j'}}\cC_T(d)$
by \eqref{eq:cross} as in \eqref{eq:oneH}, using the smooth
model of Section~\ref{sec:far}. Apply Minkowski to the
squared norm with weights $(j')^{-2}$ and use \eqref{eq:osc1}.

In \eqref{eq:bandmodel} we have $\EE N_i^d\ll1$ uniformly
by the same local estimate. Given $W$, apply Minkowski
in power $d/\eta$ to the sum of $\eta$th powers of
$R_i(W)N_i$ up to $r$. The sum of the resulting bounds is
$O(C'(W)^\eta)$, writing $C'(W)$ for $C'$ on the walk.
After $r$ the increments are independent of the weight.
The deterministic factors at $i$ relative to those at $r$
are $\ll e^{-(1-\Delta)(i-r)}$ and the moment of the
exponential increment at order $d$ is
$e^{\tau d^2(i-r)/4}$. Since $\tau d/4<1/2<1-\Delta$
with fixed margin, these contributions are summable in
$L^d$. This proves \eqref{eq:extra}.

Take $p'=2/\tau-1/16$ and $N\ge p'$. We have
\begin{equation}\label{eq:lowpowercomp}
      \EE\widehat F_N\ll I_u(y)\ll\EE\widehat F_{p'} .
\end{equation}
For the lower bound impose bounded ratios in both directions
for $C',A$ and for $\widehat Q,Q$ under $\widehat F_N$.
For the upper use
$\phi_{N,u}(vz)\ll\phi_{p',u}(v)(z^{p'}+z^{-u})$
for $v,z>0$, then apply \eqref{eq:extra} and
\eqref{eq:pointcomp} under $\widehat F_{p'}$.
H\"older is available since $p'<d$.

For $j=p',N$ replace the short products by the walk and the
power sum by its maximum by \eqref{eq:Fmean}. Under the
weight $e^{-\alpha u W_r}$ the walk acquires drift
$-\alpha u/2$ and the normalization is $e^{u^2m/2}$.
The contribution at $r-i$ after multiplication by $\rho$
and division by the point term has logarithm
\[
               -H'+\alpha B_i+\gamma i ,
\]
where $B$ is a centred walk with the law of $W$, read in
reverse time. Taking the maximum with $y$ before division
increases the value at $i=r$ by $D$. Fill the unit steps
with bridges. The proof of \eqref{eq:griderr} still holds
conditionally on the grid maximum and the last value,
by \eqref{eq:several}. Thus the logarithmic error has
bounded exponential moments of all fixed orders even given
these two values. With
\[
       X_t'=\alpha B_t+\gamma t,\qquad
       M'=\max\left(\sup_{0\le t\le r}X_t', X_r'+D\right),
\]
we conclude that
\begin{equation}\label{eq:lowrepr}
 \EE\widehat F_j\asymp e^{u^2m/2}
       \EE\exp\{-u(M'-H')_+-j(H'-M')_+\}.
\end{equation}
Reflection gives the distribution function $F_D$ of $M'$
in \eqref{eq:endcdf} by restricting the endpoint to $x-D$
when the barrier is $x$.

\subsection{Keeping just the part above the level}

We need to show
\begin{equation}\label{eq:densitycompare}
    \int_0^{H'}e^{-p'(H'-x)}\dd F_D(x)
        \ll \int_{H'}^\infty e^{-u(x-H')}\dd F_D(x).
\end{equation}
Put $s=\sqrt{\tau r}$ and $B(x)=(x-D-\gamma r)^2/s^2$.
For $x>0$ the density multiplied by $\sqrt\pi s$ is a sum
of two nonnegative terms
\begin{align*}
 f_0(x)&=e^{-B(x)}(1-e^{-4xD/s^2}),\\
 f_1(x)&=e^{4\gamma x/\tau}\int_{x+D}^\infty
                    \frac{4w}{s^2}e^{-(w+\gamma r)^2/s^2}\dd w .
\end{align*}
The first is for the raised terminal value. For the other
differentiate the probability of staying below $x$ at fixed
endpoint and integrate over endpoints at most $x-D$, putting
$w=2x-X_r'$.

Fix $h\in[H'+1,H'+2]$. For $0\le x\le h$,
$B'(x)\le2/\tau-1/4+O(1/r)$ by the hypothesis on $H'-D$.
Put $p''=2/\tau-1/8$. Hence
$f_0(x)\le e^{p''(h-x)}f_0(h)$ for large $r$ by monotonicity
of the last factor of $f_0$. Write $f_1(x)=e^{-A(x)}L(x+D)$
with
\[
           A(x)=-4\gamma x/\tau+((x+D+\gamma r)_+)^2/s^2 .
\]
For $0\le z\le z'$ we have $L(z)\ll(1+z'-z)L(z')$.
Indeed if $z+\gamma r\ge0$ then
\[
  L(z)=2-\frac{4\gamma r}{s^2}\int_0^\infty
                     e^{-(w^2+2(z+\gamma r)w)/s^2}\dd w .
\]
For $\gamma\ge0$ this is increasing. For $\gamma<0$ the
integral is comparable to $s^2/(s+z+\gamma r)$, giving
the bound. For $z+\gamma r<0$ we have
$L(z)\asymp1+|\gamma|r/s$ by direct integration and can use
the same comparison from $-\gamma r$ onwards.

If $D\le\tau r/32$ then on $[0,h]$,
\[
 A'(x)\le\max(-4\gamma/\tau,\,2(h+D-\gamma r)/s^2)
                                              \le p'',
\]
since $-4\gamma/\tau=2/\tau-2-2u$ and
$H'-D\le(\gamma+1-\tau/8)r$. It follows that
$f_1(x)\ll(1+h-x)e^{p''(h-x)} f_1(h)$.

If $D>\tau r/32$, on the part where $x+D+\gamma r\le\tau r$
we have $A'(x)\le2/\tau-2$. Beyond it $L(x+D)\ll1$ and
$A(x)=B(x)+4xD/s^2$. There $f_1(x)\ll e^{-B(x)}$ while
$f_0(h)\gg e^{-B(h)}$ since $h\ge1$. Use the estimate
for $B'$. If $[x,h]$ contains the dividing point, compare
$f_1$ up to that point, then use the estimate for $e^{-B}$.
In all cases
\[
    f_0(x)+f_1(x)\ll(1+h-x)e^{p''(h-x)}(f_0(h)+f_1(h)).
\]
Integrate in $x$ up to $H'$ with the weight on the left
of \eqref{eq:densitycompare} and then average over $h$.
As $p'>p''$ this proves \eqref{eq:densitycompare}.
Equations \eqref{eq:lowpowercomp} and \eqref{eq:lowrepr}
now give \eqref{eq:rules2}.

\section{The size selected by a power of the integral}\label{sec:corner}

To prove \eqref{eq:rules3} we will reserve a Gaussian of variance
comparable to $T$ in $\log Q$. Integrating this Gaussian near
a specified value will give the factor $1/R$ in \eqref{eq:sharp}.
For this step we need to locate the logarithm of the integral
to within $O(R)$ under a power of its norm.

Work in the Gaussian model of Lemma~\ref{lem:cost}. Put
\[
  Z_1=\alpha X_{\exp(r/2)}(0),\qquad
  Z_2=\alpha X_{\exp r}(0)-Z_1,\qquad \log Q=Z_1+Z_2 .
\]
Each of the independent variables $Z_1,Z_2$ has variance
$m/2+O(1)$. For a fixed large $D$ let $A_o$ be $A$ restricted
to the frequencies
\begin{equation}\label{eq:older}
                       e^{-r/2}\le |t|\le e^{D T}.
\end{equation}
We use powers $p$ in a fixed compact subinterval of $(0,\infty)$
such that
\begin{equation}\label{eq:margin}
 \tau(u/2+p/4)-((1-\tau)/2)_+\ge c_0>0 .
\end{equation}
In this section and the next two, $\EE_q$ denotes expectation
under the Gaussian probability tilted by
\begin{equation}\label{eq:windowweight}
            Q^q e^{v Z_1/R},\qquad
              q=-u-p+O(R^{-1}),\quad |v|\le C
\end{equation}
and normalized to total mass one. Constants can depend on the
bounds for $p$, $c_0$, $C$ and the implied constant here.
The letter $q$ is local to this change of probability.

\begin{prop}\label{prop:location}
Suppose $p$ in \eqref{eq:optp} satisfies the above conditions
and put $z=b-(u+p)m$. With $J(p)$ as in \eqref{eq:sharp},
\begin{equation}\label{eq:location}
 \EE_q\big[A_o^p e^{-a_0|\log A_o-z|/R}\big]
                           \asymp\cH_T(p)/J(p)
\end{equation}
for every fixed $a_0\ge2$. Moreover, for some $c'>0$,
\begin{equation}\label{eq:removed}
        \EE_q (A^2-A_o^2)^{p/2}\ll e^{-c'T}\cH_T(p).
\end{equation}
\end{prop}

\subsection{The ordinary moments under the new weight}

For $s=p+O(R^{-1})$ we first prove
\begin{equation}\label{eq:qordinary}
                   \EE_q A^s\asymp\cH_T(s).
\end{equation}
For the part $|t|\ge1$ use the smooth field of
\eqref{eq:smoothfield} by Gaussian comparison. The integral
of the truncated costs in \eqref{eq:halfint} holds with the
weight \eqref{eq:windowweight}. Its right side is independent
of that weight. Thus up to order $3/2$ the comparison follows
from \eqref{eq:far}. For $s\ge3/2$, \eqref{eq:cross} gives
$\EE_q B_j^s\le C e^{C\Lambda_j}\cC_T(s)$ in this model
with the notation of \eqref{eq:oneH}. The reverse bound with
negative sign at $j=1$ gives the lower estimate. Sum by
subadditivity up to order two and by Minkowski above it, as
in Section~\ref{sec:first}, using \eqref{eq:osc1}.

For the part $A_i$ of the norm on band $i$ in
Section~\ref{sec:near}, \eqref{eq:bandmodel} and Gaussian
translation give
\begin{equation}\label{eq:bandq}
 \EE_q A_i^s\ll
   \exp\left(\frac{\tau s^2 i}4+
       \frac{\tau q s\min(i,r)}2+O(i/R+1)\right)\cC_{T-i}(s).
\end{equation}
The factor in \eqref{eq:weights} involving $h$ only lowers
the bound. For the extra tilt at $r/2$ one may keep a
nonintegral time in the walk using the same covariance
calculation. From the local tables,
\[
 \cC_{T-i}(s)\ll (1+i)^C e^{((1-\tau)/2)_+s i}\cC_T(s).
\]
Indeed for $\alpha\le1$ the growth exponent at order $s$ is
at least $(\tau-1)s/2$, and for $\alpha>1$ it is nonnegative.
Ratios of the remaining powers of $1+T$ or sums with $s_T$
cost a polynomial in $1+i$. For \eqref{eq:hightable} after
taking out the larger exponential the remaining factor is
nondecreasing in time, by changing $w$ to $t-w$ in the integral
if $\lambda>0$. Also $\cC_T(s)\ll\cH_T(s)$ by retaining the
first interval in the half-line. Since $r=T-O(\log(2+T))$,
\eqref{eq:margin} now gives
\[
      \EE_q A_i^s\ll e^{-c_1 i}\cC_T(s).
\]
These bounds are summable even after multiplication by any
fixed power of $1+i$. This proves \eqref{eq:qordinary}.
The bands removed near zero in \eqref{eq:older} have
$i\ge r/2-1$. For $|t|>e^{D T}$, the mass of the deterministic
measure is $O(e^{-(D+1)T})$, and under \eqref{eq:windowweight}
the moment at a point of any fixed order is at most $e^{C'T}$
by Mertens. Use Jensen for the normalized integral at order
$\max(2,p)$, then take $D$ large enough. This proves
\eqref{eq:removed}.

Throughout the proof of \eqref{eq:location} we can work with
$A$ in place of $A_o$. When the omitted norm is at most
$A_o$ the tests are comparable, and otherwise both costs are
bounded by a constant times the $p$th power of the omitted
norm. This gives an exponentially small additive error.
The same comparisons work at nearby bounded positive orders
in \eqref{eq:qordinary}.

\subsection{Away from the change of slope}

When $|p-p_c|\ge1/R$ we have, for $|w|\le1/4$,
\begin{equation}\label{eq:locdiff}
 \frac{\cH_T(p+w/R)}{\cH_T(p)}
                  \asymp \exp\big(w \mathfrak h'(p)T/R\big).
\end{equation}
We verify the uniformity. In the exponential part of
\eqref{eq:hp} this follows by the quadratic formula on either
side of the change. If $\alpha\le1$ and $s\ge2$, write
$\delta=s/2-1$. The remaining factor for $\cC_T(s)$ is
comparable to
\begin{equation}\label{eq:correct}
      1+\frac{\delta^2}{R^{-2}+\delta|s-p_c|}
\end{equation}
by \eqref{eq:hightable}. This is bounded if $\delta=O(1/R)$.
Otherwise the changes in $\delta$ and $|s-p_c|$ cost bounded
ratios. For $\alpha>1$ above order two the remaining factor
is bounded since $\lambda\le-\delta^2$.

Below order two the sums involving $s_T$ in \eqref{eq:localtable}
vary by bounded factors on the indicated scale within each case,
and exponents of quantities between $R^{-C}$ and $R^C$ change
by $O(1/R)$. The adjacent expressions agree at the boundaries.
For $s\le1$ use $\cC_T(1)^s$ in \eqref{eq:farorder}.
The ratios of the factors $\Theta_T(\max(1,s))$ are bounded
on the same scale. If $|s-1|=O(1/R)$ with $\alpha\le2$ then
$\Theta_T(\max(1,s))=O(R)$. For $\alpha>2$ the restriction on
the distance to $p_c$ keeps $|s-1|$ comparable to $|p-1|$.
Thus the denominator involving $\Theta$ also varies by a bounded
factor. This proves \eqref{eq:locdiff}.

Since $p>0$ solves \eqref{eq:opt} away from $p_c$ we have
$z=\mathfrak h'(p)T$. Under the additional weight $A^p$ the variable
$(\log A-z)/R$ has bounded exponential moments at parameters
$\pm1/4$ by \eqref{eq:qordinary} and \eqref{eq:locdiff}.
It therefore lies in a fixed bounded interval with probability
at least $1/2$. This gives \eqref{eq:location} since $J(p)\asymp1$.
The same proof works if $|p-p_c|\le1/R$ and $\Delta R$ is
bounded. In this case the change of slope costs $O(1)$ in the
exponent over the whole window, \eqref{eq:correct} is bounded
when $\alpha\le1$, and for $\alpha>2$ the possible large
factor $\Theta$ is $O(R)$ there. At $p=p_c$ use $z/T$ for
the slope, anywhere on $[h_0,h_0+\Delta]$.

We treat the remaining case $\Delta R$ large first at $p=p_c$.
The extra shift $O(1/R)$ in \eqref{eq:windowweight} is still
allowed.

\section{A window at either corner of the moment exponent}
\label{sec:angle}

Set $p=p_c$ and take $\Delta R$ sufficiently large. For any
fixed $a_0>0$ put
\[
       f(B)=B^p w_{a_0}((\log B-z)/R),\qquad
                   w_{a_0}(v)=(e^v+e^{-v})^{-a_0}.
\]
This function is increasing for $T$ large. We prove
\begin{equation}\label{eq:corner}
         \EE_q f(A)\ll_{a_0}\frac{\cH_T(p)}{1+\Delta R}
\end{equation}
for every $z$, with the reverse inequality for
$h_0T\le z\le (h_0+\Delta)T$. The smoothed exponential has the
derivative bounds of Section~\ref{sec:compare}. Multiplying $B$
by a bounded factor changes $f$ by a bounded factor.
It therefore suffices to bound the two half-lines and the near
part separately, with a matching lower bound on just the
positive half-line. For the near part use
\[
            \left(\sum_i A_i^2\right)^{1/2}
                             \ll\max_i(1+i)A_i .
\]
This bounds its cost by $\sum_i(1+i)^C\EE_q f(A_i)$ up to
a constant.

\subsection{A corner caused by the distant intervals}

Here $\alpha>2$ and $p=1$. The moments on a single interval
and on the half-line differ by a factor
$\asymp R(1+\Delta R)$ by \eqref{eq:theta}. Hence
\eqref{eq:bandq} and its exponential decay relative to
$\cC_T(1)$ already suffice for the near part.

Use the smooth Gaussian model of Section~\ref{sec:far}.
For large $R$ and any $B>0$,
\[
      f(B)\asymp
        \int_0^\infty e^{-a_0|\log y-z|/R}
                               \min(1,B^2/y^2)\dd y ,
\]
as follows by splitting at $B$. By \eqref{eq:support} under
the weight \eqref{eq:windowweight}, the expectation of the
minimum for $A_+$ can be replaced at bounded cost by
$\min(1,\EE[(B_1/y)\min(1,B_1/y)])$ under the original
probability. The bound $\bar\mu/y$ for this last quantity gives
the required upper bound $O_{a_0}(\bar\mu R)$ in the integral.

Under the probability of density $B_1/\bar\mu$, the variable
$\log B_1$ is within $C R$ of $(h_0+\Delta)T$ with probability
at least $1/2$. Indeed the interval moments at powers
$1\pm1/(4R)$ both use the branch with exponent
$1-p+\tau p^2/4$ and their remaining factors are comparable
since $\Delta R$ is large. Use Markov as in
\eqref{eq:locdiff}. Thus the averaged minimum is
$\gg\bar\mu/y$ on
\[
           \log\bar\mu\le\log y\le(h_0+\Delta)T-C R.
\]
Since $\log\bar\mu=h_0T+O(\log(2+T))$, this interval contains
a piece of length $R$ at distance $O(R)$ from any $z$
in the asserted range, for $\Delta R$ large enough.
Integration gives the lower bound.

\subsection{A corner caused by distances from a marked point}

Here $\alpha<1$ and $p=2/\tau\ge2$, with
$\cH_T(p)\asymp\cC_T(p)$. The needed estimate on a unit
interval in the original law is
\begin{equation}\label{eq:anglelocal}
           \EE f(B_1)\ll e^{(1-1/\tau)T}(1+\delta R),
                       \qquad \delta=1/\tau-1=2\Delta/\tau ,
\end{equation}
with the reverse bound for $-\Delta T\le z\le0$.
Indeed by \eqref{eq:hightable} the right side is comparable
to $\cH_T(p)/(1+\Delta R)$.

We first explain how \eqref{eq:anglelocal} gives \eqref{eq:corner}.
On the positive half-line take $l=3/2$. Since
$A_+^l\le\sum_j B_j^l/j^l$, the indices with $B_j<c A_+$
contribute at most $A_+^l/2$ to this upper sum if $c$ is small.
By monotonicity of $f(B)/B^l$ and comparability at bounded
ratios, this gives
\[
                      f(A_+)\ll\sum_{j\ge1}j^{-l} f(B_j).
\]
As in \eqref{eq:oneH}, the cost of the weight at zero for
each interval is at most $e^{C\Lambda_j}$ in the smooth model.
Sum as before, using interval one also for the lower bound.
For the bands $i\le T/2$ use \eqref{eq:anglelocal}
at time $T-i$, with the centre $z$ translated by the logarithm
of the factor outside the local norm, conditionally on the walk
in \eqref{eq:bandmodel}. The estimate is uniform in the centre
and $1+\Delta\sqrt{1+T-i}\asymp 1+\Delta R$. It is valid
with the exponential window on scale $R$ since the two scales
are comparable and we can decrease $a_0$ in the upper estimate.
This gives the additional divisor $1+\Delta R$ in
\eqref{eq:bandq}. For $i>T/2$ the exponential decay suffices.

\subsection{Proof of the interval estimate}

Put $q_*=1/\tau=1+\delta$, $\beta=\alpha q_*$.
Take the grid of the cone field as in Section~\ref{sec:high},
rounding $T$ to a multiple of $\log 2$ at bounded cost.
On the grid $B_1=e^{-T}\sqrt Z$ with $Z$ the sum of the
exponentials. Apply the marking identity \eqref{eq:mark}
at power $q_*$ with the extra test of $\log B_1$
inside the expectation. For a marked site $i$ at time $T$,
write $H$ for the sum of the exponentials relative to that
site. Then $\log B_1=\alpha X_i-T+\tfrac12\log H$.
Under the tilt at $i$, keep the value at $i$ in the comparison
of fields of differences. In the common walk model this means
taking $X_i=\beta T-W_T$, since the covariance of $X_i$ with a
difference at time $t$ is $-t/2+O(1)$.

For fixed $X_i$ the function
$H^\delta w_{a_0}((\alpha X_i-T+\tfrac12\log H-z)/R)$
is increasing in $H$ since $\delta R$ is large.
It also changes by a bounded factor under bounded changes of
ratio. Thus we may separate the two sides and parities and
recombine them in the comparison model of
Section~\ref{sec:high}. The same monotonicity allows completion
of the groups for the upper bound. For the lower bound keep
one side with full groups through time $T-\log 2$.
We have $\alpha\beta=1$. On removing the factor
$e^{(1+\beta^2-2q_*)T}=e^{(1-1/\tau)T}$, the quantity to
estimate in the two bounds is
\begin{equation}\label{eq:angled}
  \EE H^\delta w_{a_0}\left(
         \frac{-\alpha W_T+\tfrac12\log H-z}{R}\right),\qquad
 H=\sum_t H_t,\quad
 H_t=e^{2\alpha(W_t-\beta t)} Z_t',\quad H_0=1 ,
\end{equation}
with $t$ in steps of $\log 2$ through the appropriate final
time. The $Z_t'$ are the additional masses in
Section~\ref{sec:high}.

For $v=\pm c/R$ with $0<c\le a_0$ small fixed put
$d=\delta+v/2$. Then
\begin{equation}\label{eq:angleshift}
 \EE[e^{-v(\alpha W_T+z)}H_t^d]
       \asymp\exp\{v(-\Delta t-z)+\tau v^2(T-t)/4\}.
\end{equation}
Indeed $\EE(Z_t')^d\asymp e^{(1+\tau)dt}$.
For $d\le1$ use \eqref{eq:localtable} and $d\ll1-\alpha$,
so $(1-\alpha)^d\gg1$. For $d\ge1$ use
$\tau d=1-\tau+O(R^{-1})$ bounded away from one.
After translating by $e^{-v\alpha W_T}$ the coefficient of $t$
in the exponent is
$\tau d(d-v-\delta)=-\Delta v-\tau v^2/4$.
The same estimate holds if $Z_t'$ is replaced by its mean.

For the upper bound separate the times by the sign of
$-\Delta t-z$. In each of the two resulting sums bound
$w_{a_0}$ by the exponential with $v$ of opposite sign to
$-\Delta t-z$ in \eqref{eq:angleshift}. The power of the sum
is now $d$ under the additional tilt $e^{-v\alpha W_T}$.
For $d\le1$ replace the independent masses by their means by
conditional Jensen and use \eqref{eq:walkdet}. For $d\ge1$
use \eqref{eq:walk} directly. In both cases we get an upper
bound by a constant times the sum of the maxima of
$e^{-c|\Delta t+z|/R}$ in groups of length
$\lceil\delta^{-2}\rceil$. By summing on the two sides of
the peak, this is $O(1+\delta^2 R/\Delta)=O(1+\delta R)$.

For the lower bound let $-\Delta T\le z\le0$. Retain times
$t\le T-\log 2$ at mutual distances at least a fixed multiple
of $\delta^{-2}$ with $|\Delta t+z|\le R$. There are
$\gg1+\delta R$ such times since $\Delta R$ is large, even
at the ends of the range. For each of them $\EE H_t^\delta\asymp1$
by the same calculation at $v=0$. A fixed proportion of this
mass is on the event
\[
          E_t=\{ |-\alpha W_T+\tfrac12\log H_t-z|\le C R\}
\]
by \eqref{eq:angleshift} with both signs. By monotonicity
the integrand in \eqref{eq:angled} dominates a constant times
$\max_t H_t^\delta\one_{E_t}$. The pairwise overlaps of the
square roots of these terms are at most
$C'e^{-c'\delta^2|t-t'|}$ by \eqref{eq:pair}, dropping the
indicators. The Cauchy--Schwarz argument after that equation
therefore gives a lower bound proportional to the number
of chosen times. This proves \eqref{eq:anglelocal} and
\eqref{eq:corner}.

\section{The factor across the change of slope}\label{sec:localize}

It remains to prove Proposition~\ref{prop:location} for
$0<|p-p_c|<1/R$ and $\Delta R$ large. In this range
$z=b-(u+p)m$ is within $O(R)$ of $h_0T$ on the left, or of
$(h_0+\Delta)T$ on the right, by \eqref{eq:optp}. The
estimates of \eqref{eq:corner} hold at this $z$ since a change
of $O(R)$ in the centre costs a bounded factor. We can keep
the same inclination \eqref{eq:windowweight} there.

Inside the expectation at $p$ use
\[
        A^p=A^{p_c}e^{(p-p_c)z}
                          e^{(p-p_c)(\log A-z)} .
\]
The last factor can be absorbed by changing $a_0$ by one
in either direction. We have proved \eqref{eq:corner}
at every fixed positive value of that parameter. Thus the
cost at $p$ is comparable to
\[
             e^{(p-p_c)z}\frac{\cH_T(p_c)}{1+\Delta R}.
\]
To identify this expression, note that
$T(\mathfrak h(p)-\mathfrak h(p_c))=(p-p_c)z+O(1)$. Also
\begin{equation}\label{eq:cornerwidth}
 e^{-T\mathfrak h(p)}\cH_T(p)\asymp
       \frac{(1+\Delta R)^2}{1+\Delta R^2|p-p_c|}.
\end{equation}
For $\alpha<1$ this follows from \eqref{eq:correct} because
$\delta=p/2-1\asymp\Delta$ here. For $\alpha>2$ one has
$p_c=1$, $\Theta_T(p_*)\asymp R(1+\Delta R)$ with
$p_*=\max(p,1)$, and the factor in $\cC_T(p_*)$ after
removal of the exponential is comparable to $\Delta+R^{-1}$.
Raising it to a power $1+O(1/R)$ leaves its order unchanged.
Substitution in \eqref{eq:farorder} gives \eqref{eq:cornerwidth}.
Upon dividing its right side by $J(p)$ we get order
$1+\Delta R$ throughout the window, as required.
This proves \eqref{eq:location} and finishes the proposition.

The difference between the two sources of this factor is
worth noting. For $\alpha>2$ a single interval contributes a
range of useful sizes after the division by its distance from
zero. For $\alpha<1$ even a single interval has many different
ways to contribute to the moment. Each choice of the distance
from a marked point gives a different centre $-\Delta t$
in \eqref{eq:angleshift}.

\section{Integrating out a part of the point value}\label{sec:tilted}

We prove \eqref{eq:rules3} at $y=0$. Whenever the last rule
is used at any $y$, it applies also at zero. For $\alpha\ge3/4$
we have
\[
                   b-\log\mu>um+cr .
\]
Since $\log\mu=h_0T+O(\log(2+T))$, the exponent $p$ in
\eqref{eq:optp} is then bounded below by a positive constant.
For $\alpha<3/4$ we have
$b+\Delta T>um+(1-\tau/8)r$, so $p\ge2/\tau-1/4$ for
large $T$, using $p_c=2/\tau$. In both cases $p$ is bounded
above by a constant depending only on $K$ and the compact
range of $\alpha$. The margin in \eqref{eq:margin} is at
least $1/16$ for $\alpha\ge3/4$ and at least $15\tau/16$
in the other case. Thus Proposition~\ref{prop:location} applies.

Use the Gaussian model of Section~\ref{sec:corner} at bounded
cost on $I_u(0)$. Take $q=-u-p$, $v=0$ in
\eqref{eq:windowweight}. Increase $N$ so that $N>\sup p+1$.
By \eqref{eq:phicost}, with $\xi=\log A-b-\log Q$,
\begin{equation}\label{eq:peak}
 \EE F_{N,0,u}
       =e^{-bp}(\EE Q^q)\EE_q[A^p k(\xi)],\qquad
           k(x)=e^{-p x}\phi_{N,u}(e^x).
\end{equation}
This is an exact identity on the chosen model. The kernel
$k$ is bounded below on $[-1,1]$ and decreases exponentially
in both tails. Its logarithm has bounded derivatives of orders
one through three. By \eqref{eq:removed} we can replace $A$
by $A_o$ in the last expectation at bounded cost in both directions
and with additive error $O(e^{-c'T}\cH_T(p))$, as in the proof
of \eqref{eq:location}.

\subsection{Reserving a Gaussian coordinate}

The covariances of $Z_2$ with $X_L(t)$ on \eqref{eq:older}
are bounded, by the prime number theorem and integration by
parts as in Lemma~\ref{lem:cost} with $l=r/2$. Also $Z_1$
and $Z_2$ are independent. Apply Lemma~\ref{lem:gauss} to
the entire positive test in \eqref{eq:peak} with $A_o$.
It allows replacement of $Z_2$ by a copy independent of
$Z_1$ and of the retained field. The same comparison holds
for \eqref{eq:location} with either sign of the extra tilt
in \eqref{eq:windowweight}. The normalization for the tilt
is unchanged.

Under the new $\EE_q$, $Z_2$ is still independent of the other
coordinates, with mean $q\Var Z_2$ and variance $m/2+O(1)$.
Set
\[
      \xi_0=\log A_o-b-Z_1-q\Var Z_2
            =\log A_o-z-(Z_1-q\Var Z_1)+O(1),
\]
where $z=b-(u+p)m$ as in Proposition~\ref{prop:location}.
Conditionally on the other coordinates the expectation of
$k(\log A_o-b-Z_1-Z_2)$ is
\begin{equation}\label{eq:intk}
       \ll R^{-1}e^{-4|\xi_0|/R},\qquad
       \gg_C R^{-1}\one_{|\xi_0|\le C R}.
\end{equation}
Indeed the normal density at every $x$ is bounded by
$C'R^{-1}e^{-4|x-\xi_0|/R}$ in the coordinate of the kernel.
For the lower bound use the interval $[-1,1]$.

By \eqref{eq:location}, for fixed $a_0\ge2$,
\begin{equation}\label{eq:twoexp}
 \EE_q\left[A_o^p
     e^{-a_0|\log A_o-z|/R+a_0|Z_1-q\Var Z_1|/R}\right]
                              \ll_{a_0}\cH_T(p)/J(p).
\end{equation}
Use both signs of the additional tilt by $a_0 Z_1/R$.
Their normalizations are bounded after subtracting the mean.
This gives the upper bound after integration in \eqref{eq:intk}.
For the lower bound the same expectation with just the first
term of the exponent and $a_0=4$ is $\gg\cH_T(p)/J(p)$.
By \eqref{eq:twoexp} at $a_0=2$, the part with
$|\log A_o-z|+|Z_1-q\Var Z_1|>C R$ costs at most
$O(e^{-2C}\cH_T(p)/J(p))$. Thus a fixed proportion of the
required mass is within the two windows. This proves the
lower bound using \eqref{eq:intk}. In particular we have kept
the factor $1/J(p)$ even when it tends to zero.

The result for the final expectation in \eqref{eq:peak}
is of order $\cH_T(p)/(R J(p))$, enough to absorb the
exponentially small additive error. Finally
$\EE Q^q\asymp e^{q^2m/2}$ by Mertens. We have proved
$I_u(0)\asymp\cD_u$.

\section{When the product is already inside the disk}\label{sec:finish}

We finish the second line of \eqref{eq:rules1} and the
evaluation for arbitrary $y$ in \eqref{eq:rules3}.
We use two consequences of the normal calculation in
Section~\ref{sec:normal}.

\subsection{A point test of fixed width}

For a positive bounded parameter $s$ let $G=\log Q+t$,
with $t$ arbitrary. Under the weight $Q^{-s}w_{a_0}(G)$,
where $w_{a_0}(G)=(2\cosh G)^{-a_0}$, we have
\begin{equation}\label{eq:fixnorm}
       \EE_\nu[(A/\mu)^\eta+(\mu/A)^k]\ll_k1
\end{equation}
for some $\eta>0$, every fixed $k>0$ and $a_0>0$ sufficiently
small, provided $\alpha s/2-v$ is bounded below by a
positive constant. Here $v$ is the drift in \eqref{eq:v}.
This is the proof of \eqref{eq:localize} for the constant
norm $\mu$, with $s$ in place of $u$ and any translation
$t$ of the test. The restriction to inverse orders below two
in \eqref{eq:indicator} was needed for the arithmetic sum
only. In the proof of \eqref{eq:fixnorm} the margin
$\alpha s/2-v$ gives the decay in the bands.

If $|t-sm|\le a_0 m/8$, then
\begin{equation}\label{eq:fixedpoint}
 \EE Q^{-s} w_{a_0}(\log Q+t)
         \asymp_{a_0} R^{-1}
                    \exp\big(s^2m/2-(t-sm)^2/(2m)\big).
\end{equation}
Indeed replace $\log Q$ by a centred normal of variance $m$
at bounded cost by Section~\ref{sec:compare}. After tilting,
integrate $w_{a_0}(x)$ against the normal of mean $t-sm$ and
variance $m$. Divide the density by its value at zero.
The remaining integrand is bounded below on $[-1,1]$ and
bounded above by $C e^{-a_0|x|/2}$. The same estimate holds
with the decay parameter $a_0/2$ under the original hypothesis.
Consequently $|G|\le C$ has probability arbitrarily close to
one under $Q^{-s}w_{a_0}(G)$ on taking $C$ large.

\subsection{The window for the first two orders}

Suppose $\alpha\ge3/4$ and $|l_y-um|\le c r$ for sufficiently
small $c$. Take $t=l_y$ and $s=u$. We have
$\alpha u/2-v\gg1$, so choose $a_0$ small for
\eqref{eq:fixnorm}, then $c$ small enough for
\eqref{eq:fixedpoint}. Put
\[
             U=\frac{D_y}{\max(y,\rho\mu)},\qquad
                         D_y/Q=U e^{-G}.
\]
In the weight $Q^{-u}w_{a_0}(G)$, $U$ has a bounded small positive
moment and all inverse moments uniformly bounded, by
\eqref{eq:fixnorm}. For $G\ge0$ use $\phi_{N,u}(z)\le z^{a_0}$
and for $G<0$ use $\phi_{N,u}(z)\le z^{-a_0}$, with $a_0$ at most
the available positive order and at most one. This gives
\[
    I_u(y)\ll\EE Q^{-u}w_{a_0}(G).
\]
Under this weight impose $|G|\le C$ and $C^{-1}\le U\le C$
simultaneously with probability at least $1/2$, by the same
bounds. On that event $\phi_{N,u}(D_y/Q)$ is bounded below.
This gives the reverse comparison, and \eqref{eq:fixedpoint}
proves the second line of \eqref{eq:rules1}.

\subsection{The extra term for a positive radius}

Suppose now that \eqref{eq:rules3} applies. For
$y\le\rho\mu$ we have $I_u(y)\asymp I_u(0)$. Indeed
\eqref{eq:weighinv} holds with $F_{N,0,u}$ in place of $F_N$
by its proof, uniformly for $1\le u\le2$. The ratios of
$F_{N,y,u}$ and $F_{N,0,u}$ in both directions are bounded
by a fixed power of $1+\mu/A$. Apply the moment bound for
the upper estimate and impose $\mu/A$ bounded on a set of
positive weighted probability for the lower one. We treat
the common endpoint $y=\rho\mu$ also in the following argument.

For $y\ge\rho\mu$ put $t=-\log y$, so
$um+c' r\le t\le C r$ for fixed positive $c',C$.
For $\alpha<3/4$ the lower bound follows in the stronger form
$t>um+(1-\tau/8)r$ from the failure of the hypothesis of
\eqref{eq:rules2}, since
\[
 H'-D=-\log\max(y,e^{-b-\Delta T})-\Delta r .
\]
By \eqref{eq:phicost},
\begin{align*}
 F_{N,y,u}&\ll F_{N,0,u}+Q^{-u}\phi_{N,u}(y/Q),\\
 F_{N,0,u}&\ll F_{N,y,u}+Q^{-u}\one_{Q\le y}.
\end{align*}
For the first inequality use the larger of $\rho A$ and $y$.
For the second, when $Q>y$ the two denominators are comparable
and $D_y\ge D_0$.

The expectations of both additional terms are $O(\mathfrak n_u(t))$.
To see this take $s=t/m$ and $G=\log Q+t$. Write
$Q^{-u}=Q^{-s} e^{-(s-u)t}e^{(s-u)G}$. The last factor times
either $\phi_{N,u}(e^{-G})$ or $\one_{G\le0}$ is bounded by
$C w_{a_0}(G)$ for small $a_0>0$ since $s-u$ is bounded above and
bounded away from zero, increasing $N$ if needed.
Equation \eqref{eq:fixedpoint} gives the bound.

Finally $I_u(y)\gg \mathfrak n_u(t)$. Indeed $\alpha s/2-v$ has fixed
positive margin, even for $\alpha<3/4$ since there
$t/r-\Delta\ge\tau u/2+1-\tau/8-\Delta$. Thus under
$Q^{-s}w_{a_0}(G)$ we can impose $|G|\le C_1$ and $A\le C_1\mu$
with probability at least $1/2$ by \eqref{eq:fixnorm} and
\eqref{eq:fixedpoint}. On this set $Q\asymp y$ and
$\rho A\ll y$, so both $\phi_{N,u}(D_y/Q)$ and $e^{(s-u)G}$
are bounded below. This proves the final lower bound.
Together with the calculation at zero it gives
\eqref{eq:rules3}, completing the proof of
Theorems~\ref{thm:rules} and \ref{thm:rightdensity}.

\section*{AI assistance and verification}
OpenAI Codex (GPT-6) developed the arguments, searched the
literature, wrote and revised the manuscript and prepared the
sources. Numerical calculations tested
the two Fourier kernels on finite sums, the decomposition by prime
factors, the conditional variance, moments on a finite grid and
the reflection and reversal formulas for Brownian motion.
Further checks compared two expressions for the density of a
maximum with a raised endpoint and tested the choice of moment
near a change of slope.
Finite enumeration tested the cyclic count for a positive bridge.
Lean checked the covariance identity in \eqref{eq:walkloss},
the step retaining distances to one index, the overlap argument
for a finite set of outcomes and the algebra of the exponents
in \eqref{eq:twointegral} and \eqref{eq:normalcost}.
It also checked the scalar minimizer in \eqref{eq:optp},
its uniqueness and the bounds in \eqref{eq:stability}.
The analytic estimates and the limit statements have written
proofs. No independent review is claimed.

\phantomsection


\addcontentsline{toc}{section}{References}\begin{thebibliography}{99}
\small
\bibitem{AHZ} M. Aymone, W. Heap and J. Zhao,
\emph{Partial sums of random multiplicative functions and extreme values of a model
for the Riemann zeta function}, J. Lond. Math. Soc. (2) \textbf{103} (2021), 1618--1642.
\doi{10.1112/jlms.12421}. Locators refer to \arxiv{2006.02754v1}.

\bibitem{BKzeta} E. C. Bailey and J. P. Keating,
\emph{On the moments of the moments of $\zeta(1/2+\mathrm it)$},
J. Number Theory \textbf{223} (2021), 79--100.
\doi{10.1016/j.jnt.2020.12.008}. Locators refer to \arxiv{2006.04503v2}.

\bibitem{BHair} F. Bertacco and M. Hairer,
\emph{Uniqueness of supercritical Gaussian multiplicative chaos},
\arxiv{2504.07552v3}.

\bibitem{BBS} A. Bondarenko, O. F. Brevig, E. Saksman, K. Seip and J. Zhao,
\emph{Pseudomoments of the Riemann zeta function},
Bull. Lond. Math. Soc. \textbf{50} (2018), 709--724.
\doi{10.1112/blms.12183}. Locators refer to \arxiv{1701.06842v3}.

\bibitem{BHS} A. Bondarenko, W. Heap and K. Seip,
\emph{An inequality of Hardy--Littlewood type for Dirichlet polynomials},
J. Number Theory \textbf{150} (2015), 191--205.
\doi{10.1016/j.jnt.2014.11.015}. Locators refer to \arxiv{1405.6516v3}.

\bibitem{BH} O. F. Brevig and W. Heap, \emph{High pseudomoments of the Riemann zeta function},
J. Number Theory \textbf{197} (2019), 383--410.
\doi{10.1016/j.jnt.2018.10.001}. Locators refer to \arxiv{1805.03881v2}.

\bibitem{BFHzeta} H. M. Bui, A. Florea and A. Heycock,
\emph{Small values of the Riemann zeta-function near the critical line},
\arxiv{2610.27591v1}.

\bibitem{CG} J. B. Conrey and A. Gamburd,
\emph{Pseudomoments of the Riemann zeta-function and pseudomagic squares},
J. Number Theory \textbf{117} (2006), 263--278.
\doi{10.1016/j.jnt.2005.01.006}. Locators refer to \arxiv{math/0307213v2}.

\bibitem{Czeta} M. J. Curran,
\emph{Freezing transition and moments of moments of the Riemann zeta function},
Q. J. Math. \textbf{75} (2024), 1481--1505.
\doi{10.1093/qmath/haae055}. Locators refer to \arxiv{2301.10634v2}.

\bibitem{DRSV} B. Duplantier, R. Rhodes, S. Sheffield and V. Vargas,
\emph{Renormalization of critical Gaussian multiplicative chaos and KPZ relation},
Comm. Math. Phys. \textbf{330} (2014), 283--330.
\doi{10.1007/s00220-014-2000-6}. Locators refer to \arxiv{1212.0529v3}.

\bibitem{Ger} M. Gerspach,
\emph{Low pseudomoments of the Riemann zeta function and its powers},
Int. Math. Res. Not. IMRN \textbf{2022}, 625--664.
\doi{10.1093/imrn/rnaa159}. Locators refer to \arxiv{1909.10224v1}.

\bibitem{GerD} M. Gerspach, \emph{Pseudomoments of the Riemann zeta function},
doctoral thesis no.~26798, ETH Z\"urich (2020).
\doi{10.3929/ethz-b-000418882}.

\bibitem{GL} M. Gerspach and Y. Lamzouri, \emph{Low pseudomoments of Euler products},
Q. J. Math. \textbf{73} (2022), 517--537.
\doi{10.1093/qmath/haab040}. Locators refer to \arxiv{2103.03870v1}.

\bibitem{GWM} O. Gorodetsky and M. D. Wong,
\emph{Martingale central limit theorem for random multiplicative functions},
\arxiv{2405.20311v2}.

\bibitem{GWL} O. Gorodetsky and M. D. Wong,
\emph{Multiplicative chaos measure for multiplicative functions:
the $L^1$-regime}, \arxiv{2503.10555v4}.

\bibitem{GW} O. Gorodetsky and M. D. Wong,
\emph{On the limiting distribution of sums of random multiplicative functions},
\arxiv{2508.12956v3}.

\bibitem{GWshort} O. Gorodetsky and M. D. Wong, \emph{A short proof of Helson's conjecture},
Bull. Lond. Math. Soc. \textbf{57} (2025), 1065--1076.
\doi{10.1112/blms.70015}. Locators refer to \arxiv{2405.19151v4}.

\bibitem{Ham} J. Hamdan, \emph{Partial sums of random multiplicative functions with supercritical divisor twists},
\arxiv{2604.05563v1}.

\bibitem{HamD} J. Hamdan, \emph{On multiplicative chaos in number theory},
DPhil thesis, University of Oxford (2026).
\doi{10.5287/ora-j21dvyjyw}.

\bibitem{Hardy} S. Hardy,
\emph{Almost sure bounds for a weighted Steinhaus random multiplicative function},
J. Lond. Math. Soc. \textbf{110} (2024), e12979.
\doi{10.1112/jlms.12979}. Locators refer to \arxiv{2307.00499v1}.

\bibitem{Har} A. J. Harper,
\emph{Moments of random multiplicative functions, I: Low moments, better
than squareroot cancellation, and critical multiplicative chaos},
Forum Math. Pi \textbf{8} (2020), e1.
\doi{10.1017/fmp.2019.7}. Locators refer to \arxiv{1703.06654v1}.

\bibitem{Har2} A. J. Harper,
\emph{Moments of random multiplicative functions, II: High moments},
Algebra Number Theory \textbf{13} (2019), 2277--2321.
\doi{10.2140/ant.2019.13.2277}. Locators refer to \arxiv{1804.04114v1}.

\bibitem{HKK} H. Hu, Y. H. Kim and X. Kriechbaum,
\emph{Multiplicative chaos from random multiplicative functions},
\arxiv{2608.13687v1}.

\bibitem{Kah} J.-P. Kahane, \emph{Sur le chaos multiplicatif},
Ann. Sci. Math. Qu\'ebec \textbf{9} (1985), 105--150.

\bibitem{KeWo} J. P. Keating and M. D. Wong,
\emph{On the critical--subcritical moments of moments of random
characteristic polynomials: a GMC perspective},
Comm. Math. Phys. \textbf{394} (2022), 1247--1301.
\doi{10.1007/s00220-022-04429-3}. Locators refer to \arxiv{2012.15851v3}.

\bibitem{LeungAuto} S.-K. Leung,
\emph{Low moments of automorphic random multiplicative function sums},
\arxiv{2609.20460v1}.

\bibitem{MRV} T. Madaule, R. Rhodes and V. Vargas,
\emph{Glassy phase and freezing of log-correlated Gaussian potentials},
Ann. Appl. Probab. \textbf{26} (2016), 643--690.
\doi{10.1214/14-AAP1071}. Locators refer to \arxiv{1310.5574v1}.

\bibitem{Pain} M. Pain,
\emph{The near-critical Gibbs measure of the branching random walk},
Ann. Inst. Henri Poincar\'e Probab. Stat. \textbf{54} (2018), 1622--1666.
\doi{10.1214/17-AIHP850}. Locators refer to \arxiv{1703.09792v1}.

\bibitem{PoulyHigh} B. Pouly, \emph{High moments and precise deviations
of random multiplicative sums}, Zenodo (2026).
\doi{10.5281/zenodo.25207772}.

\bibitem{PoulyPseudo} B. Pouly, \emph{Zeta pseudomoments from Brownian
maxima to the supremum norm}, Zenodo (2026).
\doi{10.5281/zenodo.25207780}.

\bibitem{RTW} M. Rapaport, T. Tkocz and I. Wu,
\emph{Negative moments of Steinhaus sums},
\arxiv{2512.09077v2}.

\bibitem{RV} R. Rhodes and V. Vargas,
\emph{Gaussian multiplicative chaos and applications: a review},
\arxiv{1305.6221v1}.

\bibitem{SWprime} E. Saksman and C. Webb,
\emph{Multiplicative chaos measures for a random model of the Riemann zeta function},
\arxiv{1604.08378v1}.
\end{thebibliography}
\end{document}